\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[width=159mm,hcentering,top=27mm,bottom=28mm,headheight=15pt,headsep=12pt]{geometry}
\usepackage{amssymb,mathtools,bm,mathrsfs}
\usepackage{enumitem,needspace,xcolor}
\usepackage[expansion=false]{microtype}

\definecolor{inkblue}{RGB}{25,60,96}
\usepackage[colorlinks=true,allcolors=inkblue,bookmarksnumbered=true,
    bookmarksdepth=2,bookmarksopen=true,bookmarksopenlevel=0,pdfdisplaydoctitle=true]{hyperref}
\hypersetup{pdftitle={Jump inequalities for linear multiple ergodic averages over the integers and the primes},
    pdfauthor={Jiahao Qiu},
    pdfsubject={Pointwise ergodic theory and arithmetic weights}}
\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\newcommand{\E}{\mathbb E}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\1}{\mathbf 1}

\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\HKnorm}[1]{\lvert\!\lvert\!\lvert #1\rvert\!\rvert\!\rvert}
\newcommand{\osc}{\operatorname{osc}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Rea}{\operatorname{Re}}

\newcommand{\dual}{\mathscr D}
\newcommand{\cn}{\mathscr C}
\newcommand{\calT}{\mathcal T}
\newcommand{\Cram}{\mathrm{Cr}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\PP}{\mathbb P}

\title[Jump inequalities for linear multiple ergodic averages]{Jump inequalities for linear multiple ergodic averages
    over the integers and the primes}

\author{Jiahao Qiu}
\address{School of Mathematical Sciences, University of Science and Technology of China,
    Hefei, Anhui 230026, PR China}
\email{qiujh@mail.ustc.edu.cn}
\date{}

\definecolor{preprintblue}{RGB}{30,57,76}
\newcommand{\preprintdate}{18 December 2026}
\makeatletter
\renewcommand{\@setauthors}{
    \begingroup
    \vspace{3pt}
    \centering
    \fontfamily{ptm}\selectfont
    \authors\ \textit{(submitting contributor)}\par
    \vspace{3pt}
    \small\color{preprintblue}
    100\% AI-generated by OpenAI Codex\quad\textperiodcentered\quad
    \preprintdate\par
    \endgroup
}
\makeatother


\begin{document}

\begin{abstract}
    Let $T$ be an invertible measure preserving transformation of a probability space
    $(X,\mathcal B,\mu)$. For every $k\ge1$ and all $f_1,\ldots,f_k\in L^\infty(\mu)$, we prove
    that the averages of $f_1(T^n x)\cdots f_k(T^{kn}x)$ over the integers in $[1,N]$ and over
    the primes in $[1,N]$ converge for $\mu$-almost every $x$ as $N\to\infty$. 

    For either sequence of averages, let $J_\delta(x)$ be the maximal number of disjoint
    $\delta$-jumps at $x$. We show that $\int_X J_\delta(x)\,d\mu(x)\le C\delta^{-C}$ whenever
    $\|f_i\|_\infty\le1$ for all $i$ and $0<\delta\le1$, where $C$ depends only on $k$. The same
    bound holds with the von Mangoldt weight. Thus the pointwise $r$-variation belongs to
    $L^r(\mu)$ for all sufficiently large $r$.

    The key step is to pass from local estimates for exceptional sets at each fixed length to a
    bound for the mean number of jumps whose endpoints may depend on $x$. For each fixed tuple
    of functions we also obtain a common set of full measure on which the averages over the
    integers converge for every nilsequence weight.
\end{abstract}
\maketitle
\raggedbottom
\vspace{-18pt}
\tableofcontents
\vspace{-16pt}

\section{Introduction}\label{sec:introduction}
Throughout the paper, a system $(X,\mathcal B,\mu,T)$ consists of a probability space and an
invertible measure preserving transformation $T$ with measurable inverse. We do not assume
ergodicity. For $k\ge1$ and $f=(f_1,\ldots,f_k)\in L^\infty(\mu)^k$ consider the averages
\begin{equation}\label{eq:classical}
    A_N(f;x)=\frac1N\sum_{n=1}^N f_1(T^n x)\cdots f_k(T^{kn}x).
\end{equation}
For $f_1=\cdots=f_k=\1_B$ with $B\in\mathcal B$ and $\mu(B)>0$, integration of
\eqref{eq:classical} against $\1_B$ gives the mean of
$\mu(B\cap T^{-n}B\cap\cdots\cap T^{-kn}B)$ over $1\le n\le N$. Furstenberg's multiple
recurrence theorem \cite[Theorem~1.4]{Furstenberg}, applied to $k+1$ terms, concerns precisely
these intersections. Host and Kra \cite[Theorem~1.1]{HK} proved that the averages in
\eqref{eq:classical} converge in $L^2(\mu)$. For general integer iterates see Ziegler
\cite[Corollary~1.8]{Ziegler}. For norm convergence under commuting invertible transformations
see Tao \cite[Theorem~1.1]{TaoNorm}, and for polynomial averages in a nilpotent group of
transformations see Walsh \cite[Theorem~1.1]{Walsh}.

For the iterates $n,2n,3n$, Frantzikinakis \cite[Problem~11]{FrantzikinakisSurvey} asked whether
the averages in \eqref{eq:classical} converge almost everywhere. For arbitrary $k$ we study how
often the averages can differ by more than a given $\delta>0$ along an orbit. We count disjoint
jumps at each $x$ and integrate this number over $X$. For both integers and primes we obtain
bounds polynomial in $\delta^{-1}$ for $0<\delta\le1$. In particular, the averages converge
almost everywhere. We make no priority claim for qualitative convergence in the unweighted
integer case.

\pdfbookmark[2]{Jump inequalities}{part-1}
Write $\N=\{1,2,\ldots\}$ and let $k\ge1$ be an integer. We call $f$ normalized if
$\|f_i\|_\infty\le1$ for $1\le i\le k$.

Let $\PP$ denote the set of primes, $\pi(N)=|\PP\cap[1,N]|$, and $\Lambda$ the von Mangoldt
function. For a weight $w\colon\N\to\C$ we put
\begin{align*}
    A_N^w(f;x) &=\frac1N\sum_{n=1}^N w(n)\prod_{i=1}^k f_i(T^{i n}x) &&N\ge1, \\
    A_N^{\PP,w}(f;x) &=\frac1{\pi(N)}\sum_{\substack{p\le N\\p\in\PP}}
    w(p)\prod_{i=1}^k f_i(T^{i p}x) &&N\ge2.
\end{align*}
When $w=1$, we write $A_N$ and $A_N^{\PP}$, respectively. We write $A^w$ and $A^{\PP,w}$ for the
corresponding sequences, indexed by $N\ge1$ and $N\ge2$, respectively. A periodic weight on $\N$
is identified with its unique periodic extension to $\Z$ of the same period.

For a sequence $B=(B_N)_{N\in S}$, $S\subseteq\N$, and $\delta>0$, let $J_{\delta,S}(B)$ be the
supremum of the integers $h\ge0$ for which there exist
\begin{equation}\label{eq:jumps}
    \begin{gathered}
        N_1<M_1\le N_2<M_2\le\cdots\le N_h<M_h,\qquad N_j,M_j\in S, \\
        |B_{N_j}-B_{M_j}|>\delta,\qquad 1\le j\le h.
    \end{gathered}
\end{equation}
The empty family is allowed. If the admissible values of $h$ are unbounded, set
$J_{\delta,S}(B)=\infty$. We omit $S$ when it is the whole domain of the sequence. Write
$J_\delta^w(f;x)=J_\delta((A_N^w(f;x))_{N\ge1})$ and
$J_\delta^{\PP,w}(f;x)=J_\delta((A_N^{\PP,w}(f;x))_{N\ge2})$. For a restricted set of lengths we
retain the subscript $S$, as in $J_{\delta,S}^w(f;x)=J_{\delta,S}((A_N^w(f;x))_{N\in S})$. We
omit the weight when $w=1$. Disjointness in \eqref{eq:jumps} refers to the half-open intervals
$[N_j,M_j)$. In particular, $M_j=N_{j+1}$ is allowed.

Our first result concerns averages over the integers.

\begin{maintheorem}\label{thm:jump}
    Let $(X,\mathcal B,\mu,T)$ be an invertible measure preserving system and let
    $k\ge1$. There is a constant $C\ge1$, depending only on $k$, such that for any
    $f_1,\ldots,f_k\in L^\infty(\mu)$ with $\|f_i\|_\infty\le1$ and any $0<\delta\le1$,
    \begin{equation}\label{eq:mainjump}
        \int_X J_\delta(f;x)\,d\mu(x)\le C\delta^{-C}.
    \end{equation}
    More generally, for every $q\in\N$ and every $q$-periodic $w\colon\Z\to\C$ with $|w|\le1$,
    \begin{equation}\label{eq:periodicjump}
        \int_X J_\delta^w(f;x)\,d\mu(x)\le C(1+\delta^{-1}+\log q)^C.
    \end{equation}
    For each such $w$ and arbitrary $f_1,\ldots,f_k\in L^\infty(\mu)$, the averages $A_N^w(f;x)$
    converge for $\mu$-almost every $x\in X$ and in $L^r(\mu)$ for every $1\le r<\infty$.
\end{maintheorem}

\Needspace{5\baselineskip}
\begin{maintheorem}\label{thm:prime}
    Let $(X,\mathcal B,\mu,T)$ be an invertible measure preserving system and let
    $k\ge1$. Then for any $f_1,\ldots,f_k\in L^\infty(\mu)$ with $\|f_i\|_\infty\le1$ and any
    $0<\delta\le1$,
    \begin{equation}\label{eq:mainprime}
        \int_X \big(J_\delta^\Lambda(f;x)+J_\delta^{\PP}(f;x)\big)\,d\mu(x)
        \le C\delta^{-C}.
    \end{equation}
    Here $C$ depends only on $k$ and may be ineffective. For all
    $f_1,\ldots,f_k\in L^\infty(\mu)$, the two averages $A_N^\Lambda(f;x)$ and $A_N^{\PP}(f;x)$
    converge to the same limit for $\mu$-almost every $x\in X$ and in $L^r(\mu)$ for every
    $1\le r<\infty$.
\end{maintheorem}

Taking some of the functions $f_i$ to be $1$ gives the same bounds for any subfamily of
$n,2n,\ldots,kn$, with constants depending on $k$. Unless otherwise stated, $C\ge1$ depends only
on $k$ and may vary from line to line. By Theorems~\ref{thm:jump} and~\ref{thm:prime} and
Markov's inequality, for normalized $f$, $H\ge1$ and $0<\delta\le1$ we have
\[
    \mu\{x:J_\delta(f;x)+J_\delta^{\PP}(f;x)\ge H\}\le C H^{-1}\delta^{-C}.
\]
For a nonempty finite interval $D\subseteq S$ put $\osc_D B=\max_{M,N\in D}|B_M-B_N|$. For
$1\le r<\infty$ the $r$-variation of $B$ on $S$ is given by
\[
    V^r(B;S)=\sup_{\substack{h\ge1,\ N_0<\cdots<N_h\\N_i\in S}}
    \left(\sum_{i=1}^h|B_{N_i}-B_{N_{i-1}}|^r\right)^{1/r}.
\]
We put $V^r(B;S)=0$ if $|S|<2$.

\begin{corollary}\label{cor:oscvariation}
    Let $(X,\mathcal B,\mu,T)$ be an invertible measure preserving system and let
    $k\ge1$. Suppose that $f_1,\ldots,f_k\in L^\infty(\mu)$ satisfy $\|f_i\|_\infty\le1$ for
    $1\le i\le k$. Let $B$ be $A$, $A^\Lambda$, $A^{\PP}$ or $A^w$, where $w$ is a $q$-periodic
    weight with $|w|\le1$. Put $q=1$ in the first three cases. Let $S$ be the domain of $B$.
    Then for any family $\mathcal W$ of pairwise disjoint nonempty finite intervals in $S$ and
    any $0<\delta\le1$,
    \begin{equation}\label{eq:osc}
        \sum_{D\in\mathcal W}\mu\{x:\osc_D B(x)>\delta\}\le C(1+\delta^{-1}+\log q)^C.
    \end{equation}
    There is $r_0=r_0(k)$ such that for every $r_0<r<\infty$,
    \begin{equation}\label{eq:var}
        \int_X V^r(B(x);S)^r\,d\mu(x)\le C_{r,k}(1+\log q)^C.
    \end{equation}
\end{corollary}

\pdfbookmark[2]{A local estimate on the integers}{part-2}
We shall deduce both jump inequalities from a local estimate on $\Z$. For functions
$f_i\colon\Z\to\C$ we keep the same notation, with $f_i(x+i n)$ in place of $f_i(T^{i n}x)$.
Unless otherwise stated, intervals in $\Z$ are finite and $|I|$ denotes the number of integers
in $I$. The hypothesis is imposed separately at each length. The conclusion controls the maximal
deviation and the jump count over the whole interval of lengths.

\begin{maintheorem}\label{thm:finite}
    Let $k\ge1$ and let $f_i\colon\Z\to\C$ satisfy $|f_i|\le1$ for $1\le i\le k$. Let $B_N$ be
    one of the following averages. The table specifies the parameters $\iota$ and $q$.
    \[
        \begin{array}{c|cc}
            B_N & \iota & q\\ \hline
            A_N & 0 & 1 \\
            A_N^w,\quad |w|\le1,\quad w\text{ of period }q & 1 & q \\
            A_N^\Lambda\text{ or } A_N^{\PP} & 1 & 1
        \end{array}
    \]
    Set
    \begin{equation}\label{eq:kappadef}
        \mathfrak d_j=\max\{1,2j-3\}\quad(j\in\N),\qquad d=\mathfrak d_{k+\iota},\qquad
        \kappa=2^{-(kd+\iota)d}.
    \end{equation}
    Let $0<\delta,\beta\le1$ and $J,L\in\N$ with $J\le L$. Suppose that $B_N$ is defined for
    $J\le N\le L$. Let $I\subseteq\Z$ be an interval with $|I|\ge L$ and let $g\colon I\to\C$.
    For $J\le N\le L$ put $E_N=\{x\in I:|B_N(x)-g(x)|>\delta/32\}$. Suppose that for every such
    $N$ and every interval $I'\subseteq\Z$ with $|I'|\ge N$,
    \begin{equation}\label{eq:localhyp}
        |E_N\cap I'|\le\beta|I'|.
    \end{equation}
    Then
    \begin{equation}\label{eq:finite}
        \begin{split}
            &\frac1{|I|}\left|\left\{x\in I:\max_{J\le N\le L}|B_N(x)-g(x)|>\delta\right\}\right|
                +\frac1{|I|}\sum_{x\in I}J_{\delta,[J,L]}(B(x)) \\
            &\hspace{40mm}\le C(1+\delta^{-1}+\log q)^C\beta^\kappa.
        \end{split}
    \end{equation}
\end{maintheorem}

Taking $\beta=1$ and $g=0$ in Theorem~\ref{thm:finite} and using transference
\eqref{eq:transfercommon} gives the jump estimates in Theorems~\ref{thm:jump}
and~\ref{thm:prime}. For small $\beta$ it is important that \eqref{eq:finite} is independent of
the number of lengths. Even for dyadic lengths, summing \eqref{eq:localhyp} would introduce a
factor depending on $L/J$. The exponent $\kappa$ comes from repeated applications of the
Cauchy--Schwarz inequality. For unweighted integer averages it is $2^{-k\mathfrak d_k^2}$.

\pdfbookmark[2]{Relation to previous work}{part-3}
Bourgain \cite[unnumbered theorem, (1.4)]{Bourgain} proved almost everywhere convergence for two
powers of a single transformation. For two commuting measure preserving transformations and
bounded functions, see the formalized theorem in \cite{TwoCommuting}. For the iterates
$n,2n,\ldots,kn$, almost everywhere convergence was proved by Gutman, Huang, Shao and Ye
\cite[Theorem~3.4]{GHSY} for weakly mixing systems which are pairwise independently determined,
and by Huang, Shao and Ye \cite[Theorem~C]{HSY} for ergodic distal systems. For invertible
mixing transformations and the same iterates see \cite[Theorem~1.1]{Mixing}.

For a translation $Tx=gx$ on a nilmanifold with Haar probability, the almost everywhere
convergence of $A_N$ and $A_N^{\PP}$ for bounded functions follows from Bergelson and Son
\cite[Theorems~3.1 and~3.8]{BS}. Indeed, take $g_i(n)=g^{i n}$ and $r_i=2k$ for every $i$. Each
sequence has a single generator and $\sum_i 1/r_i=1/2$. For the prime averages take the first
$\pi(N)$ primes.

For at most three distinct positive integer slopes, \cite[Lemma~2.5]{Mixing} gives almost
everywhere convergence on any standard invertible probability preserving system. The proof
reduces the slopes to a triple with greatest common divisor one. For this triple and a fixed
averaging profile as in \cite[Proposition~2.2]{Mixing}, consider the corresponding smooth dyadic
averages on an invertible probability preserving system. By
\cite[Proposition~3.5, (3.11)]{Triples}, the sum of the integrated oscillations from the left
endpoints of $w$ prescribed blocks of scales is $O(\sqrt w)$ for normalized functions. The
profile has integral one, its first three moments vanish and its derivatives satisfy the bounds
specified there. For the passage to convergence and the approximation of interval averages see
\cite[Lemmas~3.6 and~3.9]{Triples}. In \eqref{eq:jumps} both endpoints may depend on $x$, and
the averages are taken over intervals of arbitrary integer length.

For $k=1$ and $w=1$, the estimate $\int_X J_\delta(f;x)\,d\mu(x)\le C\delta^{-2}$ for normalized
$f$ follows from the inequality of Catuogno and Ferrando \cite[Lemma~2, (20)]{CFjump} for
nonnegative functions. We give the reduction for complex functions in Section~\ref{sec:prelim}.
For a real function bounded by one on an invertible system, Jones, Kaufman, Rosenblatt and
Wierdl \cite[Theorem~5.4 and Corollary~5.5]{JKRW} obtained an exponential tail estimate for the
number of successive jumps at each fixed threshold. Their Theorem~B gives an $L^p$ bound for the
$r$-variation when $1<p<\infty$ and $r>2$. For the same range of $p$ and $r$, Le Merdy and Xu
\cite[Theorem~3.1]{LMX} proved a variation inequality for the Ces\`aro averages of a
contractively regular operator on $L^p$. This applies to $g\mapsto g\circ T$, which is a positive
isometry. For jump inequalities for discrete Radon averages over dilates of a convex
neighbourhood of the origin see Mirek, Stein and Zorin-Kranich \cite[Theorem~1.22]{MSZ}.

For an invertible transformation on a complete probability space, Do, Oberlin and Palsson
\cite[Theorems~1.1 and~1.2]{DOP} proved fluctuation and variation estimates for the averages of
$f_1(T^n x)f_2(T^{-n}x)$ over $0\le n<N$. In particular, for $L^4$ inputs the pointwise
$r$-variation belongs to $L^2$ for all sufficiently large $r$.

We recall also the norm variation estimates for commuting measure preserving transformations
$S_1,\ldots,S_k$. Put $M_N=N^{-1}\sum_{n=0}^{N-1}\prod_{i=1}^k(f_i\circ S_i^n)$. For $k\ge2$,
normalized functions on a probability space and $r>2^{k-1}$, van Doorn, Durcik, Roos,
Slav\'ikov\'a and Thiele \cite[Theorem~1.2]{vDDRST} obtained
\[
    \sup_{h\ge1,\ N_0<\cdots<N_h}
    \left(\sum_{j=1}^h\|M_{N_j}-M_{N_{j-1}}\|_{L^2(\mu)}^r\right)^{1/r}
    \le C_{k,r}.
\]
For $k=2$ one can take $r=2$. For the earlier estimates when $k=2$ and $k=3$ see
\cite[Theorem~1]{DKST} and \cite[Theorem~1.1]{DST}, respectively. In this estimate the lengths
$N_0,\ldots,N_h$ are the same for all $x$. In \eqref{eq:var} the supremum is taken at each $x$
before integration.

For $n$ and $P(n)$, where $P\in\Z[t]$ has degree at least two, the pointwise theorem is due to
Krause, Mirek and Tao \cite[Theorem~1.17(ii)]{KMT}. Kosz, Mirek, Peluse, Wan and Wright
\cite[Theorem~1.3]{KMPWW} treat polynomials of distinct degrees for commuting invertible
transformations. Here the polynomials $n,2n,\ldots,kn$ all have degree one.

For norm convergence along the primes see Frantzikinakis, Host and Kra \cite[Theorem~3]{FHK} for
$p,2p$ and Wooley and Ziegler \cite[Theorem~1.2]{WZ} for polynomial iterates of an invertible
transformation. For one function see Bourgain \cite[Theorem~1]{BourgainPrime} for almost
everywhere convergence of the prime averages of $L^2$ functions. Wierdl \cite[abstract]{Wierdl}
reports the pointwise theorem for prime powers for $L^p$ functions, $p>1$.

For $1<p<\infty$ and $r>2$, Zorin-Kranich \cite[Corollary~1.5]{ZKPrime} obtained $L^p$ bounds
for the $r$-variation of the von Mangoldt averages of one function on an invertible system. For
the corresponding $\ell^p(\Z)$ bound for averages over the positive primes with denominator
$\pi(N)$ see Mirek, Trojan and Zorin-Kranich \cite[Theorem~B]{MTZ}. Mehlhop and S{\l}omian
\cite[Theorem~1, (1.9) and (1.10)]{MSprimes} proved oscillation and jump estimates for
polynomial averages over domains involving signed primes, with logarithmic weights and the
corresponding weighted normalization.

For $p$ and $P(p)$, where $P\in\Z[t]$ and $\deg P\ge2$, Krause, Mousavi, Tao and Ter\"av\"ainen
\cite[Theorem~1.3 and Corollary~1.4]{KMTT} treat the von Mangoldt and prime averages. Their
Corollary~1.4 uses $N/\log N$ as denominator, which is asymptotic to $\pi(N)$. For the von
Mangoldt averages associated to polynomials of distinct degrees see Mirek, Wan and Wright
\cite[Theorem~1.1(ii)]{MWW}. For two powers of one transformation, Fornal and Krause
\cite[Theorems~1.2 and~1.3, Section~3.2]{FK} prove pointwise convergence along the primes and
with the weight $\Lambda$. In their Theorem~1.2 one takes the first $\pi(N)$ primes to recover
$A_N^{\PP}$. In Theorem~\ref{thm:prime} we treat $p,2p,\ldots,kp$ for every $k\ge1$. The jump
count is taken over all lengths, and the resulting variation estimate holds for sufficiently
large $r$.

In Section~\ref{sec:weightedapplications} we consider polynomial phases and weights which can be
approximated in mean. For polynomial phases of bounded degree the jump estimates are uniform in
the coefficients, with the supremum taken outside the integral. For the integer averages, we
prove directly that for each tuple $f$ there is a set of full measure on which the averages
converge for every nilsequence weight. We apply Theorem~\ref{thm:jump} to countably many
products of translates and estimate the resulting local seminorms. At each such point the
criterion of Host and Kra \cite[Theorem~2.24]{HKseq} gives the $L^2$ convergence in
Corollary~\ref{cor:nilweights}(ii) by inserting the constant function $1$ at the missing powers.
See also Chu \cite[Theorem~1.3]{Chu} for the polynomial criterion.

\pdfbookmark[2]{Outline of the proof}{part-4}
We outline the proof of Theorem~\ref{thm:finite}. The main point is to pass from the exceptional
set at each fixed length in \eqref{eq:localhyp} to a bound for jumps with endpoints depending on
$x$ in \eqref{eq:finite}. We first consider periodic weights.

Suppose that at a given length the average involving an error term is large on a set of relative
size $\alpha$. Lemma~\ref{lem:localdetect} gives a bounded function correlating with this error.
By Theorem~\ref{thm:detect} the correlation bound is independent of $\alpha$. For a fixed
threshold the complexity is polynomial in $1+\log(1/\alpha)$. The test function is an average of
products with $d$ independent shifts in a Bohr set. Lemma~\ref{lem:unify} allows us to use a
common Bohr set in the mean correlation estimate while keeping $d$ fixed.

For products of such functions, Proposition~\ref{prop:structured} gives two estimates. The first
is a mean estimate for differences at lengths $N_x\le M_x$. On each of the segments of lengths
specified there, we count the pairs $(x,y)$ for which both $N_y<L_*M_x$ and $N_x<L_*M_y$. Here
$L_*>1$ is fixed on the segment. The smaller the proportion of such pairs, the better the mean
estimate. The second bounds, for each $x$, the number of disjoint intervals on which the
oscillation is large. We realize common almost periods as lattice points. The time translations
preserve the residue modulo the period of the weight. Averaging over an initial integer shift
gives an approximation to the uniform distribution on the interval of summation. Each factor
then omits one time coordinate and one auxiliary variable, so Lemma~\ref{lem:simplex} applies.

On nested dyadic intervals we approximate each function by a linear combination of a fixed
number of test functions. Every change decreases the mean square error by a definite amount.
This bounds the sum of the lengths of the intervals where a change occurs, independently of
$\alpha$. At a point of large deviation we look for the first larger length in the same segment
at which the point is interior and lies outside the exceptional set. In Lemma~\ref{lem:select}
we estimate both the number of points for which no such length exists and the number of pairs
for which the two intervals are too close. The mean estimate in
Proposition~\ref{prop:structured} bounds the size of the exceptional set. The estimate at a
fixed point controls the jumps for which both endpoints use the same approximation.
Lemma~\ref{lem:count} combines these estimates over the successive approximations.

For the primes we first approximate $\Lambda$ on $[1,N]$ by a sieve weight with cutoff $Q(N)$,
using a quantitative Gowers norm estimate. Its period depends on $N$. High moment estimates for
differences of sieve weights allow us to use a single periodic weight for all sufficiently large
$N$ at each stage. We choose summable errors and exponentially decreasing exceptional densities.
Only two successive approximations enter each difference. Proposition~\ref{prop:multiround}
treats the logarithm of their common period separately from the lower cutoff for the lengths.
This preserves the factor $\beta^\kappa$ in \eqref{eq:finite} for both prime averages. When two
versions of a paper are listed, the numbering in our citations refers to the preprint or the
authors' version indicated in the bibliography.

\section{Preliminaries and reduction to a length grid}\label{sec:prelim}
\pdfbookmark[2]{Jump counts and transference}{sec:jumpprelim}
For each $i$ we choose a measurable representative of $f_i$ bounded everywhere by
$\|f_i\|_\infty$. Changing the representatives affects the averages only on a null set, since we
use only countably many iterates of $T$. This null set is independent of the weight.

If $S$ is finite, the supremum in \eqref{eq:jumps} is attained. For measurable functions $B_N$
and $h\in\N$, the set $\{J_{\delta,S}(B)\ge h\}$ is a countable union of finite intersections of
measurable sets. In the same way, $V^r(B;S)$ is measurable.

Write $J^{\mathrm{ch}}_{\delta,S}(B)$ for the supremum of the positive integers $h$ for which
there are $t_0<\cdots<t_h$ in $S$ with $|B_{t_j}-B_{t_{j-1}}|>\delta$ for every $1\le j\le h$,
and put it equal to zero if there is no such chain. By Zorin-Kranich
\cite[Definition~2.1 and the comparison preceding (2.2)]{ZKPrime},
$J^{\mathrm{ch}}_{\delta,S}(B)\le J_{\delta,S}(B)\le J^{\mathrm{ch}}_{\delta/2,S}(B)$. For
$|B_N|\le M$ and $1\le r<\infty$, we use the following form of \cite[(2.2)--(2.3)]{ZKPrime},
separating increments of modulus greater than one.
\begin{equation}\label{eq:variationfromjumps}
    \delta^rJ_{\delta,S}(B)\le V^r(B;S)^r
    \le (2M)^rJ_{1,S}(B)+\sum_{l\ge1}2^{(1-l)r}J_{2^{-l},S}(B).
\end{equation}
The large increments contribute at most $(2M)^rJ_{1,S}(B)$. For the others we use the intervals
$(2^{-l},2^{1-l}]$, $l\ge1$.

For infinite $S$, the sequence $(B_N)_{N\in S}$ converges if and only if
$J_{2^{-l},S}(B)<\infty$ for every $l\ge0$. Indeed, failure of the Cauchy criterion allows us to
choose arbitrarily many disjoint jumps at some fixed dyadic threshold. Conversely, for a Cauchy
sequence and each fixed threshold, every jump starts in a finite initial segment of $S$. Thus,
if the dyadic jump counts are integrable, convergence holds on a countable intersection of sets
of full measure.

We explain the reduction to nonnegative functions in the single average case. Suppose $k=1$,
$w=1$ and $\|f_1\|_\infty\le1$. Put $Uh=h\circ T$. For $h=\operatorname{Re}f_1$ or
$\operatorname{Im}f_1$, set $g=1+Uh$. Then $0\le g\le2$ and $B_N(g)=N^{-1}\sum_{j=0}^{N-1}U^jg$
is one plus the corresponding component of $A_N(f;\cdot)$. Since $U$ is a positive contraction
on $L^1(\mu)$ and $U1=1$, the sequence $q_j=1$ is admissible in \cite[Lemma~2, (20)]{CFjump}. In
their notation $S_{N-1}g=B_N(g)$. Their Definition~2 allows equality at the threshold and
includes $S_{-1}g=0$. Thus their count up to index $K$ dominates our chain count for
$1\le N\le K$. Consequently, for $S_K=\{1,\ldots,K\}$ and $0<\eta\le1$ we have
$\int_X J^{\mathrm{ch}}_{\eta,S_K}(B(g))\,d\mu\le16\eta^{-2}+12\eta^{-1}\le28\eta^{-2}$. Every
$\delta$-jump gives a $\delta/2$-jump in at least one component. Applying the comparison of the
two counts with $\eta=\delta/4$ and using monotone convergence as $K\to\infty$ gives
$\int_X J_\delta(f;x)\,d\mu(x)\ll\delta^{-2}$ for $0<\delta\le1$.
\begin{proof}[Proof of Corollary~\ref{cor:oscvariation} from the jump bounds]
    For a fixed $x$, choose in each interval $D$ with $\osc_D B(x)>\delta$ a pair of lengths at
    which the difference exceeds $\delta$ in absolute value. Since the intervals are disjoint,
    the number of such intervals is at most $J_{\delta,S}(B(x))$. Integrating over $X$ and
    applying the jump inequalities, we obtain \eqref{eq:osc}.

    Let $M$ be a common bound for the moduli of the four sequences, uniform in the period $q$.
    For $A^\Lambda$ we use $\sum_{n\le N}\Lambda(n)\ll N$ by \eqref{eq:pnt}. Take $q=1$ in the
    three cases without a periodic weight. By \eqref{eq:variationfromjumps}, monotone
    convergence and $1+2^l+\log q\le2^l(2+\log q)$, we have
    \[
        \int_X V^r(B(x);S)^r\,d\mu(x)
        \le C(2+\log q)^C\left((2M)^r+2^r\sum_{l\ge1}2^{-l(r-C)}\right).
    \]
    This proves \eqref{eq:var} for $r>C$.
\end{proof}

We next transfer finite estimates on $\Z$ to the given system. Let $B$ be one of the averages in
Theorem~\ref{thm:finite} and let $f$ be normalized. Fix a nonempty finite set $\calT$ in the
domain of $B$ and an interval $I\subseteq\Z$ with $|I|\ge\max\calT$. Suppose that
$\E_{m\in I}J_{\delta,\calT}(B(u;m))\le K$ for every tuple $u$ of functions on $\Z$ bounded by
one. For $x\in X$ put $u_{i,x}(r)=f_i(T^r x)$ for all $r\in\Z$. For $m\in I$ and $N\in\calT$,
the identity $B_N(u_{\cdot,x};m)=B_N(f;T^m x)$ holds term by term, also for the averages
normalized by $\pi(N)$. Since $\mu$ is invariant under each $T^m$, we obtain
\begin{equation}\label{eq:transfercommon}
    \int_X J_{\delta,\calT}(B(f;x))\,d\mu(x)
    =\E_{m\in I}\int_X J_{\delta,\calT}(B(f;T^m x))\,d\mu(x)\le K.
\end{equation}
Letting $\calT$ increase to the whole set of lengths, we obtain the full estimate by monotone
convergence, provided that $K$ is independent of $\calT$. Indeed, each finite family of jumps
involves only finitely many lengths. Only the jump count enters \eqref{eq:transfercommon}, so no
measurable choice of the auxiliary functions in the discrete proof is required.

\pdfbookmark[2]{Lengths and spatial partitions}{sec:gridprelim}
In the discrete arguments we fix $k\ge1$ and take $f_i\colon\Z\to\C$ with $|f_i|\le1$ for
$1\le i\le k$, unless stated otherwise. The notation $\poly(t)$ denotes an upper bound by a
polynomial in $t$ with nonnegative coefficients. Its degree and coefficients depend only on the
indicated fixed parameters. We use natural logarithms unless a base is specified. We write
$[d]=\{1,\ldots,d\}$, $\mathcal C$ for complex conjugation, $\E$ for the uniform mean on a
nonempty finite set unless another law is specified, and $\mu_E=\1_E/|E|$ for its uniform mass
function.

Given an integer $b\ge1$, define the grid of lengths by
\[
    \mathcal N_b=\{N_{j,l}:j\ge\lceil\log_2(2b)\rceil,\ 0\le l<b\},
    \qquad N_{j,l}=\lfloor2^j(1+l/b)\rfloor.
\]
Here $j$ and $l$ are integers. For $N\in\N$ put $j(N)=\lfloor\log_2 N\rfloor$. We say that $N$
lies in scale $j$ if $j(N)=j$. Each scale $[2^j,2^{j+1})$ with $j\ge\lceil\log_2(2b)\rceil$
contains exactly $b$ distinct lengths.

For $n\ge2^{\lceil\log_2(2b)\rceil}$, denote by $n^-$ the largest element of $\mathcal N_b$ not
exceeding $n$, and by $n^+$ the least element of $\mathcal N_b$ not less than $n$. The gap from
a grid point in $[2^j,2^{j+1})$ to the next grid point is at most $2^j/b+1$, even if the latter
is $2^{j+1}$. Since $2^j\ge2b$, this gap is at most $2\cdot2^j/b$. Thus
$0\le n-n^-\le2n/b, 0\le n^+-n\le2n/b$.

Let $S$ be a nonempty finite subset of the domain of $B$. Put
\begin{equation}\label{eq:cost}
    \mathcal J_{\delta,S}(B,g;I)
    =\E_{x\in I}\left(\1_{\{\max_{N\in S}|B_N(x)-g(x)|>\delta\}}
        +J_{\delta,S}(B(x))\right),
\end{equation}
with the convention that $\mathcal J_{\delta,\varnothing}(B,g;I)=0$. The following lemma reduces
the proof of Theorem~\ref{thm:finite} to an estimate on the grid.

\begin{lemma}\label{lem:round}
    Let $I,[J,L],g,\delta,\beta$ be as in Theorem~\ref{thm:finite}. Suppose that
    \eqref{eq:localhyp} holds and that $b$ is a positive integer such that, for
    $J\le M\le N\le L$,
    \begin{equation}\label{eq:modulus}
        N-M\le4N/b\quad\Longrightarrow\quad
        \sup_{x\in I}|B_N(x)-B_M(x)|\le\delta/8.
    \end{equation}
    Then, for $\calT=[J,L]\cap\mathcal N_b$,
    \[
        \mathcal J_{\delta,[J,L]}(B,g;I)
        \le 18b\beta+2\mathcal J_{\delta/2,\calT}(B,g;I).
    \]
\end{lemma}
\begin{proof}
    Put $N_0=2^{\lceil\log_2(2b)\rceil}<4b$ and $J_0=\max(J,N_0)$. Fix $x\in I$ and a family of
    $J_{\delta,[J,L]}(B(x))$ jumps as in \eqref{eq:jumps}. If both endpoints of a jump are less
    than $J_0$, then $x\in E_N$ for at least one of them. Each endpoint occurs at most twice.
    Also, if $|B_N(x)-g(x)|>\delta$ for some $N\in[J,L]$ with $N<J_0$, then $x\in E_N$. By
    \eqref{eq:localhyp} with $I'=I$, the mean contribution of these jumps and this last event is
    at most $3N_0\beta$. This proves the assertion when $J_0>L$.

    There is at most one jump $M<N$ with $M<J_0\le N$. The mean contribution from the case
    $x\in E_M$ is at most $N_0\beta$. If $x\notin E_M$, then $|B_N(x)-g(x)|>31\delta/32$. Hence
    this last case and the event of a deviation greater than $\delta$ on $[J_0,L]$ contribute at
    most twice the indicator of a deviation greater than $3\delta/4$ on $[J_0,L]$.

    Suppose first that $\calT\ne\varnothing$. For each $n\in[J_0,L]$ at least one of $n^-,n^+$
    belongs to $\calT$. By \eqref{eq:modulus}, if $|B_n(x)-g(x)|>3\delta/4$, then the deviation
    at this grid point is greater than $\delta/2$. Moreover, for a $\delta$-jump $M<N$ in
    $[J_0,L]$, it follows from \eqref{eq:modulus} that $(M^+-M)+(N-N^-)\le4N/b<N-M$. Thus
    $M^+<N^-$ are in $\calT$ and form a $\delta/2$-jump. Moving the endpoints inward preserves
    their order. If $\calT=\varnothing$, the same strict inequality rules out such a jump. In
    this case $n\le L<n^+$ throughout $[J_0,L]$, so $L-n\le 2n/b$ and a deviation greater than
    $3\delta/4$ forces $x\in E_L$. The extra mean cost is at most $2\beta$. In either case the
    contribution outside the grid estimate is at most $4N_0\beta+2\beta\le18b\beta$.
\end{proof}

For the spatial partitions let $S_0$ be the least power of two greater than or equal to $64k$
and put $S_j=2^j S_0$ for $j\ge0$. Let $\calT$ be a nonempty finite consecutive segment of the
grid with largest scale index $j_{\max}$, and let $I$ be an integer interval with
$|I|\ge\max\calT$. In a dyadic interval $J$ of length $S_j$, an integer $x\in J$ satisfies the
interior condition if its distance from both endpoints is at least $2^{j+1}k$. Since
$1\le i n<2^{j+1}k$ for $1\le i\le k$ and $1\le n\le N<2^{j+1}$, all the points $x+i n$ then
belong to $J$.

We use three dyadic partitions of $\Z$. At scale $S=2^s$, the left endpoints of the intervals in
these partitions are congruent to $0,3^{-1}$ and $2\cdot3^{-1}$ modulo $S$, respectively. Since
the inverse of three modulo $S$ is compatible with reduction to smaller powers of two, each
partition is nested across scales. The three residues have pairwise distance at least $(S-2)/3$
in $\Z/S\Z$. Indeed, up to sign their differences have representatives $r$ with $3r=mS+j$, where
$j\in\{1,2\}$. Since $3\nmid j$, we have $m\ne0$, and hence $3|r|\ge S-2$. The interior
condition excludes a strip of width $2^{j+1}k\le S_j/32$ at each end, so a point is noninterior
in at most one partition at each scale. For any two lengths (possibly equal) there is therefore
a partition in which the point is interior at both.

For an integer interval $J'$ and a partition into intervals of length $S$, the intervals meeting
$J'$ have total length at most $|J'|+2S$. Thus a bound $\alpha S$ for the exceptional set in
each interval implies a bound $\alpha(|J'|+2S)$ on $J'$. If $|J'|\ge N$ and $N$ lies in scale
$j$, then $S_j\le S_0 N$, and this is at most $(1+2S_0)\alpha|J'|$. This is the local density
bound required in \eqref{eq:localhyp}.

\pdfbookmark[2]{Probability measures, Fourier analysis and Bohr sets}{sec:fourierprelim}
For a nonempty finite set $E$ and $1\le t<\infty$ we use the notation
\[
    \|F\|_{L^t(E)}^t=\E_{x\in E}|F(x)|^t,
    \qquad \|F\|_{\ell^t(E)}^t=\sum_{x\in E}|F(x)|^t.
\]
For $t=\infty$ both norms are the maximum of $|F|$ on $E$. For a probability mass function $\nu$
we write $\nu(D)=\sum_{x\in D}\nu(x)$ and $\E_{x\sim\nu}F(x)=\sum_x\nu(x)F(x)$. We write
$\tau_t F(x)=F(x+t)$ for translation. In particular, if $Z$ has probability mass function $\nu$,
the law of $Z+t$ has mass function $\tau_{-t}\nu$. We use the same convention for densities on
real vector spaces. Since $\|\tau_t\nu-\nu\|_{\ell^1}=\|\tau_{-t}\nu-\nu\|_{\ell^1}$, the norm
of a translation error does not depend on the sign of the shift.

If $\nu,\nu'$ are probability mass functions and $|H|\le1$, then the expectations of $H$ with
respect to $\nu$ and $\nu'$ differ by at most $\|\nu-\nu'\|_{\ell^1}$. By telescoping the
difference of the product measures, we have
\[
    \Big\|\bigotimes_{i=1}^m\nu_i-\bigotimes_{i=1}^m\nu_i'\Big\|_{\ell^1}
    \le\sum_{i=1}^m\|\nu_i-\nu_i'\|_{\ell^1}.
\]
Taking image measures cannot increase this distance. By Levin and Peres
\cite[Proposition~4.2 and (4.13)]{LPW}, for nonempty finite sets $E,F$ we have
$\|\mu_E-\mu_F\|_{\ell^1}=2(1-|E\cap F|/\max\{|E|,|F|\})$.

By \cite[Proposition~4.7 and Remark~4.8]{LPW} there is a coupling $Q$ of $\nu,\nu'$ with
$Q\{(z,z'):z\ne z'\}=\frac12\|\nu-\nu'\|_{\ell^1}$. Given a sample $z$ of law $\nu$, we take
$z'$ with conditional law $Q(z,\cdot)/\nu(z)$ when $\nu(z)>0$ and use $\nu'$ otherwise. Thus we
can change one coordinate of a random vector while leaving all its other coordinates fixed. When
several coordinates are changed, the probability of at least one change is at most the sum of
the individual probabilities, irrespective of the dependence among the coordinates.

We can realize a finite family of probability measures on finite sets by means of a single
random variable $\xi$ uniformly distributed on $[0,1)$. For each measure we enumerate its
support and partition $[0,1)$ into intervals of lengths equal to the corresponding masses. Write
$\Phi(b,\xi)$ for the sample from the measure indexed by $b$. Let $b$ have law $\nu$ on a finite
group, independently of $\xi$, and define the samples also at indices of zero mass. For a
bounded function of $(b,\Phi(b,\xi))$, the change in its expectation on replacing $b$ by $b+t$
is at most the supremum norm of the function times $\|\tau_t\nu-\nu\|_{\ell^1}$. To see this,
fix $\xi$ and change the variable of summation. By taking a common refinement of the finitely
many partitions, we may work on a finite probability space.

We write $\E_{i\mid\theta}$ for conditional expectation. If $i,j$ are independent given $\theta$
and the conditional laws of $U(i,\theta)$ and $V(j,\theta)$ do not depend on $\theta$, then $U$
and $V$ are independent. Indeed, their conditional joint law is the same product measure for
every $\theta$ in the support.

Let $G=\Z/p\Z$, where $p$ is prime. We write the character group $\widehat G$ additively and put
$e(t)=\exp(2\pi it)$. A character $\chi$ is written $\chi(x)=e(\chi^*(x))$, where
$\chi^*(x)\in\T=\R/\Z$. Write $\norm{t}_{\T}$ for the distance to the nearest integer. For a
mass function $\nu$ on $G$, put $\widetilde\nu(x)=\nu(-x)$. Convolution and Fourier
transformation use counting measure for both functions and mass functions. Thus
\[
    (f*g)(x)=\sum_y f(y)g(x-y),\qquad \widehat f(\chi)=\sum_x f(x)\overline{\chi(x)}.
\]
By orthogonality, $\E_{x\in G}\chi(x)\overline{\psi(x)}=\1_{\chi=\psi}$ and
$F(x)=p^{-1}\sum_{\chi\in\widehat G}\widehat F(\chi)\chi(x)$. Thus Parseval's identity reads
\begin{align*}
    \|F\|_{L^2(G)}^2 &=p^{-2}\sum_{\chi\in\widehat G}|\widehat F(\chi)|^2, \\
    \|\nu\|_{\ell^2(G)}^2 &=p^{-1}\sum_{\chi\in\widehat G}|\widehat\nu(\chi)|^2.
\end{align*}
When the finite set is clear, $\|F\|_q$ denotes the $L^q$ norm for uniform probability. We use
the $\ell^1$ norm with respect to counting measure for distances between mass functions.
Convolution with a probability mass function is a contraction for either choice of measure.

For independent uniform $x,y\in E$, where $\varnothing\ne E\subseteq G$, the difference $x-y$
has law $\lambda_E=\mu_E*\widetilde\mu_E$. Thus $\lambda_E(t)=|E\cap(E+t)|/|E|^2$ and
$\widehat{\lambda_E}(\chi)=|\widehat\mu_E(\chi)|^2$. The zero Fourier coefficient of a
probability mass function is one, and all its Fourier coefficients are bounded by one in
modulus.

We use closed Bohr sets, as in \cite[Definitions~6.1 and~6.3]{JLLOS}. Given a set of nontrivial
characters $\Gamma$ and $0<w\le1/8$, put
\[
    B=B(\Gamma,w)=\{x\in G:\norm{\chi^*(x)}_{\T}\le w\ \text{for all }\chi\in\Gamma\},\qquad r=|\Gamma|.
\]
The rank $\rank B=r$ and width $w(B)=w$ refer to this representation. For $v>0$ let $B_v$ be
given by the same inequalities with $vw$ in place of $w$, even if $vw>1/8$. The empty frequency
set represents $G$ with rank zero. Unless a width is specified we put $w(G)=1/8$. For $u,v>0$ we
have $B_u+B_v\subseteq B_{u+v}$. Also,
\begin{equation}\label{eq:bohrsize}
    |B|/p\ge w^r.
\end{equation}
This is \cite[Lemma~6.2]{JLLOS}. We shall also use the following regularization and translation
estimates.

\begin{lemma}\label{lem:regular}
    Fix a sufficiently large absolute constant $C_0$. For every Bohr set there is an
    $a\in[1/2,1]$ for which $B_a$ is regular, in the sense that
    \begin{equation}\label{eq:regular}
        \left|\frac{|B_{a(1+u)}|}{|B_a|}-1\right|\le C_0(r+1)|u|,\quad |u|\le [C_0(r+1)]^{-1}.
    \end{equation}
    If $B$ is regular, then
    \begin{equation}\label{eq:regularshift}
        \sup_{t\in B_v}\norm{\tau_t\mu_B-\mu_B}_{\ell^1}\le2C_0(r+1)v,\quad 0<v\le[C_0(r+1)]^{-1}.
    \end{equation}
\end{lemma}
\begin{proof}
    For $r>0$ the regularization assertion follows from
    \cite[Definition~6.3 and Lemma~6.4]{JLLOS}, since $100r\le C_0(r+1)$ for $C_0\ge100$. For
    the translation estimate of \cite[Lemma~6.5]{JLLOS} we record the constant with our
    convention. If $t\in B_v$, then $B_{1-v}\subseteq B\cap(B-t)$, so both \eqref{eq:regular}
    with $a=1$ and the formula for the distance of uniform measures give
    $\|\tau_t\mu_B-\mu_B\|_{\ell^1}\le2(1-|B_{1-v}|/|B|)\le2C_0(r+1)v$. For $r=0$ both
    assertions follow from $B=G$.
\end{proof}
We measure the complexity of a Bohr set by $\mathcal L(B)=1+\rank B+\log(1/w(B))+\log(p/|B|)$.

We shall often need a common refinement of several Bohr sets. Let $B_1,\ldots,B_m$ be regular
Bohr sets with $\mathcal L(B_j)\le R$ and let $0<\varepsilon\le1$. Take the union of their
frequency sets and choose the initial width $\frac{\varepsilon\min_j w(B_j)}{4C_0(1+R)}$. By
Lemma~\ref{lem:regular} we may decrease this width by a factor of at most two to obtain a
regular Bohr set. The resulting set $P$ satisfies
$\sup_{t\in P}\norm{\tau_t\mu_{B_j}-\mu_{B_j}}_{\ell^1}\le\varepsilon$, with $\mathcal L(P)$
bounded by a fixed polynomial in $mR/\varepsilon$. Indeed,
$P\subseteq (B_j)_{\varepsilon/(4C_0(1+R))}$ for each $j$, and
\begin{align*}
    \rank P &\le mR, \\
    \log(1/w(P)) &\le R+\log(8C_0(1+R)/\varepsilon), \\
    \log(p/|P|) &\le (\rank P)\log(1/w(P)).
\end{align*}
The translation bound follows from \eqref{eq:regularshift}, and the last inequality follows from
\eqref{eq:bohrsize}. We fix the choice of the regularizing radius once the tuple of
representations, the common bound $R$ and the precision have been specified. In particular, no
other random parameter enters this choice.

\pdfbookmark[2]{Lattices and approximate translations}{sec:geomprelim}
Let $L$ be the integer span of a basis $e_1,\ldots,e_s$ of $\R^s$. The centered half-open
parallelepiped $Q=\Big\{\sum_{j=1}^s a_je_j:-1/2\le a_j<1/2\Big\}$ is a measurable fundamental
domain for the torus $\R^s/L$. Every $x\in\R^s$ has a unique decomposition $x=\pi_L(x)+q(x)$
with $\pi_L(x)\in L$ and $q(x)\in Q$. In particular, $\pi_L(x+a)=\pi_L(x)+a$ for $a\in L$, and
$\|x-\pi_L(x)\|_2\le\frac12\sum_j\|e_j\|_2$. These statements apply in scaled coordinates as
well.

Write $x=(t(x),z(x))\in\R\times\R^{s-1}$, with no spatial coordinates if $s=1$. For an
axis-parallel box $A$ of positive volume let $m_A$ be normalized Lebesgue measure on $A$. We
write $\mu_A=(\pi_L)_*m_A$, reserving the earlier meaning of $\mu_E$ for finite sets. In $L^1$
estimates we identify $m_A$ with its Lebesgue density. Thus $\mu_A(\{a\})=m_A(a+Q)$ for
$a\in L$. If the side lengths are $l_1,\ldots,l_s$, then for $a=(a_1,\ldots,a_s)\in L$,
\begin{equation}\label{eq:haarshift}
    \|\tau_a\mu_A-\mu_A\|_{\ell^1}
    \le\|\tau_a m_A-m_A\|_{L^1}
    \le 2\sum_{j=1}^s\min\{1,|a_j|/l_j\}.
\end{equation}
Since $\pi_L(x-a)=\pi_L(x)-a$ for $a\in L$, we have $\tau_a\mu_A=(\pi_L)_*m_{A-a}$. The first
inequality follows by taking the image measures. For the second, the $L^1$ distance is twice the
proportion of $A$ outside $A+a$, and the proportion in the intersection is the product of
$\max(0,1-|a_j|/l_j)$ over $1\le j\le s$. The same estimate for the continuous boxes holds for
any real translation.

\section{Quantitative correlation detection}\label{sec:detect}
In this section we prove Theorem~\ref{thm:detect}. Suppose that $k$ translates have a large
correlation for each parameter in a set of density $\alpha$. We shall find a function of the
form \eqref{eq:dual} which correlates with the first function. The lower bound for this
correlation is independent of $\alpha$. We use $\mathfrak d_k$ directions in a single regular
Bohr set, whose complexity depends polynomially on $1+\log(1/\alpha)$ for a fixed correlation
threshold.

We first show in Lemma~\ref{lem:unify} how to choose a common Bohr set when the conditional
distribution of each direction is fixed. To apply the lemma in
Proposition~\ref{prop:operatordetection}, we condition on an alternating sum of shifts and then
adjust the marginal distributions.

\pdfbookmark[2]{Spectral and translation estimates for Bohr sets}{part-9}
The estimates below use Chang's argument for large spectra \cite[Lemma~3.1]{Chang} and the Bohr
sets of almost periods obtained by Croot, \L{}aba and Sisask \cite[Theorem~7.4]{CLS} using the
method of \cite[Propositions~1.1 and~1.3]{CS}. For quantitative concatenation of box norms, see
\cite[Lemma~6.1 and Proposition~6.2]{KKL}. We use correlations with functions of the form
\eqref{eq:dual} and require a common regular Bohr set without increasing the number of
directions.

Throughout this section $G=\Z/p\Z$ with $p$ prime. We identify $G$ with the additive group of
$\mathbb F_p$ and write $sA=\{sa:a\in A\}$ for $s\in\mathbb F_p$ and $A\subseteq G$. We use the
conventions of Section~\ref{sec:prelim}. The proofs of the next three lemmas are given in
Appendix~\ref{app:bohr}.
\Needspace{8\baselineskip}
\begin{lemma}\label{lem:spectrum}
    Suppose a probability mass function $\sigma$ satisfies
    $\norm{\sigma}_{\ell^\infty}\le e^R/p$ with $R\ge1$. Given $0<\tau\le1$, there is a regular
    Bohr set $T$ such that
    \begin{equation}\label{eq:spectrum}
        \rank T\le64R\tau^{-4},\quad w(T)\ge c\tau^5/(1+R),\quad
        \sup_{t\in T,\chi\in\widehat G}|1-\chi(t)|^2|\widehat\sigma(\chi)|\le\tau^2.
    \end{equation}
    In particular, $\mathcal L(T)$ is bounded by a fixed polynomial in $R/\tau$.
\end{lemma}
We shall use the following consequence of \eqref{eq:spectrum}. For each $f\colon G\to\C$ and
$v\in T$, Parseval's identity and $|\widehat\sigma|\le1$ give
\[
    \|\tau_v(\sigma*f)-\sigma*f\|_2^2
    =p^{-2}\sum_{\chi\in\widehat G}|1-\chi(v)|^2|\widehat\sigma(\chi)|^2|\widehat f(\chi)|^2
    \le\tau^2\|f\|_2^2.
\]

\begin{lemma}\label{lem:event}
    Let $A\subseteq G$ have density $\alpha>0$ and put $\lambda_A=\mu_A*\widetilde\mu_A$. Given
    $D\subseteq G$ and $0<\varepsilon\le1$, there is a regular Bohr set $B$ whose complexity is
    bounded by a fixed polynomial in $(1+\log(1/\alpha))/\varepsilon$, such that
    \begin{equation}\label{eq:event}
        \sup_{t\in B}|\lambda_A(D-t)-\lambda_A(D)|\le\varepsilon.
    \end{equation}
    In particular, $(\lambda_A*\mu_B)(D)\ge\lambda_A(D)-\varepsilon$.
\end{lemma}
Here $B$ may depend on $D$. In the induction it will suffice to apply \eqref{eq:event} to one
set of differences.
\begin{lemma}\label{lem:common}
    Let $i,j$ be independent indices with arbitrary finite distributions, and let $B_i,C_j$ be
    regular Bohr sets of complexity at most $R\ge1$. Given $0<\zeta,\gamma\le1$, put
    $H=1+R+\log(2/\zeta)$. There is a single regular Bohr set $T$ such that
    \begin{equation}\label{eq:commoncomplex}
        \rank T\le CH^4/\gamma,\quad \log(1/w(T))\le CH,\quad \log(p/|T|)\le CH^5/\gamma,
    \end{equation}
    and, except for pairs of indices of total probability at most $\gamma$,
    \begin{equation}\label{eq:common}
        \sup_{t\in T}
        \|\tau_t(\mu_{B_i}*\widetilde\mu_{C_j})-\mu_{B_i}*\widetilde\mu_{C_j}\|_{\ell^1}\le\zeta.
    \end{equation}
\end{lemma}

\pdfbookmark[2]{Test functions and a common choice of directions}{part-10}
Let $s\in\N$ and let $\bm\nu=(\nu_1,\ldots,\nu_s)$ be a tuple of probability mass functions on
$G$. We write $\nu^{\times s}$ for the tuple of $s$ copies of $\nu$ and $\nu^{\otimes s}$ for
the corresponding product law. The notation $u\sim\bm\nu$ means that $u$ has law
$\bigotimes_{q=1}^s\nu_q$. Denote by $\dual_{\bm\nu}$ the class of functions of the form
\begin{equation}\label{eq:dual}
    D(z)=\E_{u_q\sim\nu_q,\,1\le q\le s}\prod_{q=1}^s b_q(z+u_q,u_{\widehat q}),\qquad |b_q|\le1.
\end{equation}
Here the $u_q$ are independent. For any tuple $u=(u_1,\ldots,u_s)$ and $I\subseteq[s]$ we write
$u_I=(u_j)_{j\in I}$, in increasing order, and $u_{\widehat q}=u_{[s]\setminus\{q\}}$. Each
$b_q$ is defined on $G^s$. Thus the $q$th factor depends on $z$ and $u_q$ only through $z+u_q$.
Put $\cn(F;\bm\nu)=\max_{D\in\dual_{\bm\nu}}|\E_z F(z)D(z)|$. Since $G$ is finite, the
admissible tuples $(b_1,\ldots,b_s)$ form a compact set and the maximum is attained. The class
$\dual_{\bm\nu}$ is closed under conjugation, translation, and multiplication by constants of
modulus one. Permuting the directions and relabelling the factors and their arguments leaves the
class unchanged. We have $\cn(F;\bm\nu)\le\|F\|_1$.

To compare this correlation with the box norms in \cite{KKL}, suppose $|F|\le1$ and let
\[
    \mathcal B_s(F;\bm\nu)=\E_{x,u^0,u^1}
    \prod_{\omega\in\{0,1\}^s}\mathcal C^{|\omega|}F\Big(x+\sum_{q=1}^s u_q^{\omega_q}\Big),
\]
where $x$ is uniform on $G$ and the two samples in each coordinate have law $\nu_q$,
independently of all other samples. This is a nonnegative box moment, and
$\mathcal B_s(F;\bm\nu)\le\cn(F;\bm\nu)\le\mathcal B_s(F;\bm\nu)^{1/2^s}$. To apply
\cite[Corollary~B.3, (B.7) and the following remark]{GT}, put $x=z+\sum_q u_q$. For fixed $x$
the function being tested is $F(x-\sum_q u_q)$. The $q$th factor is an arbitrary function of
$x,u_{\widehat q}$ bounded by one, since these arguments are equivalent to
$z+u_q,u_{\widehat q}$. Every factor depending on a proper subset of the $u_q$ can be assigned
to an omitted coordinate. The tests can be chosen separately for each $x$ and their phases
aligned. Thus the cited estimates apply for each $x$. They hold for rational laws by repeating
elements in finite sets. For the lower bound, fix the second sample as in the remark following
(B.7). The resulting functions depend only on the values of the first sample, so repeated copies
of a point give the same function. General laws follow by approximation, since the test class is
parametrized by a fixed compact set and the pairings depend continuously on the laws and the
parameters. Averaging over $x$ and applying Jensen's inequality for the upper bound gives the
comparison. The averaged box moments with either sign of the shifts agree by translating $x$ by
$\sum_q(u_q^0+u_q^1)$ and interchanging the two samples in all coordinates.

It is important here to keep the number of directions fixed. For $s\ge2$, the first
concatenation in \cite[Proposition~6.2, (45)]{KKL} replaces $s$ directions by $2s-1$. The
preceding comparison alone does not allow us to return to $s$ directions. For example, fix
$s\ge2$, take primes $p>s$ and $F(z)=\exp(2\pi i z^s/p)$. The $(s+1)$st difference of $z^s$
vanishes, so $\cn(F;\mu_G^{\times(s+1)})=1$. For a Bohr set $K$ let $h_1,\ldots,h_s$ be
independent with law $\lambda_K=\mu_K*\widetilde\mu_K$. The $s$th additive difference of $z^s$
is, up to sign, $s!h_1\cdots h_s$. Averaging first in $h_s$ and using
$\widehat{\lambda_K}=|\widehat\mu_K|^2$, we obtain
\[
    \mathcal B_s(F;\mu_K^{\times s})
    =\E_{h_1,\ldots,h_{s-1}}\big|\widehat{\mu_K}(s!h_1\cdots h_{s-1})\big|^2.
\]
We identify the characters of $G$ with their frequencies. Each $h_q$ has probability at most
$1/|K|$ at any point. The probability that some $h_q$ with $q<s$ is zero is at most $(s-1)/|K|$.
For fixed nonzero $h_2,\ldots,h_{s-1}$, multiplication by $s!h_2\cdots h_{s-1}$ is a bijection
of $G$ since $p>s$. Hence each nonzero frequency has probability at most $1/|K|$. Parseval's
identity therefore bounds the last moment by $(s-1)/|K|+p/|K|^2$. If $\mathcal L(K)\le R$, this
tends to zero uniformly as $p\to\infty$. Hence higher order box correlations alone cannot supply
the required estimate with $s$ directions and bounded complexity. Lemma~\ref{lem:unify} will
allow us to keep $s$ directions.

For a tuple of directions $\bm\omega$ and probability mass functions $\nu,\pi$ we have
\begin{equation}\label{eq:replace}
    \cn(F;\bm\omega,\nu)\le\cn(F;\bm\omega,\pi)+\norm{\nu-\nu*\pi}_{\ell^1},\quad \norm{F}_{L^1}\le1.
\end{equation}
Replace the last law by $\nu*\pi$, at the cost of the second term, and write the new coordinate
as $v+t$ with independent $v\sim\nu,t\sim\pi$. For fixed $v$, the last factor uses $z,t$ only
through $z+t$, and all other factors may depend on $v+t$. The test in $t$ belongs to the class
with the new directions. Averaging over $v$ proves \eqref{eq:replace}. We use the inner product
$\langle F,H\rangle=\E\overline F H$ on $L^2(G)$. For a probability mass function $\sigma$ and
coefficients $|a_h|\le1$, define
\[
    (\mathcal A\varphi)(x)=\E_{h\sim\sigma}a_h(x-h)\varphi(x-h),\qquad
    (\mathcal A^*H)(y)=\E_{h\sim\sigma}\overline{a_h(y)}H(y+h).
\]
The adjoint formula follows by changing variables. Both operators contract $L^2$ and $L^\infty$.
Suppose $\|f\|_2\le1$ and $\|\mathcal Af\|_1\ge r>0$. Put $W=(1+\sigma*|f|)^{-1}$,
$Q=\mathcal A^*W\mathcal A$ and $\psi=Qf$, where $W$ also denotes multiplication by $W$. Since
$|\mathcal Af|\le\sigma*|f|$, we have $|W\mathcal Af|\le1$ and hence $|\psi|\le1$. By
Cauchy--Schwarz and $\E W^{-1}=1+\|f\|_1\le2$,
\[
    \langle f,Qf\rangle=\E W|\mathcal Af|^2
    \ge\frac{\|\mathcal Af\|_1^2}{\E W^{-1}}\ge r^2/2.
\]
As $Q$ is self-adjoint and $\|f\|_2\le1$, it follows that
\begin{equation}\label{eq:boundedendpoint}
    \|\psi\|_\infty\le1,\qquad
    \langle f,Q^2f\rangle=\|Qf\|_2^2\ge\langle f,Qf\rangle^2\ge r^4/4.
\end{equation}
In the following lemma the functions to be tested are bounded by one.

\begin{lemma}\label{lem:unify}
    Fix $s\in\N$ and $R\ge1$. Let $\theta$ be a random variable with finite range and let
    $F_\theta\colon G\to\C$ be bounded by one. Given $\theta$, choose an index $i$ from a finite
    set according to a law which may depend on $\theta$. To each $(\theta,i)$ associate $s$
    regular Bohr sets $B_{i,q}=B_{i,q}(\theta)$, $1\le q\le s$, each of complexity at most $R$.
    For each $q$ assume that the conditional law of the frequency set and width of $B_{i,q}$
    given $\theta$ does not depend on $\theta$. The joint law of the $s$ representations may
    depend on $\theta$. Write $\lambda_{i,q}=\mu_{B_{i,q}}$. If
    \[
        \E_{\theta,i}\cn(F_\theta;\lambda_{i,1},\ldots,\lambda_{i,s})\ge\rho>0,
    \]
    then there is a single regular Bohr set $K$ with $\mathcal L(K)\le C_s(R/\rho)^{C_s}$ such
    that
    \begin{equation}\label{eq:unify}
        \E_\theta\cn(F_\theta;\mu_K^{\times s})\ge a_{s-1}/2,
        \qquad a_0=\rho,\quad a_l=a_{l-1}^4/2\quad(1\le l<s).
    \end{equation}
    Given a regular Bohr set of complexity at most $R$ in advance, we may require $K$ to be
    contained in it.
\end{lemma}
\begin{proof}
    Suppose first that $s\ge2$. We shall replace one of the Bohr sets by a fixed one in such a
    way that the conditional law of each of the other sets is still independent of $\theta$. By
    relabelling the coordinates we may assume that the set to be replaced is the last one. Given
    $\theta$, take two independent copies $i,j$ of the index. We will find a fixed regular Bohr
    set $T$ and regular Bohr sets $P_{ij,q}$, $q<s$, such that
    \begin{equation}\label{eq:replacementgoal}
        \E_{\theta,i,j}\cn(F_\theta;\mu_{P_{ij,1}},\ldots,\mu_{P_{ij,s-1}},\mu_T)\ge\rho^4/2.
    \end{equation}
    Each $P_{ij,q}$ must depend only on the two representations in coordinate $q$ and fixed
    data, with complexity polynomial in $R/\rho$. We then iterate the replacement and fix the
    last random direction. For $s=1$, only this final step is needed.

    We first express the correlation in terms of positive operators. Write $F=F_\theta$,
    $\bm\nu_i=(\lambda_{i,1},\ldots,\lambda_{i,s-1})$ and $\lambda_i=\lambda_{i,s}$, suppressing
    the dependence on $\theta$. For each $(\theta,i)$ choose test factors attaining the maximum
    in the definition of $\cn(F;\bm\nu_i,\lambda_i)$ and put
    \[
        \Phi_i(z,u,v)=\prod_{q<s}b_{i,q}(z+u_q,u_{\widehat q},v),
        \qquad u\sim\bm\nu_i,\quad v\sim\lambda_i.
    \]
    Here $u_{\widehat q}$ omits $u_q$ from the $(s-1)$-tuple $u$. Give $(x,u)$ the product of
    uniform probability on $G$ and the law $\bigotimes_{q<s}\lambda_{i,q}$. The operator from
    $L^2(G)$ into this $L^2$ space and its adjoint are given by
    \begin{align*}
        (A_i\varphi)(x,u) &=\E_{v\sim\lambda_i}\varphi(x-v)\Phi_i(x-v,u,v), \\
        (A_i^*\Psi)(z) &=\E_{u,v}\overline{\Phi_i(z,u,v)}\Psi(z+v,u).
    \end{align*}
    The adjoint formula follows by the change of variables $x=z+v$. Making the same change of
    variables in the definition of $\cn$, we have
    \[
        \cn(F;\bm\nu_i,\lambda_i)
        =\left|\E_{x,u}(A_iF)(x,u)b_{i,s}(x,u)\right|
        \le\|A_iF\|_1.
    \]
    Moreover, $|(A_iF)(x,u)|\le1$ even outside the support of $\bm\nu_i$, since $|F|\le1$ and
    the factors are defined everywhere.

    Put $Q_i=A_i^*A_i$ and $Q_\theta=\E_{i\mid\theta}Q_i$. Both operators are positive and
    self-adjoint on $L^2(G)$. By Jensen's inequality and the assumed mean correlation,
    \[
        \E_\theta\langle F,Q_\theta F\rangle
        =\E_{\theta,i}\|A_iF\|_2^2
        \ge\big(\E_{\theta,i}\|A_iF\|_1\big)^2\ge\rho^2.
    \]
    Given $\theta$, the indices $i,j$ are independent and $F$ is fixed. Hence
    $\E_{i,j\mid\theta} Q_iQ_j=Q_\theta^2$. We use positivity of this conditional mean, since
    $Q_iQ_j$ need not be positive for fixed $i,j$. Applying Cauchy--Schwarz first on $G$ and
    then in $\theta$ and using $\|F\|_2\le1$, we obtain
    \begin{equation}\label{eq:pospair}
        \begin{aligned}
            \E_{\theta,i,j}\langle F,Q_iQ_jF\rangle
            &=\E_\theta\|Q_\theta F\|_2^2 \\
            &\ge\big(\E_\theta\langle F,Q_\theta F\rangle\big)^2\ge\rho^4.
        \end{aligned}
    \end{equation}

    We modify $Q_iQ_jF$ so that its last factor uses $z$ and a new direction $t$ only through
    $z+t$. The other factors supply the first $s-1$ directions.

    Conditional on $\theta,i,j$, sample $u\sim\bm\nu_i$, $u'\sim\bm\nu_j$, $v,c\sim\lambda_i$
    and $v'\sim\lambda_j$ independently. Put $r=v-c$. By the adjoint formulas,
    \begin{equation}\label{eq:Qexpand}
        \begin{aligned}
            (Q_iQ_jF)(z)=\E\big[&\overline{\Phi_i(z,u,v)}\Phi_i(z+r,u,c) \\
            &\cdot\overline{\Phi_j(z+r,u',v')}(A_jF)(z+r+v',u')\big].
        \end{aligned}
    \end{equation}
    All four factors are bounded by one. The first argument of the last factor is $z+v+v'-c$. We
    shall use this fact to introduce a common direction. Put $b=v+v'$ and let
    $\nu_{ij}=\lambda_i*\lambda_j$ be its conditional law given $\theta,i,j$. Take
    $\varepsilon=\rho^4/(4(2s+1))$, allowing losses of $3\varepsilon$ in the last coordinate and
    $2\varepsilon$ in each other coordinate. Let $\sigma_s$ be the common law of the
    representation in the last coordinate. Given $\theta$, the representations of $B_{i,s}$ and
    $B_{j,s}$ have joint law $\sigma_s\otimes\sigma_s$. This is also their unconditional law,
    even though $i$ and $j$ themselves may be dependent. Since $\lambda_j=\widetilde\lambda_j$
    by symmetry, we may apply Lemma~\ref{lem:common} to the two representations with
    $\zeta=\gamma=\varepsilon$. By \eqref{eq:commoncomplex} the resulting set $T$ has complexity
    polynomial in $R/\rho$, and \eqref{eq:common} gives
    \begin{equation}\label{eq:lastcommon}
        \E_{\theta,i,j}\sup_{t\in T}\|\tau_t\nu_{ij}-\nu_{ij}\|_{\ell^1}\le3\varepsilon.
    \end{equation}
    The loss is at most $\varepsilon$ on the good pairs. On the exceptional pairs, whose total
    probability is at most $\varepsilon$, it is at most $2$.

    Given $\theta,i,j$ and $b$, realize the conditional law of $(v,v')$ by
    $(v(b,\xi),v'(b,\xi))$, where $\xi$ is an independent uniform seed as in
    Section~\ref{sec:prelim}. Choose the representation so that their sum is $b$ even on fibers
    of mass zero, using $(0,b)$ there. Given $\theta,i,j$, the pair $(b,\xi)$ is independent of
    $(c,u,u')$. Take $t\sim\mu_T$ independently and replace this conditional sample by
    $v_t=v(b+t,\xi), v'_t=v'(b+t,\xi), r_t=v_t-c$. For fixed $\theta,i,j,\xi,c,u,u',t$, we have
    translated a bounded function of $b$ in \eqref{eq:Qexpand} by $t$. Its pairing with
    $\overline F$ changes by at most $\|\tau_t\nu_{ij}-\nu_{ij}\|_{\ell^1}$. By
    \eqref{eq:lastcommon}, the loss in \eqref{eq:pospair} is at most $3\varepsilon$. The last
    factor is now $(A_jF)(z+r_t+v'_t,u')=(A_jF)(z+t+b-c,u')$, since $v_t+v'_t=b+t$.

    For $q<s$ we seek a common new direction for the factors depending on $u_q$ and $u'_q$. Use
    the regular refinement estimate of Section~\ref{sec:prelim} to choose $P_{ij,q}$ with
    \[
        \sup_{a\in P_{ij,q}}\max\big\{
        \|\tau_a\lambda_{i,q}-\lambda_{i,q}\|_{\ell^1},
        \|\tau_a\lambda_{j,q}-\lambda_{j,q}\|_{\ell^1}\big\}\le\varepsilon.
    \]
    These choices depend only on the two representations in coordinate $q$ and the fixed
    precision, with complexity polynomial in $R/\rho$. Here and at each subsequent application
    we fix the choice of refinement for each pair of representations before sampling. Given
    $\theta,i,j$, sample $h_q\sim\mu_{P_{ij,q}}$, $q<s$, independently of one another and of the
    preceding samples. Replace $u_q,u'_q$ by $u_q+h_q,u'_q+h_q$. Conditional on $\theta,i,j$ and
    the shifts, the law of $(u,u')$ before the replacement is
    $\bigotimes_{q<s}(\lambda_{i,q}\otimes\lambda_{j,q})$. After the replacement it is
    $\bigotimes_{q<s}(\tau_{-h_q}\lambda_{i,q}\otimes\tau_{-h_q}\lambda_{j,q})$. The $\ell^1$
    distance between these laws is at most $2(s-1)\varepsilon$, by telescoping the product. This
    also bounds the loss in the mean pairing.

    Fix $\theta,i,j,b,\xi,c,u,u'$, leaving $h,t$ random. In the modified expression the product
    of the three factors belonging to coordinate $q<s$ is
    \begin{align*}
        &\overline{b_{i,q}((z+h_q)+u_q,(u+h)_{\widehat q},v_t)} \\
        &\quad\cdot b_{i,q}((z+h_q)+r_t+u_q,(u+h)_{\widehat q},c) \\
        &\quad\cdot\overline{b_{j,q}((z+h_q)+r_t+u'_q,(u'+h)_{\widehat q},v'_t)}.
    \end{align*}
    Since $r_t,v_t,v'_t$ depend on $t$ but not on $h$, this product uses $z,h_q$ only through
    $z+h_q$ and may depend on $h_{\widehat q}$ and $t$. The last factor $(A_jF)(z+t+b-c,u'+h)$
    uses $z,t$ only through $z+t$. All factors are bounded by one, so averaging in $(h,t)$
    defines a test in $\dual_{(\mu_{P_{ij,1}},\ldots,\mu_{P_{ij,s-1}},\mu_T)}$.

    By closure of the test class under conjugation, the absolute pairing with $\overline F$ is
    bounded by the corresponding $\cn(F;\cdot)$. Restoring the averages and subtracting the two
    losses from \eqref{eq:pospair}, we obtain
    \[
        \E_{\theta,i,j}\cn(F;\mu_{P_{ij,1}},\ldots,\mu_{P_{ij,s-1}},\mu_T)
        \ge\rho^4-(2s+1)\varepsilon\ge\rho^4/2.
    \]

    We check that the new sets have the marginal laws required for the iteration. For $q<s$, let
    $\sigma_q$ be the conditional law of the original representation in coordinate $q$. Given
    $\theta$, the pair of representations indexed by $i,j$ has law $\sigma_q\otimes\sigma_q$.
    Since $P_{ij,q}$ depends only on this pair, its conditional law is independent of $\theta$.
    If a coordinate was deterministic, its refinement is still deterministic, though its width
    may change. The last coordinate is now $T$. We have used only the separate marginal laws.

    Start with $a_0=\rho$ and $R_0=R$. After $l$ replacements there are still $s$ coordinates.
    At least $l$ of them are deterministic, each conditional marginal law is independent of
    $\theta$, the complexity of every set is at most $R_l$, and the mean correlation is at least
    $a_l$. If at least two coordinates are random, choose one whose marginal law is not a point
    mass. This choice is independent of $\theta$. Move it to the last position, take the entire
    current tuple as the index and sample two conditionally independent copies given $\theta$.
    The $s-1$ remaining positions are refined in pairs, one set from each copy in each position.
    The chosen coordinate becomes deterministic and every previously fixed coordinate stays
    deterministic. Thus \eqref{eq:replacementgoal}, applied with new maximizing tests, gives the
    same assertions at stage $l+1$ with $a_{l+1}=a_l^4/2, R_{l+1}\le C_s(R_l/a_l)^{C_s}$.
    Include the complexity of the prescribed set, if any, in the deterministic upper bound
    $R_l$.

    After at most $s-1$ replacements there is at most one random coordinate. If this holds
    initially, as it does for $s=1$, we skip the replacements. At this point the fixed
    coordinates and the marginal law of the remaining coordinate, if any, determine the
    conditional law of the tuple. Hence this law is independent of $\theta$. Since $(a_l)$
    decreases, we may average first over $\theta$ and then choose fixed sets $T_1,\ldots,T_s$
    with $\E_\theta\cn(F_\theta;\mu_{T_1},\ldots,\mu_{T_s})\ge a_{s-1}$. Take a common regular
    refinement $K$ of these sets and the prescribed set, if any, so that
    $\|\tau_t\mu_{T_q}-\mu_{T_q}\|_{\ell^1}\le a_{s-1}/(2s)$ for every $t\in K$ and
    $1\le q\le s$. Average in $t$ and use \eqref{eq:replace} successively in all $s$
    coordinates. Since $\|F_\theta\|_1\le1$, the total loss is at most $a_{s-1}/2$, proving
    \eqref{eq:unify}. Finally, $a_l=2^{-(4^l-1)/3}\rho^{4^l}$ for $0\le l\le s-1$. Hence the
    reciprocal accuracies and the complexity of $K$ are polynomial in $R/\rho$ for fixed $s$.
\end{proof}
\needspace{6\baselineskip}
\pdfbookmark[2]{Detection for an averaging operator}{sec:operatordetection}
In the induction argument for Theorem~\ref{thm:detect} we shall use the following proposition to
pass from $d$ directions to $d+2$ directions.
\begin{proposition}\label{prop:operatordetection}
    Let $G=\Z/p\Z$, where $p$ is prime. Let $d\ge1$ be odd, $R\ge1$ and $0<\rho\le1$, and let
    $B_1$ and $K_h$ ($h\in G$) be regular Bohr sets with fixed representations of complexity at
    most $R$. Suppose that $\lambda=\lambda_0*\mu_{B_1}$ for a probability mass function
    $\lambda_0$ and that $D_h\in\dual_{\mu_{K_h}^{\times d}}$ for each $h\in G$. Given
    $f\colon G\to\C$ with $\|f\|_2\le1$, put
    \[
        (A_1\varphi)(x)=\E_{h\sim\lambda}D_h(x-h)\varphi(x-h),
        \qquad F=A_1 f.
    \]
    If $\|F\|_1\ge\rho$, there exists a regular Bohr set $K$ such that
    \begin{equation}\label{eq:operatortarget}
        \cn(f;\mu_K^{\times(d+2)})\ge b_d\rho^{(d+3)4^d},\qquad
        \mathcal L(K)\le C_d(R/\rho)^{C_d},
    \end{equation}
    where $b_d>0$ and $C_d\ge1$ depend only on $d$.
\end{proposition}
\begin{proof}
    We first prove a correlation estimate for a bounded function $H$ obtained from $F$. We then
    pass from $H$ to $f$ without increasing the number of directions.

    Since $A_1$ is a contraction, $\|F\|_2\le1$. Moreover, $|F|\le\lambda*|f|$. Set
    $V=(1+\lambda*|f|)^{-1}$ and $H=VF$. Then $|H|\le1$. As $d$ is odd, we may write $n=d+1=2m$.
    We claim that
    \begin{equation}\label{eq:unweightedpower}
        \langle H,(A_1A_1^*)^mH\rangle\ge(\rho^2/2)^{m+1}=: \omega.
    \end{equation}
    Put $E_1=\E_x V(x)|F(x)|^2=\langle F,H\rangle$. The Cauchy--Schwarz estimate preceding
    \eqref{eq:boundedendpoint}, with $\mathcal A=A_1$ and $\sigma=\lambda$, gives
    $E_1\ge\rho^2/2$. Since $\langle f,A_1^*H\rangle=E_1$ and $\|f\|_2\le1$, we have
    $\|A_1^*H\|_2^2\ge E_1^2$. Also $0<\|H\|_2^2\le E_1$ since $0<V\le1$. Apply Jensen's
    inequality to $t^m$ with the spectral measure of the positive operator $A_1A_1^*$ at $H$,
    normalized by $\|H\|_2^2$ (which is nonzero). It follows that
    \begin{align*}
        \langle H,(A_1A_1^*)^mH\rangle
        &\ge\frac{\langle H,A_1A_1^*H\rangle^m}{\|H\|_2^{2m-2}} \\
        &=\frac{\|A_1^*H\|_2^{2m}}{\|H\|_2^{2m-2}} \\
        &\ge E_1^{m+1}\ge\omega.
    \end{align*}

    To expand \eqref{eq:unweightedpower} in terms of two copies of $H$ and $n$ dual functions,
    set $\mathcal A=A_1^*$ and
    \[
        \widetilde D_h(y)=\overline{D_{-h}(y+h)},\qquad
        (\mathcal A\varphi)(x)=\E_{h\sim\widetilde\lambda}\widetilde D_h(x-h)\varphi(x-h).
    \]
    The formula follows by replacing $h$ with $-h$ in the adjoint. Translation and conjugation
    preserve the dual class, so $\widetilde D_h\in\dual_{\mu_{K_{-h}}^{\times d}}$. By symmetry
    of $B_1$, $\widetilde\lambda=\widetilde\lambda_0*\mu_{B_1}$. Take independent
    $h_j\sim\widetilde\lambda$, $1\le j\le n$, and define
    $e_j=(-1)^{j+1}, r_j=\sum_{l=1}^je_lh_l, r_0=0$. For $1\le l\le m$, we have
    \[
        \begin{aligned}
            ((\mathcal A^*\mathcal A)^l\varphi)(y)
            =\E_{h_1,\ldots,h_{2l}}\bigg[&\prod_{a=1}^l
                \overline{\widetilde D_{h_{2a-1}}(y+r_{2a-2})}
                \widetilde D_{h_{2a}}(y+r_{2a}) \\
            &\cdot\varphi(y+r_{2l})\bigg].
        \end{aligned}
    \]
    The case $l=1$ follows from the operator formulas. Apply the formula at $l$ to
    $(\mathcal A^*\mathcal A)\varphi$, using two fresh independent shifts and
    $r_{2l+2}=r_{2l}+h_{2l+1}-h_{2l+2}$, to prove it at $l+1$. Now set $l=m$, use
    $\mathcal A^*\mathcal A=A_1A_1^*$ and conjugate the pairing in \eqref{eq:unweightedpower} to
    obtain
    \begin{equation}\label{eq:powerexpanded}
        \begin{aligned}
            \Rea\E_{h,y}H(y)\overline{H(y+r_n)}P_h(y) &\ge\omega, \\
            P_h(y) &=\prod_{l=1}^m\widetilde D_{h_{2l-1}}(y+r_{2l-2})
                \overline{\widetilde D_{h_{2l}}(y+r_{2l})}.
        \end{aligned}
    \end{equation}
    The integrand is bounded by one. We shall use $n$ directions for the $n$ dual functions and
    one more direction for the displacement $r_n$.

    We next change the sampling of $h$ so that $r_n=w+u$, where $w$ and a small Bohr shift $u$
    are independent. We must control the error in \eqref{eq:powerexpanded} and the change in the
    law of each projection $h_{\widehat q}$.

    Let $\nu$ be the law of $r_n$ under $\widetilde\lambda^{\otimes n}$. For $\nu(w)>0$ write
    $\pi_w$ for the conditional law of $h$ given $r_n=w$. If $\nu(w)=0$, take $\pi_w$ to be the
    point mass at $(w,0,\ldots,0)$. Since $e_1=1$, in either case $\pi_w$ is supported on the
    fiber $r_n=w$. If $u\ne0$, the laws $\pi_w$ and $\pi_{w+u}$ have disjoint supports. We shall
    compare their projections obtained by omitting one coordinate. Denote the law of
    $h_{\widehat q}$ under $\pi_w$ by $\pi_{q,w}$. Set $\varepsilon=\omega/(64n^2)$, allowing a
    total loss less than $\omega/2$ in the change of sampling, the $n(n-1)$ direction shifts and
    the $n$ marginal couplings below. We seek a regular Bohr set $C$ such that for every
    $u\in C$,
    \begin{equation}\label{eq:marginal}
        \begin{gathered}
            \|\tau_u\nu-\nu\|_{\ell^1}\le\varepsilon, \\
            \sum_{w\in G}\nu(w)\|\pi_{q,w+u}-\pi_{q,w}\|_{\ell^1}
            \le2\varepsilon,\quad q\in[n].
        \end{gathered}
    \end{equation}
    By the smoothing of $\widetilde\lambda$ and \eqref{eq:regularshift}, choose a regular
    refinement $C\subseteq B_1$ of polynomial complexity in $R/\rho$ with
    $\sup_{u\in C}\|\tau_u\widetilde\lambda-\widetilde\lambda\|_{\ell^1}\le\varepsilon$. Fix $q$
    and $u\in C$. For a tuple $v=(v_j)_{j\ne q}$, write $r_{\widehat q}(v)=\sum_{j\ne q}e_jv_j$.
    The joint mass at $(w,v)$ has the exact expression
    \[
        \nu(w)\pi_{q,w}(v)=
        \widetilde\lambda\big(e_q(w-r_{\widehat q}(v))\big)
        \prod_{j\ne q}\widetilde\lambda(v_j).
    \]
    This identity also holds when $\nu(w)=0$. Translating $w$ by $u$ changes only the first
    factor. Summing over $w$ and $v$ bounds the $\ell^1$ difference by
    $\|\tau_{e_qu}\widetilde\lambda-\widetilde\lambda\|_{\ell^1}\le\varepsilon$. Consequently
    \[
        \sum_w\|\nu(w+u)\pi_{q,w+u}-\nu(w)\pi_{q,w}\|_{\ell^1}\le\varepsilon.
    \]
    Summing out the second component proves the first inequality of \eqref{eq:marginal}. For the
    second, use the identity
    \[
        \begin{aligned}
            \nu(w)(\pi_{q,w+u}-\pi_{q,w})={}&
                \nu(w+u)\pi_{q,w+u}-\nu(w)\pi_{q,w} \\
            &+(\nu(w)-\nu(w+u))\pi_{q,w+u}.
        \end{aligned}
    \]
    Taking $\ell^1$ norms and summing over $w$ gives
    $\varepsilon+\|\tau_u\nu-\nu\|_{\ell^1}\le2\varepsilon$. No division by $\nu(w+u)$ has been
    used, so the bound includes the case $\nu(w)>0=\nu(w+u)$.

    Now sample $w\sim\nu$ and $u\sim\mu_C$ independently, then $h\sim\pi_{w+u}$ conditional on
    $(w,u)$. The law of $h$ changes from $\sum_r\nu(r)\pi_r$ to $\sum_r(\nu*\mu_C)(r)\pi_r$. Its
    $\ell^1$ change is at most $\|\nu*\mu_C-\nu\|_{\ell^1}\le\varepsilon$ by \eqref{eq:marginal}
    and symmetry of $C$. Under the new sampling $r_n=w+u$. Defining
    $H_{w,u}(y)=H(y)\overline{H(y+w+u)}$, we obtain from \eqref{eq:powerexpanded}
    \begin{equation}\label{eq:fixH}
        \Rea\E_{w,u,h,y}H_{w,u}(y)P_h(y)\ge\omega-\varepsilon.
    \end{equation}
    For fixed $w,u$, $H_{w,u}$ is independent of the conditional sample $h$ and bounded by one.

    We next construct regular Bohr sets $P_q=P_q(h_{\widehat q})$, $q\in[n]$, for which
    \begin{equation}\label{eq:ncolumns}
        \E_{w,u,h}\cn(H_{w,u};\mu_{P_1},\ldots,\mu_{P_n})
        \ge\omega-\bigl(1+n(n-1)\bigr)\varepsilon.
    \end{equation}
    We need the representation of $P_q$ to depend only on $h_{\widehat q}$ in order to apply
    \eqref{eq:marginal}. For the $j$th dual function in $P_h$, assign its $d=n-1$ directions in
    order to the increasing list of indices in $[n]\setminus\{j\}$. Thus the sets to be refined
    in column $q$ are exactly $K_{-h_j}$ with $j\ne q$. Choose their common regular refinement
    $P_q$ so that
    $\sup_{a\in P_q}\|\tau_a\mu_{K_{-h_j}}-\mu_{K_{-h_j}}\|_{\ell^1}\le\varepsilon$ for every
    $j\ne q$. The choice uses only these $n-1$ representations and the fixed precision, with
    complexity polynomial in $R/\rho$.

    Fix $w,u,h$. After the translations and conjugations in \eqref{eq:powerexpanded}, the $j$th
    dual function in $P_h$ has the form
    \[
        \E_{z_{j,q}\sim\mu_{K_{-h_j}},\,q\ne j}
        \prod_{q\ne j}b_{j,q}(y+z_{j,q},(z_{j,l})_{l\ne j,q}),\qquad |b_{j,q}|\le1.
    \]
    Here the samples are independent across all pairs $(j,q)$. The fixed translations in the
    first arguments have been absorbed into the functions $b_{j,q}$. Take independent
    $t_q\sim\mu_{P_q}$, and, for every $j\ne q$, replace $z_{j,q}$ by $z_{j,q}+t_q$. Conditional
    on $t$, each of the $n(n-1)$ sample laws changes by at most $\varepsilon$ in $\ell^1$. Since
    $|H_{w,u}|\le1$, the total change in its pairing with the product is at most
    $n(n-1)\varepsilon$.

    Fix all the unshifted samples $z_{j,q}$. The product of the factors assigned to coordinate
    $q$ is now
    \[
        \prod_{j\ne q}b_{j,q}((y+t_q)+z_{j,q},(z_{j,l}+t_l)_{l\ne j,q}).
    \]
    This product uses $y,t_q$ only through $y+t_q$. Its other direction variables belong to
    $t_{\widehat q}$. Averaging the product of all $n$ factors over $t$ defines an admissible
    test in the directions $\mu_{P_1},\ldots,\mu_{P_n}$. For every fixed collection of unshifted
    samples, its absolute pairing with $H_{w,u}$ is bounded by
    $\cn(H_{w,u};\mu_{P_1},\ldots,\mu_{P_n})$. Averaging and using \eqref{eq:fixH} with the
    preceding loss proves \eqref{eq:ncolumns}.

    To apply Lemma~\ref{lem:unify} for a fixed $w$, we need the conditional law of each $P_q$ to
    be independent of $u$. The joint law of $(P_1,\ldots,P_n)$ may depend on $u$.

    Given $w,u$, write $\sigma_{q,w,u}$ for the law of the represented set $P_q(h_{\widehat q})$
    under $\pi_{w+u}$. Since $P_q$ depends only on $h_{\widehat q}$, taking the image measures
    in \eqref{eq:marginal} gives
    $\E_{w,u}\|\sigma_{q,w,u}-\sigma_{q,w,0}\|_{\ell^1}\le2\varepsilon$. For fixed $w,u$, first
    sample $h$ with law $\pi_{w+u}$ and form the whole tuple $(P_1,\ldots,P_n)$. For each $q$
    take a maximal coupling of $\sigma_{q,w,u}$ and $\sigma_{q,w,0}$ as in
    Section~\ref{sec:prelim}. Conditional on the sampled tuple, choose $P'_q$ independently
    across $q$, using in coordinate $q$ the conditional law of the second entry of the coupling
    given the first entry $P_q$. Then
    \[
        \operatorname{Law}(P'_q\mid w,u)=\sigma_{q,w,0},\qquad
        \Pr(P'_q\ne P_q\mid w,u)=\tfrac12\|\sigma_{q,w,u}-\sigma_{q,w,0}\|_{\ell^1}.
    \]
    Here equality of Bohr sets means equality of their representations. Averaging in $w,u$ gives
    $\Pr(P'_q\ne P_q)\le\varepsilon$. Each $P'_q$ satisfies the original complexity bound since
    its law is supported on the possible refinements for that coordinate. The corrected tuple
    need not arise from a single $h$. For fixed $w,u$, the quantity in \eqref{eq:ncolumns}
    depends on $h$ only through the tuple of directions and lies in $[0,1]$. Thus the loss is at
    most $\Pr(\exists q:P'_q\ne P_q)\le n\varepsilon$. Consequently,
    \[
        \E_{w,u,P'}\cn(H_{w,u};\mu_{P'_1},\ldots,\mu_{P'_n})
        \ge\omega-(1+n(n-1)+n)\varepsilon\ge\omega/2.
    \]
    Choose $w$ with $\nu(w)>0$ for which the corrected mean over $u,P'$ is at least $\omega/2$.
    For this $w$, $u$ has law $\mu_C$ and each $P'_q$ has conditional law $\sigma_{q,w,0}$ given
    $u$. These are the marginal laws required in Lemma~\ref{lem:unify}, with parameter $u$ and
    index $(P'_1,\ldots,P'_n)$. It is important to make this choice after averaging in $w$,
    since \eqref{eq:marginal} controls the error only on average.

    Set $a_0=\omega/2$ and $a_{l+1}=a_l^4/2$. Iterating this identity gives
    \[
        g:=\frac{a_{n-1}}2
        =2^{-1-(4^{n-1}-1)/3}(\omega/2)^{4^{n-1}}\ge(\omega/4)^{4^{n-1}}.
    \]
    We need to replace the last direction $\mu_C$ at a cost of at most $g/2$. For this purpose
    choose a regular Bohr set $B_0\subseteq C$ such that $\|\tau_t\mu_C-\mu_C\|_{\ell^1}\le g/2$
    for all $t\in B_0$. The complexities of $B_0$ and of the sets $P'_q$ are bounded by a
    polynomial in $R/\rho$. Apply Lemma~\ref{lem:unify} with $\theta=u$, $s=n$ and prescribed
    set $B_0$, taking its complexity parameter to be the maximum of $1$, $\mathcal L(B_0)$ and
    the common bound for the corrected sets. We obtain a regular Bohr set $K_0\subseteq B_0$ of
    polynomial complexity in $R/\rho$ such that
    $\E_{u\sim\mu_C}\cn(H_{w,u};\mu_{K_0}^{\times n})\ge g$. For each $u$ choose a maximizing
    test $D_u$ with phase chosen so that
    $\E_y H_{w,u}(y)D_u(y)=\cn(H_{w,u};\mu_{K_0}^{\times n})$, and write
    \[
        D_u(y)=\E_{t_1,\ldots,t_n\in K_0}\prod_{q=1}^n b_{u,q}(y+t_q,t_{\widehat q}),\qquad |b_{u,q}|\le1.
    \]
    Using the definition of $H_{w,u}$, the last mean correlation reads
    \[
        \E_y H(y)\E_{\substack{t_1,\ldots,t_n\in K_0\\u\in C}}
        \overline{H(y+u+w)}\prod_{q=1}^n b_{u,q}(y+t_q,t_{\widehat q})\ge g.
    \]
    Regard $u$ as the $(n+1)$st direction variable. The first $n$ factors use $y,t_q$ only
    through $y+t_q$ and may depend on $u$. The last factor uses $y,u$ only through $y+u$. Since
    $|H|\le1$, this is an admissible test in $n+1$ directions. Hence
    $\cn(H;\mu_{K_0}^{\times n},\mu_C)\ge g$. By $K_0\subseteq B_0$, we have
    $\|\mu_C-\mu_C*\mu_{K_0}\|_{\ell^1}\le g/2$. Applying \eqref{eq:replace} to the last
    direction, we conclude that
    \begin{equation}\label{eq:boundedoutputdetect}
        \cn(H;\mu_{K_0}^{\times(n+1)})\ge g/2.
    \end{equation}

    It remains to pass from $H$ to $f$. Put $s=n+1=d+2$. By \eqref{eq:boundedoutputdetect},
    choose $D\in\dual_{\mu_{K_0}^{\times s}}$ with $\E_x F(x)V(x)D(x)\ge g/2$. Substituting
    $F=A_1f$ and setting $x=y+h$, we obtain
    \[
        \E_{h\sim\lambda}\E_y f(y)D_h(y)V(y+h)D(y+h)\ge g/2.
    \]
    Fix $h_0$ for which the inner pairing has real part at least $g/2$. We approximate
    $U=D_{h_0}\tau_{h_0}(VD)$ within $g/4$ in $L^2$ by a convex combination of tests with $s$
    copies of a common Bohr set $K$.

    Take $\eta=g/[4(s+d+1)]$. Choose a common regular refinement $K$ of $K_0,B_1,K_{h_0}$ whose
    translations change their uniform mass functions by at most $\eta$ in $\ell^1$. Since
    $\lambda=\lambda_0*\mu_{B_1}$ and $r\mapsto(1+r)^{-1}$ is $1$-Lipschitz on $[0,\infty)$,
    \[
        \sup_{t\in K}\|\tau_t V-V\|_2
        \le\sup_{t\in K}\|(\tau_t\lambda-\lambda)*|f|\|_2\le\eta.
    \]
    Expand the two dual functions using independent samples $u_q\sim\mu_{K_0}$ ($q\in[s]$) and
    $v_q\sim\mu_{K_{h_0}}$ ($q\in[d]$) to obtain
    \[
        U(y)=V(y+h_0)\E_{u,v}\prod_{q=1}^s b_q(y+h_0+u_q,u_{\widehat q})
        \prod_{q=1}^d c_q(y+v_q,v_{\widehat q}).
    \]
    Independently sample $t_1,\ldots,t_s\sim\mu_K$. For fixed $t$, replace $u_q$ by $u_q+t_q$
    and $v_q$ by $v_q+t_q$, at a cost at most $(s+d)\eta$ in $L^\infty$ by the estimate for
    product laws. Replacing $V(y+h_0)$ by $V(y+h_0+t_1)$ costs at most $\eta$ in $L^2$. The same
    bounds hold after averaging over $t$. Here $t_{[d]}=(t_1,\ldots,t_d)$.

    For fixed original samples $u,v$, the factors in coordinate $q\le d$ now have product
    \[
        b_q((y+t_q)+h_0+u_q,(u+t)_{\widehat q})
        c_q((y+t_q)+v_q,(v+t_{[d]})_{\widehat q}).
    \]
    For $q>d$ only the first factor occurs. Each product uses $y,t_q$ only through $y+t_q$.
    Include $V(y+h_0+t_1)$ in the first factor. The average in $t$ is admissible. Averaging in
    $u,v$, we obtain $\widetilde U\in\operatorname{conv}(\dual_{\mu_K^{\times s}})$ with
    $\|U-\widetilde U\|_2\le(s+d+1)\eta=g/4$. Since $\|f\|_2\le1$, the pairing changes by at
    most $g/4$. Recall that $2m=d+1$ and $n-1=d$. Hence
    \[
        \cn(f;\mu_K^{\times s})\ge g/4
        \ge \tfrac14(\omega/4)^{4^d}
        = b_d\rho^{(d+3)4^d},\qquad
        b_d=2^{-2-(m+3)4^d}.
    \]
    This lower bound is independent of $R$. Each refinement involves a bounded number of sets
    depending only on $d$. The reciprocal precisions are polynomial in $\rho^{-1}$, and we used
    Lemma~\ref{lem:unify} once with $n=d+1$. It follows that $\mathcal L(K)$ is polynomially
    bounded in $R/\rho$. This proves \eqref{eq:operatortarget}.
\end{proof}

\Needspace{5\baselineskip}
\pdfbookmark[2]{A correlation detection theorem for sparse parameter sets}{part-12}
\begin{theorem}\label{thm:detect}
    Let $p$ be prime, $G=\Z/p\Z$ and $k\ge1$. Let $s_1,\ldots,s_k$ be distinct elements of $G$
    with $s_1=0$. Let $f_1,\ldots,f_k$ be functions on $G$ with $\norm{f_1}_2\le1$ and
    $|f_i|\le1$ for $2\le i\le k$. Suppose that $E\subseteq G$ has density $\alpha>0$ and that
    for some $0<\delta\le1$,
    \begin{equation}\label{eq:corrhyp}
        \left|\E_y\prod_{i=1}^k f_i(y+s_i a)\right|\ge\delta,\quad a\in E.
    \end{equation}
    Let $\mathfrak d_k$ be as in \eqref{eq:kappadef}. There is a regular Bohr set $K$ such that
    \begin{equation}\label{eq:corrgoal}
        \begin{gathered}
            \mathcal L(K)\le C_k\left(\frac{1+\log(1/\alpha)}{\delta}\right)^{C_k}, \\
            \cn(f_1;\mu_K^{\times\mathfrak d_k})\ge c_k\delta^{\mathfrak e_k}.
        \end{gathered}
    \end{equation}
    Here $0<c_k\le1$ and $C_k\ge1$ depend only on $k$. One may take
    $\mathfrak e_1=\mathfrak e_2=1$ and, for $k\ge3$,
    \[
        \mathfrak e_k=4(1+\mathfrak e_{k-1})(d+3)4^d,\qquad d=\mathfrak d_{k-1}=2k-5.
    \]
\end{theorem}
\begin{proof}
    For $k=1$, the hypothesis is $|\E_y f_1(y)|\ge\delta$. Taking the full group $K=G$ and the
    constant test factor $1$ proves \eqref{eq:corrgoal}.

    For $k=2$ partition $E$ into four classes according to the quadrant of
    $\E_y f_1(y)f_2(y+s_2a)$, and take a largest class $E'$. Then $|E'|\ge |E|/4$, and we can
    choose $|c|=1$ so that $\Rea(c\E_y f_1(y)f_2(y+s_2a))\ge\delta/\sqrt2$ for every $a\in E'$.
    Since $s_2\ne0$ in $G$, the probability measure $\sigma=\mu_{s_2E'}$ satisfies
    $\norm{\sigma}_{\ell^\infty}\le 4/(\alpha p)$. Average the last inequality in $a$ and set
    $z=y+s_2a$ to obtain
    \[
        \delta/\sqrt2\le\Rea\left(c\E_z (\sigma*f_1)(z)f_2(z)\right)
        \le\norm{\sigma*f_1}_{L^1}.
    \]
    Apply Lemma~\ref{lem:spectrum} with $R=1+\log(4/\alpha)$ and $\tau=\delta/4$ to obtain $K$.
    Averaging the resulting bound for $\|\tau_t(\sigma*f_1)-\sigma*f_1\|_2$ over $t\in K$ and
    using symmetry and the Cauchy--Schwarz inequality, we obtain
    $\norm{\sigma*f_1-\mu_K*\sigma*f_1}_{L^1}\le\delta/4$. For the test with one direction,
    changing variables by $x=z+u_1$ and maximizing the phase pointwise identifies
    $\cn(f_1;\mu_K)$ with $\norm{\mu_K*f_1}_{L^1}$. Convolution with a probability measure is an
    $L^1$ contraction. Hence
    \[
        \cn(f_1;\mu_K)\ge\norm{\sigma*\mu_K*f_1}_{L^1}\ge\delta/\sqrt2-\delta/4.
    \]
    The complexity bound follows from Lemma~\ref{lem:spectrum}.

    Suppose $k\ge3$ and assume \eqref{eq:corrgoal} for $k-1$ functions and every nonempty
    parameter set. Put $d=\mathfrak d_{k-1}$, $M=(1+\log(1/\alpha))/\delta$ and $f=f_1$. Before
    choosing any subset of parameters, fix
    \[
        \kappa_0=\delta^4/32,\qquad q_*=c_{k-1}\kappa_0^{\mathfrak e_{k-1}},
        \qquad \tau=\kappa_0q_*/4.
    \]
    Then $\tau\le\min(\kappa_0/4,q_*/8)$. For every nonempty parameter set to which we apply
    induction at threshold $\kappa_0$, the lower bound is the same number $q_*$.

    We first use the bound on $f_k$ to pass to an average of $k-1$ functions. After expanding a
    suitable pairing we shall fix the difference $b$ of two parameters and apply induction in
    the remaining parameter $a$. We then average over the differences to obtain
    \eqref{eq:diffcorr}.

    Write $A=E$ and $\sigma=\mu_{s_k A}$. For $a\in A$ choose $|c(a)|=1$ so that
    $c(a)\E_y\prod_{i=1}^k f_i(y+s_i a)$ is real and at least $\delta$. Define
    \[
        (A_0\varphi)(z)=\E_{a\in A}c(a)\varphi(z-s_ka)
        \prod_{1<i<k} f_i(z+(s_i-s_k)a),\qquad H_0=A_0f.
    \]
    By \eqref{eq:corrhyp} and the substitution $z=y+s_ka$, we have $\E_z H_0(z)f_k(z)\ge\delta$,
    hence $\|H_0\|_1\ge\delta$. The operator $A_0$ has the form of $\mathcal A$ above. The shift
    is $h=s_ka$ and $a_h(y)=c(a)\prod_{1<i<k}f_i(y+s_i a)$. Since $s_k\ne0$, the shift
    determines $a$. Put $q_0=\sigma*|f|$, $W=(1+q_0)^{-1}$, $Q_0=A_0^*W A_0$ and $\psi_0=Q_0 f$.
    By \eqref{eq:boundedendpoint} with $r=\delta$, we have $|\psi_0|\le1$ and
    \[
        \E_z W(z)H_0(z)\overline{(A_0\psi_0)(z)}
        =\overline{\langle f,Q_0^2 f\rangle}\ge\delta^4/4.
    \]
    Expand the two averages with parameters $a,a'$. Put $b=a-a'$, $h=s_kb$ and $y=z-s_ka$. The
    two arguments of $f_i$ are then $y+s_i a$ and $y+s_i a+(s_k-s_i)b$. Write
    \begin{align*}
        F_h(y) &=f(y)\overline{\psi_0(y+h)}, \\
        G_{i,b}(v) &=f_i(v)\overline{f_i(v+(s_k-s_i)b)},\qquad 1<i<k, \\
        J_{b,a} &=\E_y W(y+s_ka)F_{s_kb}(y)\prod_{1<i<k}G_{i,b}(y+s_i a).
    \end{align*}
    Then $\norm{F_h}_2\le1$, $|G_{i,b}|\le1$ and
    \[
        \E_z W(z)H_0(z)\overline{(A_0\psi_0)(z)}
        =\frac1{|A|^2}\sum_{a,a'\in A}c(a)\overline{c(a')}J_{a-a',a}.
    \]
    For $b\in G$ put $A_b=A\cap(A+b)$ and $U_b=\{a\in A_b:|J_{b,a}|\ge2\kappa_0\}$. For
    independent uniform $a,a'\in A$ we have $\Pr(a-a'=b)=\lambda_A(b)=|A_b|/|A|^2$. Conditional
    on a difference $b$ of positive mass, $a$ is uniform on $A_b$. Although $f$ need not be
    bounded by one, $|J_{b,a}|\le\|F_{s_kb}\|_1\le1$, by $\|F_{s_kb}\|_2\le1$ and the bounds for
    the other factors. Since $|c(a)|=1$, the lower bound for the pairing gives
    \[
        8\kappa_0
        \le\frac1{|A|^2}\sum_{b\in G}\sum_{a\in A_b}|J_{b,a}|
        \le 2\kappa_0+\frac1{|A|^2}\sum_{b\in G}|U_b|.
    \]
    Put $D=\{b:|U_b|\ge\kappa_0|A|^2/p\}$. Since there are at most $p$ differences outside $D$,
    $\sum_{b\notin D}|U_b|\le\kappa_0|A|^2$. Hence
    \[
        \lambda_A(D)=\frac1{|A|^2}\sum_{b\in D}|A_b|
        \ge\frac1{|A|^2}\sum_{b\in D}|U_b|\ge5\kappa_0.
    \]
    This lower bound for $\lambda_A(D)$ is independent of $\alpha$. The bound
    $|U_b|/p\ge\kappa_0\alpha^2$ for $b\in D$ will enter only the complexity estimate.

    Before applying induction we remove the dependence on $a$ in $W(y+s_ka)$. Since
    multiplication by $s_k$ is a bijection, $\|\sigma\|_{\ell^\infty}=1/(\alpha p)$. Apply
    Lemma~\ref{lem:spectrum} with $R=1+\log(1/\alpha)$ and accuracy $\tau$. For the resulting
    regular Bohr set $T_0$, apply the convolution estimate following \eqref{eq:spectrum} to
    $q_0=\sigma*|f|$. Since $t\mapsto(1+t)^{-1}$ is $1$-Lipschitz on $[0,\infty)$, we have
    \begin{equation}\label{eq:shiftW}
        \sup_{v\in T_0}\norm{\tau_v W-W}_2\le\sup_{v\in T_0}\norm{\tau_v q_0-q_0}_2\le\tau.
    \end{equation}
    The complexity of $T_0$ is bounded by a polynomial in $M$. Fix $b\in D$ and put $h=s_kb$.
    The mean over $t\in G$ of $|\{a\in U_b:s_ka-t\in T_0\}|$ is $|U_b||T_0|/p$. We may therefore
    choose $t_b$ so that $E_b=\{a\in U_b:s_ka-t_b\in T_0\}$ has density
    $\alpha_b=|E_b|/p\ge\kappa_0\alpha^2|T_0|/p$ in $G$. For $a\in E_b$ the shift $s_ka-t_b$
    belongs to $T_0$. By Cauchy--Schwarz and \eqref{eq:shiftW}, replacing $W(y+s_ka)$ by
    $W(y+t_b)$ in $J_{b,a}$ costs at most $\|F_h\|_2\|\tau_{s_ka-t_b}W-W\|_2\le\tau$. Since
    $E_b\subseteq U_b$ and $2\kappa_0-\tau\ge\kappa_0$, we obtain
    \[
        \left|\E_y W(y+t_b)F_h(y)\prod_{1<i<k}G_{i,b}(y+s_i a)\right|\ge\kappa_0.
    \]
    The first function $W(\cdot+t_b)F_h$ is independent of $a$ and has $L^2$ norm at most one.
    The other $k-2$ functions are bounded by one, and the slopes $0,s_2,\ldots,s_{k-1}$ are
    still distinct. Moreover,
    $\log(1/\alpha_b)\le\log(1/\kappa_0)+2\log(1/\alpha)+\log(p/|T_0|)$. The right-hand side is
    bounded by a polynomial in $M$, uniformly in $b$. We now apply the induction hypothesis
    separately on each $E_b$. The threshold $\kappa_0$ is the same for all $b\in D$, even if
    $E_b$ consists of a single element. Thus for $h=s_kb$ we get a regular Bohr set $P_h$ with
    \[
        \cn(W(\cdot+t_b)F_h;\mu_{P_h}^{\times d})\ge q_*,
        \qquad
        \mathcal L(P_h)\le C_{k-1}
        \left(\frac{1+\log(1/\alpha_b)}{\kappa_0}\right)^{C_{k-1}}.
    \]

    For this $b$, take a regular refinement $K_h$ of $P_h$ and $T_0$ with precision $q_*/(8d)$.
    In particular $K_h\subseteq T_0$. Use \eqref{eq:replace} to replace all directions at total
    cost at most $q_*/8$, since $\|W(\cdot+t_b)F_h\|_1\le1$. In a maximizing test for the new
    directions replace $W(y+t_b)$ by $W(y+u_1+t_b)$, where $u_1\sim\mu_{K_h}$. For each $u_1$
    the loss is at most $\|F_h\|_2\|\tau_{u_1}W-W\|_2\le\tau\le q_*/8$. The modified weight
    depends only on $y+u_1$ and can be included in the first test factor. Thus
    $\cn(F_h;\mu_{K_h}^{\times d})\ge q_*/2$ whenever $h=s_kb$ with $b\in D$. For $h\notin s_kD$
    take $K_h=G$. The prescription on $s_kD$ is unambiguous since $h$ determines $b$ there.

    By Lemma~\ref{lem:event} applied to $s_k A$ and the single set $s_kD$ with accuracy
    $\kappa_0$, there is a regular Bohr set $B_1$ such that $\lambda=\lambda_{s_k A}*\mu_{B_1}$
    satisfies
    \[
        \lambda(s_kD)\ge \lambda_{s_k A}(s_kD)-\kappa_0
        =\lambda_A(D)-\kappa_0\ge 4\kappa_0.
    \]
    The equality follows by multiplying both independent samples from $A$ by $s_k$. As the
    correlation is nonnegative everywhere and at least $q_*/2$ on $s_kD$, its $\lambda$-mean is
    at least $2\kappa_0q_*$. In particular,
    \begin{equation}\label{eq:diffcorr}
        \E_{h\sim\lambda}\cn(F_h;\mu_{K_h}^{\times d})\ge\rho,
        \qquad \rho=\kappa_0 q_*=c_{k-1}(\delta^4/32)^{1+\mathfrak e_{k-1}}.
    \end{equation}
    All Bohr complexities are polynomial in $M$, and the law $\lambda$ has the convolution form
    required in Proposition~\ref{prop:operatordetection}.

    It remains to obtain a correlation estimate for $f$ with $d+2$ directions. For each
    $h\in G$, choose a maximizing dual function $D_h\in\dual_{\mu_{K_h}^{\times d}}$, with its
    phase chosen so that
    \[
        \E_y f(y)D_h(y)\overline{\psi_0(y+h)}
        =\cn(f\,\overline{\psi_0(\cdot+h)};\mu_{K_h}^{\times d}).
    \]
    With $\lambda$ and the sets $K_h$ fixed, define
    $(A_1\varphi)(x)=\E_{h\sim\lambda}D_h(x-h)\varphi(x-h)$. By the change of variables $x=y+h$,
    the bound $|\psi_0|\le1$ and \eqref{eq:diffcorr},
    \begin{align*}
        \|A_1f\|_1
        &\ge \left|\E_x (A_1f)(x)\overline{\psi_0(x)}\right| \\
        &=\E_{h\sim\lambda}\cn(f\,\overline{\psi_0(\cdot+h)};\mu_{K_h}^{\times d}) \\
        &\ge\rho.
    \end{align*}
    In Proposition~\ref{prop:operatordetection} take $\lambda_0=\lambda_{s_k A}$ and
    $R=\max\{1,\mathcal L(B_1),\max_{h\in G}\mathcal L(K_h)\}$. We need only the maximum of the
    individual complexities, which is polynomial in $M$ even if every $K_h$ is different. Since
    $d$ is odd, the proposition gives a regular Bohr set $K$ with
    $\mathcal L(K)\le C_d(R/\rho)^{C_d}$ and
    \[
        \cn(f;\mu_K^{\times(d+2)})\ge b_d\rho^{(d+3)4^d}
        = b_d\big(c_{k-1}32^{-(1+\mathfrak e_{k-1})}\big)^{(d+3)4^d}\delta^{\mathfrak e_k}.
    \]
    We may therefore take $c_1=1$, $c_2=1/4$ and, for $k\ge3$, let $c_k$ be the coefficient of
    $\delta^{\mathfrak e_k}$ in the last expression. Neither $\alpha$ nor $\alpha_b$ enters this
    recursion. The complexity bound follows from that in
    Proposition~\ref{prop:operatordetection}, since $R$ and $\rho^{-1}$ are polynomially bounded
    in $M$. As $d+2=\mathfrak d_k$, this completes the induction.
\end{proof}

\section{Oscillation of products of dual functions}\label{sec:structured}
In this section we prove Proposition~\ref{prop:structured}. We need to estimate the oscillation
of averages of products of the functions in \eqref{eq:dual}, first in the mean with the lengths
depending on $x$, and then at a fixed point $x$. For both estimates we use the cancellation
lemma below. We shall construct the kernels in this lemma by rounding points in a box to points
of a lattice associated with the Bohr sets.

\pdfbookmark[2]{Abstract kernel cancellation}{part-13}
Fix positive integers $P,d$, put $D=P(d-1)$, and let $L$ be a countable abelian group. Let
$v=(v_1,\ldots,v_P)$ have a finite product distribution. On an event $E$ let $\prec$ be a
relation such that, for $v,w\in E$, at most one of $v\prec w$ and $w\prec v$ holds. We say that
$v$ and $w$ conflict if neither relation holds. For $0\le m\le D$ let $K_v^m$ be finitely
supported real kernels, zero off $E$, with $K_v^m=\mu_{v,1}^m-\mu_{v,2}^m$ for $v\in E$, where
both $\mu_{v,e}^m$ are finitely supported probability measures. In particular
$\sum_\tau K_v^m(\tau)=0$ and $\|K_v^m\|_{\ell^1}\le2$.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:simplex}
    Let $\vartheta$ and $\nu_m$ ($0\le m<D$) be finitely supported probability measures on $L$.
    Suppose that for some $\varepsilon>0$,
    \begin{align}
        K_v^m &=\nu_m*K_v^{m+1}, && 0\le m<D, \label{eq:kernelidentity} \\
        \|\tau_u K_w^m-K_w^m\|_{\ell^1} &\le\varepsilon, && v\prec w,\ u\in\supp K_v^{m+1},\ 0\le
            m<D, \label{eq:longshift} \\
        \|\tau_a\vartheta-\vartheta\|_{\ell^1} &\le\varepsilon, && a\in\supp K_v^m,\ 0\le m\le
            D. \label{eq:Wshift}
    \end{align}
    Let $\gamma\ge0$. Assume that for each $i$ and every $v_{\widehat i}$ in the support of its
    law, the vectors $v^0,v^1$ obtained by sampling $v_i$ independently twice satisfy
    \begin{equation}\label{eq:lineconflict}
        \Pr(v^0,v^1\in E\text{ and the pair conflicts})\le\gamma.
    \end{equation}
    Let $c(v)$ and $F_{i,q}(v_{\widehat i},x_{\widehat q})$, $1\le i\le P$, $1\le q\le d$, be
    bounded by one. For each $\tau\in L$ sample $x_2,\ldots,x_d$ independently with law
    $\vartheta$, and put $x_1=\tau-\sum_{q=2}^d x_q$. Then
    \begin{equation}\label{eq:simplex}
        \left|\E_v c(v)\sum_{\tau\in L}K_v^0(\tau)\E_{x_2,\ldots,x_d}
        \prod_{i=1}^P\prod_{q=1}^d F_{i,q}(v_{\widehat i},x_{\widehat q})\right|
        \le C_{P,d}(\gamma+\varepsilon)^{2^{-P(d-1)}}.
    \end{equation}
    When $d=1$ we put $x_1=\tau$.
\end{lemma}
In applying the lemma we may place all factors which omit both $v_i$ and $x_q$ in position
$(i,q)$ by taking their product. We put $1$ in each unused position. Thus the estimate is
independent of the number of factors in the original product.

\begin{proof}
    If $d=1$, all the factors are independent of $x_1=\tau$, so the assertion follows from
    $\sum_\tau K_v^0(\tau)=0$. Suppose that $d\ge2$. We shall remove the first $d-1$ columns
    successively, taking the rows in the order $1,\ldots,P$ in each column. At every step we put
    the variable of summation $\tau$ in the column under consideration. In the end it will be in
    column $d$, which all the remaining factors omit.

    For $0\le m<D$ write $m=P(q-1)+i-1$ with $1\le i\le P$ and $1\le q<d$. The next position is
    $(i,q)$, and the remaining positions are
    \[
        \mathcal I_m=\{(j,q):i\le j\le P\}
        \cup\{(j,l):1\le j\le P,\ q<l\le d\}.
    \]
    Put $q_m=q$, $q_D=d$ and $\mathcal I_D=[P]\times\{d\}$. Sample $y_2,\ldots,y_d$
    independently with law $\vartheta$, set $y_1=-\sum_{l=2}^d y_l$, and let $\iota_q u$ denote
    the vector with $u$ in position $q$ and zero elsewhere. Define
    \[
        G_m(v,x)=\prod_{(j,l)\in\mathcal I_m}F_{j,l}(v_{\widehat j},x_{\widehat l}),\qquad
        B_m=\sup_{c,F}\left|\E_{v,y}c(v)\sum_{\tau}K_v^m(\tau)G_m(v,y+\iota_{q_m}\tau)\right|.
    \]
    The supremum is over functions of modulus at most one with the stated dependence
    restrictions. The left-hand side of the lemma is at most $B_0$. When $m=D$, all remaining
    factors omit $x_d$, so $G_D(v,y+\iota_d\tau)=G_D(v,y)$ and $B_D=0$. It remains to prove
    \begin{equation}\label{eq:simplerecur}
        B_m^2\le4\gamma+20\varepsilon+4B_{m+1},\quad 0\le m<D.
    \end{equation}
    We first estimate the cost of moving the summation variable from one coordinate to another.
    Fix $v$ and $\tau\in\supp K_v^m$. To move $\tau$ from coordinate $q$ to coordinate $q'$, put
    $y'=y+\iota_q\tau-\iota_{q'}\tau$. Then $\sum_l y_l'=0$ and
    $y+\iota_q\tau=y'+\iota_{q'}\tau$. At most two free coordinates have been translated, so
    \eqref{eq:Wshift} bounds the change in their product law by $2\varepsilon$ in $\ell^1$. The
    dependent coordinate $y'_1$ is determined by their sum. After summing against $K_v^m$ the
    cost is at most $4\varepsilon$.

    Fix $m<D$. To remove the next factor, at position $(i,q)$, write $G_m=F_{i,q}G$, where $G$
    is the remaining product. After substituting $x=y+\iota_q\tau$, the factor $F_{i,q}$ is
    independent of $v_i,\tau$. For fixed remaining factors write
    \[
        \mathcal H(v_{\widehat i},y)=\E_{v_i}c(v)\sum_\tau K_v^m(\tau)G(v,y+\iota_q\tau).
    \]
    The pairing is
    $\E_{v_{\widehat i},y}F_{i,q}(v_{\widehat i},y_{\widehat q})\mathcal H(v_{\widehat i},y)$.
    By Cauchy--Schwarz and $|F_{i,q}|\le1$, its modulus squared is at most
    $\E_{v_{\widehat i},y}|\mathcal H|^2$. Expand this square using two samples $v^0,v^1$
    sharing $v_{\widehat i}$ with independent copies of $v_i$. The upper bound is
    \begin{equation}\label{eq:squarekernel}
        \begin{aligned}
            \E_{v^0,v^1,y} c(v^0)\overline{c(v^1)}
                \sum_{\tau_0,\tau_1} K_{v^0}^m(\tau_0)K_{v^1}^m(\tau_1)
                G(v^0,y+\iota_q\tau_0)\overline{G(v^1,y+\iota_q\tau_1)}.
        \end{aligned}
    \end{equation}
    In \eqref{eq:squarekernel} both copies must lie in $E$, since the kernels vanish off $E$. By
    $\norm{K_v^m}_{\ell^1}\le2$, $|G|,|c|\le1$ and \eqref{eq:lineconflict}, the conflicting
    pairs contribute at most $4\gamma$. The contributions from the two possible orders are
    complex conjugates of each other. It suffices to consider the event
    $\Omega=\{v^0\prec v^1\}$.

    On $\Omega$ use the exact identity $K_{v^0}^m=\nu_m*K_{v^0}^{m+1}$. Write $\tau_0=b+u$,
    averaging $b$ with law $\nu_m$ and summing $u$ against the signed kernel $K_{v^0}^{m+1}$.
    Put $\tau_1=h+u$. By \eqref{eq:longshift} replace $K_{v^1}^m(h+u)$ by $K_{v^1}^m(h)$ at cost
    at most $\varepsilon\|K_{v^0}^{m+1}\|_{\ell^1}\le2\varepsilon$. Writing $x=y+\iota_q u$ in
    the summand, we obtain the main term
    \begin{equation}\label{eq:mainkernel}
        \E_{v^0,v^1,y,b}\1_\Omega c(v^0)\overline{c(v^1)}\sum_{u,h}K_{v^0}^{m+1}(u)K_{v^1}^m(h)
        G(v^0,x+\iota_q b)\overline{G(v^1,x+\iota_q h)}.
    \end{equation}
    To apply the definition of $B_{m+1}$ we sample the second kernel and regroup the factors.
    Take $e$ uniform on $\{1,2\}$ and $\xi$ uniform on $[0,1)$, independently of one another and
    of all previous variables. As in Section~\ref{sec:prelim}, choose $\Phi_m$ so that for each
    fixed $w\in E$ and $e$ the law of $\Phi_m(w,e,\xi)$ is $\mu_{w,e}^m$. Outside $E$ set
    $\Phi_m=0$. Then
    \[
        \sum_h K_w^m(h)\phi(h)=2\1_E(w)\E_{e,\xi}(-1)^{e-1}\phi(\Phi_m(w,e,\xi)).
    \]
    Substitute into \eqref{eq:mainkernel} and fix $b,v_i^1,e,\xi$. Write $v=v^0$, $w=v^1$ and
    $h=\Phi_m(w,e,\xi)$. Here $w_i$ is fixed and $w_j=v_j$ for $j\ne i$, so both $w$ and $h$
    depend only on $v_{\widehat i}$. We keep $\1_\Omega$ in the integrand and integrate $v$
    against its original product law. Absorb $\1_\Omega\1_E(w)c(v)\overline{c(w)}(-1)^{e-1}$
    into a coefficient of modulus at most one. This coefficient may depend on all of $v$,
    whereas neither $h$ nor $b$ depends on $u$.

    We check that the two products in \eqref{eq:mainkernel} can be written using only the
    positions in $\mathcal I_{m+1}$. These are $(j,q)$ with $j>i$ and $(j,l)$ with $l>q$. Since
    $b$ is fixed, the factors in the first copy of $G$ may be left in their original positions.

    In the conjugate copy there are two cases. At $(j,q)$ with $j>i$ the factor omits $x_q$, so
    the translation by $h$ has no effect. It depends on $w_{\widehat j}$ and hence still omits
    $v_j$, so it stays at $(j,q)$. At $(j,l)$ with $l>q$ the factor still omits $x_l$, but may
    depend on $v_j$ through $h$. Both $w$ and $h$ omit $v_i$. Thus for each $l>q$ we can
    multiply all conjugate factors in column $l$ into the first copy at $(i,l)$. The resulting
    product has modulus at most one and omits both $v_i$ and $x_l$. The position $(i,l)$ is
    still available because every row of column $l>q$ belongs to $\mathcal I_{m+1}$. When $i=P$
    the current column is exhausted, and the last such move, at $q=d-1$, leaves only column $d$.

    If $i<P$, then $q_{m+1}=q$ and $u$ is already in the required coordinate. If $i=P$, then
    $q_{m+1}=q+1$, including the case $m+1=D$. In this case put $y'=y+\iota_q u-\iota_{q+1}u$ in
    the average over $y$. As above, by \eqref{eq:Wshift} the cost after summing against
    $K_v^{m+1}$ is at most $4\varepsilon$. Averaging again in $b,v_i^1,e,\xi$ and including the
    factor $2$ from the signed kernel, we see that \eqref{eq:mainkernel} is bounded in modulus
    by $2(B_{m+1}+4\varepsilon)$. Replacing the translated kernel by $K_{v^1}^m$ costs
    $2\varepsilon$ for each order. Thus
    \[
        B_m^2\le4\gamma+2\big(2\varepsilon+2(B_{m+1}+4\varepsilon)\big)
        =4\gamma+20\varepsilon+4B_{m+1}.
    \]
    This proves \eqref{eq:simplerecur}. Put $a=\gamma+\varepsilon$. For $a\le1$, backward
    induction from $B_D=0$ gives $B_m\le 8a^{2^{-(D-m)}}$. Indeed, $a\le a^{2^{-(D-m-1)}}$ and
    $20+4\cdot8\le8^2$. For $a>1$ use $B_0\le2$. This proves \eqref{eq:simplex}.
\end{proof}

\Needspace{8\baselineskip}
\pdfbookmark[2]{Haar sampling on a torus quotient}{sec:haarsampling}
To average an arbitrary bounded function of time, we need an approximation to the uniform
distribution on an interval of integers. We first state an elementary lemma about integer
translates.

\begin{lemma}\label{lem:offsetavg}
    Let $1\le N\le U$ be integers and let $n,y$ be independent and uniform on $[1,N]\cap\Z$ and
    $[1,U]\cap\Z$, respectively. If $e\colon\Z\to\Z$ satisfies $|e(l)|\le a$ for a nonnegative
    integer $a$, then
    \begin{equation}\label{eq:offsetavg}
        \|\operatorname{Law}(n+e(n-y))-\mu_{[1,N]\cap\Z}\|_{\ell^1}\le8a/N.
    \end{equation}
\end{lemma}
The proof is given in Appendix~\ref{app:haar}.

We now construct the measures used in Lemma~\ref{lem:simplex}. We allow $D$ convolution steps,
since we shall apply the construction with different numbers of steps.

\begin{lemma}\label{lem:haarsampling}
    Fix positive integers $d,s$ and an integer $D\ge0$. Let $1\le M_*\le U$ be integers, and let
    $L\subseteq\R^s=\R\times\R^{s-1}$ be the integer span of a basis with integral time
    coordinates. Assume that the rounding map $\pi_L$ of Section~\ref{sec:prelim} satisfies
    \begin{equation}\label{eq:coverrad}
        |t(\pi_L(x)-x)|\le\chi M_*,\qquad
        \|z(\pi_L(x)-x)\|_\infty\le\chi,\qquad \chi\le\lambda^{D+4},
    \end{equation}
    where $0<\lambda<1$ and $(D+1)s\lambda\le1/100$. When $s=1$, omit the spatial coordinates.
    There are finitely supported probability measures $\vartheta$ and $\nu_m$ $(0\le m<D)$ on
    $L$ with the following property. For each integer $N\in[M_*,U]$ one can choose finitely
    supported probability measures $\mu_{N,m}$ $(0\le m\le D)$ on $L$ so that the following
    assertions hold simultaneously for all these lengths.
    \begin{enumerate}[label=(\roman*),leftmargin=*]
        \item $\mu_{N,m}=\nu_m*\mu_{N,m+1}$ for $0\le m<D$. Each $\mu_{N,m}$ is supported in
            $|t|\le2U$, $\|z\|_\infty\le2$, and $\vartheta$ in $|t|\le U/\lambda+\chi M_*$,
            $\|z\|_\infty\le1/\lambda+\chi$.
        \item If $M_*\le N'\le\lambda N$ and $u\in\supp\mu_{N',m+1}$, then
            $\|\tau_u\mu_{N,m}-\mu_{N,m}\|_{\ell^1}\le C_Ds\lambda$ for $0\le m<D$. For $a\in L$
            with $|t(a)|\le2U$ and $\|z(a)\|_\infty\le2$,
            $\|\tau_a\vartheta-\vartheta\|_{\ell^1}\le Cs\lambda$.
        \item Let $y$ be uniform on $[1,U]\cap\Z$. For any integral random variables
            $Y_1,\ldots,Y_d$ with $\sum_qY_q=y$, put $p_q=\pi_L(-Y_q,0)$ and $p=\sum_qp_q$. If
            $\tau\sim\mu_{N,0}$ is independent of these variables, then
            \begin{equation}\label{eq:samplegoal}
                \|\operatorname{Law}(y+t(p+\tau))-\mu_{[1,N]\cap\Z}\|_{\ell^1}\le C_{D,d}s\lambda.
            \end{equation}
    \end{enumerate}
\end{lemma}

The proof is given in Appendix~\ref{app:haar}.

For pairs of lengths in $[M_*,U]$, set $K_v^m=\mu_{N_1(v),m}-\mu_{N_2(v),m}$ on $E$ and zero
otherwise. Suppose that $v\prec w$ implies $\max_e N_e(v)\le\lambda\min_e N_e(w)$. For
$0\le m<D$, every point of $\supp K_v^{m+1}$ belongs to the support of at least one of the two
short measures. For each of these points, the translation estimate in
Lemma~\ref{lem:haarsampling}(ii) applies to both long measures defining $K_w^m$. By the triangle
inequality their difference has translation error at most $2C_Ds\lambda$. Together with (i) and
the estimate for $\vartheta$, this verifies \eqref{eq:kernelidentity}--\eqref{eq:Wshift} with
$\varepsilon=C_D's\lambda$. These kernel estimates also hold if we stop at any integer
$0\le D'\le D$, using $\mu_{N,D'}$ as the last measure. We verify \eqref{eq:lineconflict} and
the two omissions separately in each application.

\pdfbookmark[2]{An oscillation estimate for products}{part-15}
We now apply the preceding lemmas to products of dual functions. In the presence of a periodic
weight we shall introduce one more auxiliary variable so that the weight, like each of the other
factors, omits an auxiliary variable and a time coordinate. Fix positive integers $k,d$ and let
$D_1,\ldots,D_J$ be a finite list of dual functions. To each $D_j$ we associate an index
$i_j\in[k]$, a prime modulus $p_j$ and a regular Bohr set
$B_j=B(\Gamma_j,w_j)\subseteq\Z/p_j\Z$, of rank $r_j=|\Gamma_j|$, such that
\begin{equation}\label{eq:dualstructured}
    D_j(z)=\E_{h_{j,1},\ldots,h_{j,d}\in B_j}\prod_{q=1}^d b_{j,q}(z+h_{j,q},(h_{j,l})_{l\ne q}),\qquad
        |b_{j,q}|\le1.
\end{equation}
The samples are independent, and the functions are extended to $\Z$ with the respective prime
periods. The indices $i_j$ need not be distinct. For a fixed sublist
$\mathcal J\subseteq\{1,\ldots,J\}$, consider a periodic weight $u\colon\Z\to\C$ with $|u|\le1$
and period $W\in\N$. Fix $\iota\in\{0,1\}$. When $\iota=0$, require $u=1$ and $W=1$. When
$\iota=1$, allow any such periodic weight (including the unit weight). Put
\begin{equation}\label{eq:weightedprod}
    P_N(x)=\E_{1\le n\le N}u(n)\prod_{j\in\mathcal J}D_j(x+i_j n).
\end{equation}
For the full list put
\[
    P=kd+\iota,\qquad R=\iota+\sum_{j=1}^J(r_j+1),\qquad
    B=\iota+\log W+\sum_{j=1}^J(r_j+1)(1+\log(1/w_j)).
\]
We fix $\iota$ and $W$ for the whole list. The sublist and the weight $u$ may vary subject to
these conditions. A conjugation can be included in the factors $b_{j,q}$, and a repeated
function is listed with multiplicity. In Proposition~\ref{prop:structured} and its proof all
constants and polynomial bounds depend only on $k$ and $d$.
\begin{proposition}\label{prop:structured}
    Let $b\ge1$ and let $\calT$ be a finite strictly increasing list of positive integers, with
    at most $b$ lengths in each dyadic scale $[2^l,2^{l+1})$. Put $\kappa=2^{-Pd}$. Given
    $0<\theta,\eta\le1/2$ there exist $W_0,L_*\ge2$ satisfying
    \begin{equation}\label{eq:stablecomplex}
        W_0\le\poly(R+B+b+\log(2/(\theta\eta))),\qquad \log L_*\le W_0,
    \end{equation}
    such that, after deleting at most $W_0$ lengths from $\calT$, the remainder consists of at
    most $R+2$ segments, each consecutive in the original list. We call these segments stable.
    They and the constants work simultaneously for all subproducts, choices of conjugation and
    admissible weights of period $W$.

    Take a nonempty stable segment or a consecutive subsegment with largest length $U$. Let
    $J_0\subseteq\Z$ be an integer interval with $U\le|J_0|\le2U$, and specify $N_x\le M_x$ in
    this segment for each $x\in X\subseteq J_0$. Call $x,y$ conflicting if neither
    $L_*M_x\le N_y$ nor $L_*M_y\le N_x$ holds. For $\gamma\ge0$, if at most $\gamma|J_0|^2$
    ordered pairs in $X^2$ conflict, then
    \begin{equation}\label{eq:structuredmean}
        \frac1{|J_0|}\sum_{x\in X}|P_{N_x}(x)-P_{M_x}(x)|\le C\gamma^{2\kappa}+\theta\eta.
    \end{equation}
    In particular, if each difference has modulus at least $\theta$, then
    $|X|/|J_0|\le C\theta^{-1}\gamma^{2\kappa}+\eta$. One may check the hypothesis with any
    larger separation constant, since increasing $L_*$ can only enlarge the set of conflicting
    pairs.

    Furthermore, fix any integer $x$. Suppose a family of pairwise disjoint consecutive segments
    of $\calT$ each contains two lengths for which the difference of the corresponding values of
    $P_N(x)$ has modulus at least $\theta$. The number of these segments is at most
    \begin{equation}\label{eq:structured_point}
        V(R+B+b+\theta^{-1}),
    \end{equation}
    where $V$ is a fixed polynomial independent of $\eta,x,|\calT|$. More generally, for a
    linear combination $H_N(x)=h(x)+\sum_\nu c_\nu P_{\nu,N}(x)$ of the permitted structured
    products with $\sum_\nu|c_\nu|\le B_0$, $B_0\ge1$, the same bound on the number of segments
    holds with $V(R+B+b+B_0/\theta)$.
\end{proposition}

\begin{proof}
    If $\calT$ is empty, take $W_0=L_*=2$ and no stable segments. If $\iota=0$ and the list of
    dual functions is empty, the products are constant. We may then take $\calT$ itself as the
    only stable segment and $W_0=L_*=2$. In the remaining cases put $A_0=100(2P+2d+k+10)$.

    On each stable segment we need common translations divisible by $W$ and a small fundamental
    domain as in Lemma~\ref{lem:haarsampling}. The exponent $2^{-P(d-1)}=2^P\kappa$ in
    Lemma~\ref{lem:simplex} is at least $2\kappa$, as required for the first term of
    \eqref{eq:structuredmean}. To make the error at most $\theta\eta$, put
    \begin{equation}\label{eq:lambda}
        \lambda=\frac{c_1(\theta\eta)^{1/\kappa}}{R+2},\qquad
        \sigma=\frac{\lambda}{100dC_0(R+1)},\qquad
        \xi=\frac{\lambda^{Pd+6}}{10^4 A_0(R+2)^2},\qquad L_*=\lambda^{-1}.
    \end{equation}
    Here $c_1>0$ depends only on the fixed parameters and is small enough that
    $(P(d-1)+1)(R+1)\lambda\le1/100$. We begin with a lattice which records all the congruences
    at once. Put $r=\sum_jr_j$. For each $\chi\in\Gamma_j$ choose a real representative
    $\beta_{j,\chi}$ of $\chi^*(i_j)$. Define the lattice of full rank
    $\mathscr L\subseteq\R^{1+r}$ by
    \[
        t\in W\Z,\qquad m_{j,\chi}=\frac{t\beta_{j,\chi}-u_{j,\chi}}{\sigma w_j},\quad u_{j,\chi}\in\Z.
    \]
    This lattice is the image of $W\Z\times\Z^r$ under an invertible linear map. For fixed $t$,
    at most one point satisfies $\norm{m}_\infty\le1$, since $2\sigma w_j<1$ in each coordinate.
    At such a point $\|t\beta_{j,\chi}\|_{\T}\le\sigma w_j$ for every $\chi\in\Gamma_j$. Thus
    $i_j t\bmod p_j\in(B_j)_\sigma$ and \eqref{eq:regularshift} gives
    \begin{equation}\label{eq:commoninteger}
        \norm{\tau_{i_j t}\mu_{B_j}-\mu_{B_j}}_{\ell^1}\le2C_0(r_j+1)\sigma,\quad 1\le j\le J.
    \end{equation}

    Put $A=W\xi^{-1}\prod_j(2/(\xi\sigma w_j))^{r_j}$. For every positive integer $N$,
    \begin{equation}\label{eq:pigeon}
        \#\{(t,m)\in\mathscr L:|t|\le\xi N,\norm{m}_\infty\le\xi\}\ge N/A.
    \end{equation}
    Consider the torus points $(t\beta_{j,\chi}\bmod 1)_{j,\chi}$ for
    $t=0,W,\ldots,\lfloor\xi N/W\rfloor W$. In coordinate $(j,\chi)$, partition the circle into
    at most $2/(\xi\sigma w_j)$ arcs of length at most $\xi\sigma w_j$. Choose a class of
    largest cardinality and subtract one fixed time in this class from all the times in the
    class. By the pigeonhole principle we obtain at least $N/A$ distinct lattice points
    satisfying the required inequalities. Since $\lambda^{-1}\ge R+2$, both $\log(1/\xi)$ and
    $\log(1/\sigma)$ are $O(1+\log(1/\lambda))$. Thus
    \begin{equation}\label{eq:logA}
        \log A\le C(B+(R+1)(1+\log(1/\lambda))).
    \end{equation}

    Discard lengths $N<4A$. For the remaining $N$ consider the increasing subspaces
    \[
        V_N=\operatorname{span}_{\R}\{(t,m)\in\mathscr L:|t|\le\xi N,\norm{m}_\infty\le\xi\}.
    \]
    By \eqref{eq:pigeon} and uniqueness at each time with small spatial component, $V_N$
    contains a vector with nonzero time coordinate. The nested spaces have dimension at most
    $1+r\le R+1$. Each strict inclusion increases the dimension, so the list splits into at most
    $R+2$ consecutive segments on which $V_N$ is constant.

    Fix a segment with common subspace $V_0$ and smallest and largest lengths
    $M_*,N_{\mathrm{end}}$. We shall choose independent lattice vectors at scale $M_*$ and a
    time direction at scale $N_{\mathrm{end}}$. By \eqref{eq:pigeon}, some lattice point
    $(t_*,m_*)$ among the generators of $V_{N_{\mathrm{end}}}$ satisfies
    $|t_*|\ge N_{\mathrm{end}}/(4A)$. Indeed, if all their time coordinates had smaller modulus,
    uniqueness at each integer time would bound their number by
    $N_{\mathrm{end}}/(2A)+1\le 3N_{\mathrm{end}}/(4A)<N_{\mathrm{end}}/A$, contradicting
    \eqref{eq:pigeon}, since $N_{\mathrm{end}}\ge4A$. Set $b_*=m_*/t_*$. Then $(1,b_*)\in V_0$
    and $\norm{b_*}_\infty\le4A/N_{\mathrm{end}}$. Discard lengths
    $N>\lambda N_{\mathrm{end}}/(4AA_0)$ and call the remaining part, if nonempty, a stable
    segment. Since only a final part is removed here, each stable segment is consecutive in the
    original list. Each dyadic scale contains at most $b$ lengths, so the total number of
    discarded lengths and $\log L_*$ are at most
    $W_0=\left\lceil C(R+3)b(1+\log(AA_0/\lambda))\right\rceil$. By \eqref{eq:lambda} and
    \eqref{eq:logA}, this proves \eqref{eq:stablecomplex}.

    Fix a stable segment or a consecutive subsegment with largest length $U$, retaining $M_*$
    from the original segment as a lower bound. We have $\norm{b_*}_\infty U\le\lambda/A_0$. Let
    $s=\dim V_0$ and choose a linear isometric embedding $O\colon\R^{s-1}\to\R^r$ whose image is
    the spatial projection of the subspace of $V_0$ with zero time coordinate. Use the map
    \begin{equation}\label{eq:coords}
        (t,z)\longmapsto\left(t,t b_*+\frac{\lambda}{A_0\sqrt{R+1}}Oz\right)
    \end{equation}
    to identify $\R^s$ with $V_0$. From the generators of $V_{M_*}$ choose $s$ linearly
    independent vectors and denote their preimages under \eqref{eq:coords} by $e_1,\ldots,e_s$.
    Put $L=\sum_{j=1}^s\Z e_j$. The image of $L$ is a full rank sublattice of
    $\mathscr L\cap V_0$. In particular $t(L)\subseteq W\Z$. This one lattice is used for the
    entire list of dual functions.

    We claim that its rounding map satisfies \eqref{eq:coverrad} with
    \begin{equation}\label{eq:chi0}
        \chi_0=\lambda^{Pd+4}.
    \end{equation}
    Indeed, each $e_j$ has $|t|\le\xi M_*$. By \eqref{eq:coords} and
    $\norm{b_*}_\infty M_*\le\lambda/A_0$, we have $\|m-tb_*\|_\infty\le 2\xi$ for its image
    $(t,m)$. Since $O$ is an isometry for the Euclidean norm and $r\le R$, this gives
    $\|z\|_2\le 2A_0(R+1)\xi/\lambda$. In the scaled coordinates $(t/M_*,z)$ the radius of the
    centered fundamental parallelepiped of $L$ is at most
    \[
        \frac{s}{2}\left(\xi+\frac{2A_0(R+1)\xi}{\lambda}\right)
        \le\frac{2A_0(R+2)^2\xi}{\lambda}\le\chi_0.
    \]
    This verifies the required bound without a choice of basis for the entire lattice
    $\mathscr L\cap V_0$. Apply Lemma~\ref{lem:haarsampling} with $D=P(d-1)$, $\chi=\chi_0$ and
    the lattice $L$ just constructed. Its hypotheses follow from \eqref{eq:chi0} and the choice
    of $\lambda$. In particular $\chi_0\le\lambda^{D+4}$. Use the same measures $\mu_{N,m}$ and
    $\vartheta$ for all products in the list.

    For a uniform integer $y\in[1,U]$, write $y=\sum_{q=1}^d Y_q$ with integral $Y_q$ satisfying
    $|Y_q|\le(P+k+2)U$, and put $p_q=\pi_L(-Y_q,0)$. Each $p_q$ depends only on $Y_q$.
    Independently sample $\tau\sim\mu_{N,0}$ and $u_2,\ldots,u_d\sim\vartheta$, and set
    $u_1=\tau-\sum_{q=2}^d u_q$. Write $\bm u=(u_1,\ldots,u_d)$ to distinguish this tuple from
    the periodic weight $u$. By \eqref{eq:samplegoal} the time variable
    \begin{equation}\label{eq:sumtime}
        n=y+\sum_{q=1}^d t(u_q+p_q)
    \end{equation}
    has a distribution whose $\ell^1$ distance from the uniform distribution on $[1,N]\cap\Z$ is
    at most $C_{P,d}s\lambda$. This estimate holds after averaging in $y$ for any of the
    indicated decompositions. For fixed $y$ the sampled time is confined to the residue class
    $y\bmod W$.

    We shall also need to estimate the effect of the shifts in \eqref{eq:sumtime} on the Bohr
    measures and on the periodic weight. For $q\ge2$ we have $|t(u_q)|\le U/\lambda+\chi_0 M_*$
    and $\|z(u_q)\|_\infty\le1/\lambda+\chi_0$. For $u_1$ we sum these bounds over $q\ge2$ and
    add the corresponding bounds $2U$ and $2$ for $\tau$ from Lemma~\ref{lem:haarsampling}(i).
    Since $|t(p_q)+Y_q|\le\chi_0 M_*$ and $\|z(p_q)\|_\infty\le\chi_0$ by \eqref{eq:coverrad},
    it follows for every $q$ that
    \[
        |t(u_q+p_q)|\le(d+P+k+4)U/\lambda,\qquad
        \|z(u_q+p_q)\|_\infty\le(d+2)/\lambda.
    \]
    As $\|Oz\|_\infty\le\|z\|_2\le\sqrt{R+1}\|z\|_\infty$ and
    $\norm{b_*}_\infty U\le\lambda/A_0$, \eqref{eq:coords} bounds each spatial coordinate in
    $\mathscr L$ by $(2d+P+k+6)/A_0<1$. Thus every integer $t(u_q+p_q)$ satisfies
    \eqref{eq:commoninteger}, permitting the coordinatewise translation of direction samples in
    the dual functions. Moreover each time shift is a multiple of $W$, so the weight is
    independent of the time coordinates. In fact,
    \begin{equation}\label{eq:periodremoved}
        u\left(y+\sum_{q=1}^d t(u_q+p_q)\right)=u(y).
    \end{equation}

    We now write each factor in the form required by Lemma~\ref{lem:simplex}. Write
    $z_i^*=x+i y$ for $i\in[k]$ and $t_l=t(u_l+p_l)$. Expand all dual functions by
    \eqref{eq:dualstructured} using independent samples for each $j$. The $q$th factor of the
    $j$th dual function at time \eqref{eq:sumtime} is
    \[
        b_{j,q}\left(z_{i_j}^*+i_j\sum_l t_l+h_{j,q},(h_{j,l})_{l\ne q}\right).
    \]
    For every $j,l$ replace $h_{j,l}$ by $h_{j,l}-i_j t_l$. Conditional on the outer variables,
    \eqref{eq:commoninteger} bounds the total error from changing these sampling distributions
    by $2C_0d\sum_{j\in\mathcal J}(r_j+1)\sigma\le\lambda$. The $q$th factor becomes
    \begin{equation}\label{eq:missing}
        b_{j,q}\left(z_{i_j}^*+i_j\sum_{l\ne q}t(u_l+p_l)+h_{j,q},
        (h_{j,l}-i_j t(u_l+p_l))_{l\ne q}\right).
    \end{equation}
    Neither argument involves $u_q$ or $p_q$. As in Lemma~\ref{lem:simplex}, we regard
    $u_1,\ldots,u_d$ as separate variables in the definition of the factors. The relation
    between them is imposed only in taking the average.

    For the second missing coordinate, choose independent auxiliary variables so that $x+i y$
    and all $p_l$ with $l\ne q$ omit $v_{i,q}$. Sample $v_{i,q}\in[1,U]\cap\Z$ independently and
    uniformly for $1\le i\le k,1\le q\le d$, a total of $kd$ variables. If $\iota=1$, also
    sample $v_0\in[1,U]\cap\Z$ independently and uniformly. Otherwise $v_0$ is the constant
    zero. There are $P=kd+\iota$ independent auxiliary variables in all. Independently sample
    uniform integers
    \[
        x_0\in[\min J_0,\max J_0+(k^2d+\iota)U],\qquad y_0\in[1-kdU,U].
    \]
    Define
    \begin{equation}\label{eq:aux}
        \begin{aligned}
            x &=x_0-v_0-\sum_{i,q}i v_{i,q}, & y &=y_0+\sum_{i,q}v_{i,q}, \\
            Y_q &=\sum_i v_{i,q}+\1_{\{q=1\}}y_0. & &
        \end{aligned}
    \end{equation}
    We have $\sum_qY_q=y$ and $|Y_q|\le(kd+k)U$ for all $q$, so each $Y_q$ satisfies the
    required size bound. Moreover $z_i^*=x_0-v_0+i y_0+\sum_{l,q}(i-l)v_{l,q}$ omits every
    $v_{i,q}$. For $l\ne q$, $p_l=\pi_L(-Y_l,0)$ depends only on $y_0$ and column $l$. Thus the
    factor in \eqref{eq:missing} omits both $v_{i_j,q}$ and $u_q$. Put it in row $(i_j,q)$ and
    column $q$. If $\iota=1$, put the weight $u(y)$ from \eqref{eq:periodremoved} in row $0$ and
    column $1$, since it omits $v_0$ and every time coordinate. If $\iota=0$ there is no such
    row. Multiply factors in each position and put $1$ in the empty positions. These formulas
    define the factors on the entire product space. In particular, we keep the same formulas
    when $x\notin X$ or $y\notin[1,U]$. We impose the restrictions on $x,y$ only in the
    coefficient and the kernels below.

    We first prove \eqref{eq:structuredmean}. The mean estimate is immediate if $X=\varnothing$,
    so assume $X\ne\varnothing$. Fix $X,N_x,M_x$ and choose unimodular $\omega_x$ such that
    $\omega_x(P_{N_x}(x)-P_{M_x}(x))=|P_{N_x}(x)-P_{M_x}(x)|$, setting the phase to zero outside
    $X$. Let $E$ be the event that $x\in X$ and $1\le y\le U$.

    For fixed auxiliary variables, \eqref{eq:aux} gives $x_0=x+v_0+\sum_{i,q}i v_{i,q}$ and
    $y_0=y-\sum_{i,q}v_{i,q}$. Since $0\le v_0+\sum_{i,q}i v_{i,q}\le(k^2d+\iota)U$, each
    $(x,y)\in J_0\times[1,U]$ has exactly one preimage $(x_0,y_0)$ in the sampling intervals.
    Hence
    \begin{equation}\label{eq:probE}
        \Pr(E)=\frac{|X|U}{(|J_0|+(k^2d+\iota)U)(kd+1)U}\ge c_2\frac{|X|}{|J_0|}.
    \end{equation}
    For fixed $v$, each pair in $X\times[1,U]$ has the same probability by the preceding
    bijection. Hence, conditional on $E$ and $v$, the law of $(x,y)$ is
    $\mu_X\otimes\mu_{[1,U]}$. Fixing $x$ determines $N_x$ and $M_x$, while $y$ is still
    uniformly distributed on $[1,U]$. Note that $v$ determines $Y_q$ for $q>1$, but $Y_1$ may
    depend on $y$. This is precisely the situation allowed in Lemma~\ref{lem:haarsampling}(iii).
    Conditionally on $E,v,x$, take $N=N_x$ or $N=M_x$ and average the product first over $y$ and
    the time samples. By \eqref{eq:samplegoal}, its expectation differs from $P_N(x)$ by at most
    $C_{P,d}s\lambda$, since the product is bounded by one. The further change of the Bohr
    measures leading to \eqref{eq:missing} costs at most $\lambda$, even conditionally on the
    time samples. Thus the approximation error, after averaging on $E$, is at most
    $C_{P,d}s\lambda$ for each endpoint. This use of the conditional law is confined to the
    approximation. For cancellation we return to the original product law and keep $\1_E$ in the
    integrand. We can then fix $x_0,y_0$ and the Bohr samples before averaging in $v$.

    Apply \eqref{eq:sumtime} and \eqref{eq:missing} to $P_{N_x}-P_{M_x}$, multiply by
    $\omega_x\1_E$ and average. Let $H$ denote all Bohr samples. For $0\le m\le D$, put
    $K_v^m=\mu_{N_x,m}-\mu_{M_x,m}$ on $E$ and zero otherwise. The main term is
    \begin{equation}\label{eq:applysimplex}
        I_*=\E_{x_0,y_0,H}\E_v \1_E\omega_x
        \sum_{\tau\in L}K_v^0(\tau)\E_{u_2,\ldots,u_d}
        \prod_{\substack{\alpha\in\mathcal I\\q\in[d]}}
        F_{\alpha,q}(v_{\widehat\alpha},{\bm u}_{\widehat q}).
    \end{equation}
    Here $\mathcal I$ consists of the pairs $(i,l)\in[k]\times[d]$ and, if $\iota=1$, the
    additional index $0$. Thus $|\mathcal I|=P$. We impose $u_1=\tau-\sum_{q=2}^d u_q$ only when
    evaluating this average. Each $F_{\alpha,q}$ is defined before imposing that constraint, so
    for fixed $x_0,y_0,H$ the two coordinate omissions in \eqref{eq:missing} hold on the entire
    product space. By the choice of the phases and the preceding approximation estimate,
    \[
        \left|I_* - \frac{\Pr(E)}{|X|}\sum_{x\in X}|P_{N_x}(x)-P_{M_x}(x)|\right|
        \le C_{P,d}s\lambda\Pr(E).
    \]
    Using \eqref{eq:probE}, we conclude that
    \begin{equation}\label{eq:largeI}
        \frac{c_2}{|J_0|}\sum_{x\in X}|P_{N_x}(x)-P_{M_x}(x)|\le |I_*|+C_{P,d}s\lambda.
    \end{equation}

    To apply Lemma~\ref{lem:simplex}, we change the order of summation and fix $x_0,y_0,H$
    first. Fix all but one of the auxiliary coordinates. By \eqref{eq:aux}, $x$ is an affine
    function of the remaining coordinate, with slope $-i$ for $v_{i,q}$ and $-1$ for $v_0$. In
    either case the slope is nonzero. Thus two independent choices of the remaining coordinate
    which give points in $E$ with conflicting endpoints determine an ordered conflicting pair in
    $X^2$, and the map to these pairs is injective. There are at most $\gamma|J_0|^2$ such pairs
    among the $U^2$ possible choices. The probability in \eqref{eq:lineconflict} is therefore at
    most $\gamma|J_0|^2/U^2\le4\gamma$, with no conditioning on $E$.

    For $v,w\in E$ put $v\prec w$ if $L_*M_{x(v)}\le N_{x(w)}$, where $L_*=\lambda^{-1}$. As
    $L_*>1$, the two orders are mutually exclusive. The kernel hypotheses of
    Lemma~\ref{lem:simplex} hold with $\varepsilon=C_D's\lambda$ by
    Lemma~\ref{lem:haarsampling}(i)--(ii). Each factor in \eqref{eq:applysimplex} has the two
    required omissions. Also, $|\1_E\omega_x|\le1$. By \eqref{eq:simplex} and
    $2^{-P(d-1)}\ge2\kappa$, the inner expression of \eqref{eq:applysimplex} is bounded by
    $C_{P,d}(4\gamma+s\lambda)^{2\kappa}$ (use the trivial bound two when $4\gamma+s\lambda>1$).
    Since $2\kappa\le1$, we may separate the two terms. Restore the average and use
    \eqref{eq:largeI}, $s\le R+1$ and $(R+1)\lambda\le1$ to obtain
    \[
        \frac1{|J_0|}\sum_{x\in X}|P_{N_x}(x)-P_{M_x}(x)|\le C_1\gamma^{2\kappa}+C_2((R+1)\lambda)^\kappa.
    \]
    By the choice of $\lambda$, $((R+1)\lambda)^\kappa\le c_1^\kappa\theta\eta$. Choose $c_1$
    with $C_2 c_1^\kappa\le1$. This proves \eqref{eq:structuredmean}. The density estimate
    follows on dividing by $\theta$. To prove the estimate at a fixed point, consider
    $H_N=h+\sum_\nu c_\nu P_{\nu,N}$, including the case $H_N=P_N$, $B_0=1$. Repeat the lattice
    construction and the division into stable segments with $\theta/B_0$ in place of $\theta$
    and $\eta=1/2$. Fix $x$ and choose two lengths in each member of the family for which the
    difference of the values of $H_N$ has modulus at least $\theta$. At most $W_0$ segments
    contain discarded lengths and at most $R+1$ others cross a boundary between stable segments.
    Every remaining member of the family lies in one stable segment.

    In a stable segment of largest length $U$, retain one witnessing pair $N_j<M_j$ for each
    member of the family. Take a maximal collection of $m$ such pairs, any two of which satisfy
    $L_*M_j\le N_l$ or $L_*M_l\le N_j$. If $m>0$, label the selected pairs from $1$ to $m$ and
    take the index $j$ uniformly in this set, independently of $y$ and the Bohr samples. This is
    the sole auxiliary variable. Put $j\prec l$ if $L_*M_j\le N_l$. Two independent indices
    conflict precisely when they coincide, an event of probability $1/m$. Choose $y$ uniformly
    on $[1,U]\cap\Z$, put $Y_1=y$ and $Y_q=0$ for $q>1$. For fixed $y$ and Bohr samples, each
    factor in \eqref{eq:missing} omits the pair index and at least one $u_q$. The weight omits
    the index and all the $u_q$. For arbitrary unimodular $\omega_j$, apply
    Lemma~\ref{lem:simplex} with one auxiliary variable, taking
    $K_j^l=\mu_{N_j,l}-\mu_{M_j,l}, 0\le l\le d-1$. These measures are already available since
    $d-1\le P(d-1)$. The convolution and translation conditions are needed only for $l<d-1$, and
    the invariance condition on $\vartheta$ holds also at $l=d-1$. If $d=1$, the kernel has sum
    zero and there is no convolution step. Averaging in $y$ and the Bohr samples and using
    \eqref{eq:sumtime} and \eqref{eq:missing}, we obtain for each term $\nu$
    \[
        \left|\frac1m\sum_{j=1}^m\omega_j(P_{\nu,N_j}(x)-P_{\nu,M_j}(x))\right|
        \le C_{P,d}(m^{-1}+s\lambda)^{2^{-(d-1)}}+C_{P,d}s\lambda.
    \]
    Choose the phase $\omega_j$ so that
    $\omega_j(H_{N_j}(x)-H_{M_j}(x))=|H_{N_j}(x)-H_{M_j}(x)|$, using the same phase for all
    summands. Multiplying by $c_\nu$, summing in $\nu$ and using $\sum_\nu|c_\nu|\le B_0$, we
    see that the right-hand side is at least $\theta/B_0$. Here
    $s\lambda\le c_1(\theta/(2B_0))^{1/\kappa}$ by \eqref{eq:lambda}. Since
    $2^{-(d-1)}\ge\kappa$, subadditivity of the power $2^{-(d-1)}$ shows that the terms
    involving $\lambda$ contribute at most $\theta/(2B_0)$ when $c_1$ is sufficiently small.
    Thus $\theta/(2B_0)\le C_{P,d}m^{-2^{-(d-1)}}$ when $m>0$. In particular
    $m\le(CB_0/\theta)^{2^{d-1}}$ in all cases.

    Fix a selected pair $N<M$. If an earlier witnessing pair $N_j<M_j$ conflicts with it, then
    $N/L_*<M_j<N$. For a later conflicting pair we have $M<N_j<L_*M$. Since the segments are
    disjoint and each dyadic scale has at most $b$ lengths, the total number of such segments is
    at most $2b(2+\lceil\log_2 L_*\rceil)$. By maximality each unselected pair conflicts with a
    selected one. The total number is therefore at most
    \[
        W_0+R+1+(R+2)(CB_0/\theta)^{2^{d-1}}(1+2b(2+\lceil\log_2 L_*\rceil)).
    \]
    At $\eta=1/2$ and threshold $\theta/B_0$, the bounds for $W_0,L_*$ make this quantity
    polynomial in $R+B+b+B_0/\theta$. Taking $B_0=1$ proves \eqref{eq:structured_point}.
\end{proof}

\section{Local approximation and jump counting}\label{sec:approx}
In this section we prove Theorem~\ref{thm:finite} for the integer averages and for periodic
weights. We first state a lemma for counting jumps. We then use Theorem~\ref{thm:detect} to
improve an approximation whenever it fails at a fixed length. By
Proposition~\ref{prop:structured} we can estimate the set of points where the approximation
fails at a length depending on the point.

We call an interval in one of the three nested partitions of Section~\ref{sec:prelim} a node.
For a given partition we say that $(x,N)$ is an interior pair if $x$ satisfies the interior
condition in the node containing it at scale $j(N)$.

\Needspace{5\baselineskip}
\pdfbookmark[2]{An abstract principle for counting jumps}{sec:count}
\begin{lemma}\label{lem:count}
    Fix $\delta>0$ and $s\in\N$. Let $I\subseteq\Z$ and $\calT\subseteq\N$ be nonempty finite
    sets, with $\calT$ ordered increasingly. Let $A_N(x)$, $N\in\calT$, $x\in I$, be
    complex-valued functions and let $g\colon I\to\C$. For each of $s$ partitions specify which
    pairs $(x,N)$ are admissible. For each $x\in I$ and any two lengths $N,M\in\calT$, possibly
    equal, assume that there is a partition in which both pairs $(x,N)$ and $(x,M)$ are
    admissible. For each partition suppose there are functions $H_{m,N}$, $m\ge1$, such that
    \begin{equation}\label{eq:counttelesc}
        A_N(x)-g(x)=\lim_{l\to\infty}\sum_{m=1}^l H_{m,N}(x)
        \quad\text{at every admissible }(x,N).
    \end{equation}
    Fix $t_m>0$ with $2\sum_m t_m<\delta$ and cutoffs $L_m\ge1$. For each $m$ and each
    $N\in\calT$ with $N<L_m$, suppose there is a set $S_{m,N}\subseteq I$, common to all
    partitions, such that at every admissible pair
    \begin{equation}\label{eq:shortabstract}
        N<L_m,\quad |H_{m,N}(x)|>t_m\quad\Longrightarrow\quad x\in S_{m,N}.
    \end{equation}
    Put $s_m=|I|^{-1}\sum_{N\in\calT,\,N<L_m}|S_{m,N}|$.

    For each $m$ and each partition, suppose also that there is a family of finite intervals $J$
    with $\sum_J|J|\le K_m|I|$. For each $x\in I$, the nonempty sets $U_J(x)$ form a partition
    of $\calT\cap[L_m,\infty)$ into consecutive segments of $\calT$, with $U_J(x)=\varnothing$
    if $x\notin J$. There are sets $E_J\subseteq I\cap J$ with $|E_J|\le\rho_m|J|$ and functions
    $H_N^J\colon I\cap J\to\C$ defined for all $N\in\calT$ such that
    \begin{align}
        H_N^J(x) &=H_{m,N}(x),\quad N\in U_J(x), \label{eq:activeidentity} \\
        N\in U_J(x),\quad N\text{ admissible at }x,\quad |H_{m,N}(x)|>t_m
        &\quad\Longrightarrow\quad x\in E_J. \label{eq:activebad}
    \end{align}
    For every interval $J$ in the family and every fixed $x\in I\cap J$, the number of pairwise
    disjoint consecutive segments of $\calT$ each containing $N,M$ with
    $|H_N^J(x)-H_M^J(x)|>2t_m$ is at most $V_m$.

    Then for $e\in\{0,1\}$,
    \begin{equation}\label{eq:abstractcount}
        \E_{x\in I}\left(e\1_{\{\max_{N\in\calT}|A_N(x)-g(x)|>\delta\}}
            +J_{\delta,\calT}(A(x))\right)
        \le\sum_{m\ge1}\big((2+e)s_m+s(2+e+2V_m)K_m\rho_m\big).
    \end{equation}
\end{lemma}
\begin{proof}
    Fix $x\in I$ and choose a family of $\delta$-jumps of maximum cardinality. If $e=1$ and
    $\max_{N\in\calT}|A_N(x)-g(x)|>\delta$, choose also a length at which this inequality holds.
    For each jump choose a partition in which both endpoints are admissible at $x$. For the
    additional length, if any, choose a partition in which it is admissible.

    If every $m$ satisfied $|H_{m,N}(x)-H_{m,M}(x)|\le2t_m$, the bound $2\sum_m t_m<\delta$
    would hold for the difference of the partial sums at $N$ and $M$ truncated at the same index
    and hence for $|A_N(x)-A_M(x)|$ by \eqref{eq:counttelesc}. Thus for each jump choose an $m$
    for which the inequality fails, and an endpoint $N'$ with $|H_{m,N'}(x)|>t_m$. For the
    additional length $N'$ choose $m$ so that the latter inequality holds.

    If $N'<L_m$, then $x\in S_{m,N'}$ by \eqref{eq:shortabstract}. Each length is an endpoint of
    at most two jumps and can be chosen at most once for the maximal deviation. Since $S_{m,N'}$
    is common to all partitions, the mean contribution for this $m$ from lengths below $L_m$ is
    at most $(2+e)s_m$.

    Suppose now that $N'\ge L_m$. In the chosen partition there is a unique $J$ for which
    $N'\in U_J(x)$, and $x\in E_J$ by \eqref{eq:activebad}. Fix the partition, $m,J$ and $x$.
    Since $U_J(x)$ is consecutive, at most one of the jumps assigned to $J$ enters this segment
    and at most one leaves it. For a jump with both endpoints in $U_J(x)$ the values of $H^J$
    differ by more than $2t_m$, by \eqref{eq:activeidentity}. Order these jumps by their left
    endpoints. Successive jumps may share an endpoint. The closed segments corresponding to the
    odd jumps are pairwise disjoint, as are those corresponding to the even jumps. Thus there
    are at most $2V_m$ such jumps. Including the possible additional length, we have at most
    $2+e+2V_m$ contributions. Summing over $x\in E_J$, over $J$ and over the $s$ partitions, and
    dividing by $|I|$, we obtain the bound $s(2+e+2V_m)K_m\rho_m$. The assertion follows on
    summing over $m$.
\end{proof}

\pdfbookmark[2]{Local detection}{part-17}
Fix $k\ge1$ and $\iota\in\{0,1\}$ and put $d=\mathfrak d_{k+\iota}$. We take $u=1$ if $\iota=0$
and allow any weight $u$ with $|u|\le1$ if $\iota=1$. We use $b,S_0,I,\calT$ and the interior
condition of Section~\ref{sec:prelim}. The dual functions below are the periodic extensions of
the functions in \eqref{eq:dualstructured}. All polynomial bounds depend only on $k$.
\begin{lemma}\label{lem:localdetect}
    Let $d=\mathfrak d_{k+\iota}$ and $0<\tau,\eta<1$. Suppose that $N$ belongs to scale $j$.
    Let $J$ be an interval of integers of length $S_j$, with the interior condition taken
    relative to $J$ as in Section~\ref{sec:prelim}. Fix $1\le i\le k$. Let $v_1,\ldots,v_k$ be
    functions on $J$, extended by zero to $\Z$. Suppose that $v_i=r$, $\norm{r}_{L^2(J)}\le2$
    and $|v_h|\le1$ on $J$ for $h\ne i$. If
    \[
        |\{x\in J:x\text{ is interior at }N,\ |A_N^u(v;x)|>\tau\}|\ge\eta|J|,
    \]
    then there is a dual function $D$ of the form \eqref{eq:dualstructured}, with $d$ directions
    on a regular Bohr set $B\subseteq\Z/p\Z$ for some prime $4S_j<p<8S_j$, extended periodically
    to $\Z$, satisfying
    \begin{equation}\label{eq:localdetect}
        \Rea\E_{z\in J}r(z)\overline{D(z)}\ge d_0(\tau),\qquad
        1+\rank B+\log(1/w(B))\le P\left(\frac{1+\log(1/\eta)}{\tau}\right).
    \end{equation}
    Here $P$ is a fixed polynomial. With the exponents of Theorem~\ref{thm:detect} one can take
    $d_0(\tau)=c\tau^{(2-\iota)\mathfrak e_{k+\iota}}$ for a sufficiently small $c>0$ depending
    only on $k$. In particular $d_0(\tau)$ is independent of $\eta$.
\end{lemma}
\begin{proof}
    Let $E$ be the set in the hypothesis. For $x\in E$ all the arguments $x+h n$ with
    $1\le n\le N$ lie in $J$, so the extension outside $J$ is immaterial. By Bertrand's
    postulate \cite[\S1, pp.~181--182]{Ramanujan} choose a prime $4S_j<p<8S_j$. Reduction modulo
    $p$ embeds $J$ in $G=\Z/p\Z$. On the image of $J$ put $V_i=r/2$ and $V_h=v_h$ for $h\ne i$,
    and extend by zero. Then
    \[
        \|V_i\|_{L^2(G)}^2=\frac{|J|}{4p}\|r\|_{L^2(J)}^2\le\frac{|J|}{p},
        \qquad |E|/p\ge\eta/8.
    \]
    Since $p>k$, the integers $1,\ldots,k$ are distinct and nonzero in $G$. Put
    $U_x(n)=\prod_{h=1}^k V_h(x+h n)$. The map $n\mapsto x+i n$ is bijective, so
    $\|U_x\|_2\le\|V_i\|_2\le1$. Since $N<p$, we can assign the value $u(n)$ to the class of $n$
    for $1\le n\le N$ and zero to the remaining classes. We denote this function on $G$ by
    $\1_{[1,N]}u$. Its definition does not require $u$ to be periodic. Thus for $x\in E$ we have
    \[
        \left|\E_{n\in G}(\1_{[1,N]}u)(n)U_x(n)\right|
        =\frac{N}{2p}|A_N^u(v;x)|>c_1\tau,\qquad c_1=(16S_0)^{-1},
    \]
    since $N\ge2^j$ and $p<8S_j=8\cdot 2^j S_0$.

    Suppose first that $\iota=0$. To keep $\mathfrak d_k$ directions, we remove the interval
    cutoff by Fourier expansion. For $t\in G$ put $e_p(t)=e(\widetilde t/p)$, where
    $\widetilde t$ is any integer representative. Divisions by nonzero residues are in
    $\mathbb F_p$. Put $\sigma_\xi=\E_n\1_{[1,N]}(n)e_p(-\xi n)$, with $|\xi|\le(p-1)/2$. Thus
    $\sigma_\xi$ is the Fourier coefficient divided by $p$ in the convention of
    Section~\ref{sec:prelim}. By the geometric sum formula, $|\sigma_0|\le1$ and
    $|\sigma_\xi|\le (2|\xi|)^{-1}$ for $\xi\ne0$. Put $Q=\lceil C_1\tau^{-2}\rceil$ and
    $Q'=\min(Q,(p-1)/2)$. For $\omega(n)=\sum_{|\xi|\le Q'}\sigma_\xi e_p(\xi n)$, Parseval's
    identity and the geometric sum estimate give
    \[
        \norm{\omega-\1_{[1,N]}}_2^2
        =\sum_{Q<|\xi|\le(p-1)/2}|\sigma_\xi|^2\le\frac1{2Q},
        \qquad \sum_{|\xi|\le Q'}|\sigma_\xi|\le C(1+\log Q).
    \]
    The tail is empty if $Q\ge(p-1)/2$. Choose $C_1$ so that $(2Q)^{-1/2}\le c_1\tau/2$. By
    Cauchy--Schwarz, $|\E_n\omega(n)U_x(n)|\ge c_1\tau/2$ for each $x\in E$. Thus
    \[
        \max_{|\xi|\le Q'}|\E_n e_p(\xi n)U_x(n)|
        \ge\frac{c_1\tau}{2C(1+\log Q)}\ge c_2\tau^2.
    \]
    As there are at most $2Q+1$ frequencies, a single $\xi$ gives this bound on a set
    $E'\subseteq E$ with $|E'|/p\ge\eta/(8(2Q+1))\ge c_3\eta\tau^2$. If $k\ge2$, absorb this
    character in one of the bounded functions $V_h$, $h\ne i$, by writing
    $e_p(\xi n)=e_p((\xi/h)(x+h n))e_p(-\xi x/h)$. The last factor preserves the absolute value
    of the correlation. If $k=1$, the same estimate reads
    $|\E_z V_1(z)e_p(\xi z)|\ge c_2\tau^2$. For $\xi\ne0$ apply Lemma~\ref{lem:regular} to the
    Bohr set of frequency $\xi$ and width $1/32$, obtaining a regular set $B$ of width at least
    $1/64$ and at most $1/32$. For $\xi=0$ take $B=G$ with the empty frequency set and width
    $1/32$. Put $D(z)=c\E_{h\in B}e_p(-\xi(z+h))$, where $|c|=1$ is chosen so that the pairing
    $\E_zV_1(z)\overline{D(z)}$ is nonnegative real. This is a dual function with one direction.
    Since $\Rea e_p(\xi h)\ge\cos(2\pi/32)$ for $h\in B$, the pairing is at least
    $\cos(2\pi/32)c_2\tau^2$.

    We apply Theorem~\ref{thm:detect} in the remaining cases. For $\iota=0$ and $k\ge2$, we use
    the $k$ functions after modulation and restrict $x$ to $E'$. For $\iota=1$, we include the
    additional bounded factor $\1_{[1,N]}u$ and let $x$ range over $E$. In both cases the change
    of variables $y=x+i n$ gives $n=(y-x)/i$ and $x+h n=(h/i)\big(y+(i/h-1)x\big)$ for $h\ne i$.
    Absorb each dilation $h/i$ into the corresponding bounded function. If $\iota=1$, evaluate
    the extra function $z\mapsto(\1_{[1,N]}u)(z/i)$ at $y-x$. We take $V_i$ as the first
    function, with slope zero. Since $p>k$, the map $h\mapsto i/h-1$ is injective on $[k]$,
    vanishes only for $h=i$ and never takes the value $-1$. Thus the slopes, including $-1$ when
    $\iota=1$, are distinct.

    In Theorem~\ref{thm:detect} we may therefore use $k+\iota$ functions, threshold
    $c'\tau^{2-\iota}$ and a parameter set of density at least $c'\eta\tau^{2(1-\iota)}$,
    decreasing $c'>0$ if necessary. In the unweighted case the frequency was fixed on $E'$
    before applying the theorem, so the modulated functions do not depend on the parameter $x$.
    In the weighted case the extra function is fixed from the outset. The logarithm of the
    reciprocal density is at most $C+\log(1/\eta)+2\log(1/\tau)$. Hence the complexity is
    polynomial in $(1+\log(1/\eta))/\tau$ and the correlation is at least
    $c\tau^{(2-\iota)\mathfrak e_{k+\iota}}$. For $k=1$ and $\iota=0$ the character test gives
    the same bounds since $\mathfrak d_1=\mathfrak e_1=1$. Conjugating the test and adjusting
    its phase if necessary gives this bound for $\Rea\E_{z\in G}V_i(z)\overline{D(z)}$.
    Returning to $J$ multiplies this pairing by $2p/|J|$, since $V_i=r/2$ on the image of $J$
    and vanishes elsewhere. As $8<2p/|J|<16$, this proves \eqref{eq:localdetect}, with $c$
    reduced so that $d_0(\tau)\le1$.
\end{proof}

\begin{proposition}\label{prop:weightedapprox}
    Fix $\iota\in\{0,1\}$ and $0<\varepsilon,\alpha<1$. Let $f_i\colon\Z\to\C$ satisfy
    $|f_i|\le1$ for $1\le i\le k$, and let $u$ be a periodic weight of period $W$ with
    $|u|\le1$. Assume $u=1$ and $W=1$ if $\iota=0$. Let $\calT$ and $I$ be as above. In each of
    the three nested dyadic partitions consider the top intervals meeting $I$ and their
    descendants down to the smallest grid scale. Among these nodes one can choose a family of
    intervals, called roots, and a tuple $g$ for each root. For each $N\in\calT$ one can choose
    a set $Z_{\varepsilon,\alpha,N}\subseteq I$ common to the three partitions with the
    following properties.

    To each node assign the tuple of the smallest root containing it. For $x\in I$ and
    $N\in\calT$ let $g$ be the tuple of the node containing $x$ at scale $j(N)$ in the chosen
    partition. If $x$ is interior at $N$ in that partition and
    $x\notin Z_{\varepsilon,\alpha,N}$, then $|A_N^u(f;x)-A_N^u(g;x)|\le\varepsilon$. For each
    top interval $I_0$ of each partition, the sum of the lengths of its roots is bounded by
    \begin{equation}\label{eq:rootpacking}
        \sum_{J_0\text{ root in }I_0}|J_0|\le B_*|I_0|.
    \end{equation}
    For every integer interval $J'$ with $|J'|\ge N$, the exceptional set satisfies
    \begin{equation}\label{eq:badlocal}
        |Z_{\varepsilon,\alpha,N}\cap J'|\le C_0'\alpha|J'|,\qquad C_0'=3(1+2S_0).
    \end{equation}
    At each fixed root, $g_i$ is a linear combination of dual functions, with a total list size
    at most $J_*$. For all integers $x$ and all $N\ge1$ the corresponding average has an
    expansion
    \begin{equation}\label{eq:productexp}
        A_N^u(g;x)=\sum_{\nu=1}^{V_0}c_\nu P_{\nu,N}(x),\qquad V_0\le B_0,\quad\sum_\nu|c_\nu|\le B_0,
    \end{equation}
    where the $P_{\nu,N}$ are of the form \eqref{eq:weightedprod}, with weight $u$ and a common
    list of dual functions. Write $R,B$ for its complexity parameters. There is a fixed
    polynomial $P_0$ such that
    \begin{equation}\label{eq:complexapprox}
        \begin{aligned}
            B_*+J_*+B_0 &\le P_0(\varepsilon^{-1}), \\
            R+B &\le P_0\big((1+\log(1/\alpha))/\varepsilon\big)+\log W.
        \end{aligned}
    \end{equation}
    Each dual function has $d=\mathfrak d_{k+\iota}$ directions.
\end{proposition}
\begin{proof}
    We first approximate each function separately. The number of terms and the bound for the
    total length of the roots will be independent of the exceptional density.

    Fix $1\le i\le k$, write $F=f_i$, and let $0<\tau,\eta<1$. At a node $J$ of length $S_j$, we
    seek one function $g$ such that for every $N\in\calT$ in scale $j$ and every fixed choice of
    the other functions bounded by one on $J$,
    \begin{equation}\label{eq:onecol}
        \abs{\{x\in J:x\text{ is an interior point},\ |A_N^u(v;x)|>\tau\}}\le\eta|J|,\qquad v_i=F-g.
    \end{equation}
    Notice that $g$ is independent of $N$ and of the other functions, whereas the exceptional
    set may depend on both. Let $d_0=d_0(\tau)$ be the correlation bound in
    Lemma~\ref{lem:localdetect}. Put $\sigma=d_0/4$ and $c=c(\tau)=d_0^2/8$. At every node we
    use a list of exactly $L=L(\tau)=\lceil96d_0^{-2}\rceil$ terms, allowing zero coefficients.
    None of these parameters depends on $\eta$. We write $g=\sum_{\ell=1}^L h_\ell$, where each
    $h_\ell$ is a scalar multiple of a dual function and its coefficient has modulus at most
    $\sigma$. In particular $|g|\le L$. We seek updates preserving this representation and
    decreasing the ordinary squared error
    \begin{equation}\label{eq:energy}
        E_J(g)=\norm{F-g}_{L^2(J)}^2.
    \end{equation}
    Subdivide a top interval $I_0$ of length $S_{j_{\max}}$ dyadically down to the smallest grid
    scale. Start with the zero list. Each child inherits its parent's final list.

    First reduce the residual norm to at most two. If $R_J=\norm{F-g}_{L^2(J)}>2$, multiply all
    coefficients by $1/R_J$. For $g'=g/R_J$, write $F-g'=(1-1/R_J)F+(F-g)/R_J$. By the triangle
    inequality and convexity of the squared norm,
    \[
        \norm{F-g'}_{L^2(J)}\le (1-1/R_J)\norm F_{L^2(J)}+1\le2,
        \qquad E_J(g')\le (1-1/R_J)+R_J.
    \]
    Hence $E_J(g)-E_J(g')\ge R_J^2-R_J-1+1/R_J>1$. The term count and coefficient bounds are
    preserved. If $R_J\le2$, leave the list unchanged.

    Suppose \eqref{eq:onecol} fails for an allowed length and other functions. We seek a
    replacement of one term of the list such that $E_J(g^{(\ell)})\le E_J(g)-c$. With $r=F-g$,
    Lemma~\ref{lem:localdetect} supplies a dual function $D$ with $|D|\le1$ and
    $\Rea\E_J r\overline D\ge d_0$. To replace one old term by $\sigma D$, put
    $g^{(\ell)}=g-h_\ell+\sigma D$ for $1\le \ell\le L$. Expanding and averaging the squared
    errors, we obtain
    \begin{align*}
        E_J(g)-\frac1L\sum_{\ell=1}^L E_J(g^{(\ell)})
        &=2\sigma\Rea\E_J r\overline D-\frac2L\Rea\E_J r\overline g
            -\frac1L\sum_{\ell=1}^L\norm{\sigma D-h_\ell}_{L^2(J)}^2 \\
        &\ge 2\sigma d_0-12/L-4\sigma^2\ge c.
    \end{align*}
    Indeed, $\norm r_{L^2(J)}\le2$, $\norm g_{L^2(J)}\le3$ and
    $\norm{\sigma D-h_\ell}_{L^2(J)}\le\|\sigma D\|_\infty+\|h_\ell\|_\infty\le2\sigma$. The
    last inequality uses $2\sigma d_0-4\sigma^2=d_0^2/4$ and $12/L\le d_0^2/8$. Thus there is an
    index $\ell$ for which the update
    \begin{equation}\label{eq:update}
        h_\ell\longmapsto \sigma D,\qquad g\longmapsto g^{(\ell)}
    \end{equation}
    decreases $E_J$ by at least $c$. It preserves the term count and the residual norm bound.

    Repeat the replacement whenever \eqref{eq:onecol} fails for some admissible choice of the
    length and the other functions. Since the squared error after scaling is at most four and
    decreases by at least $c$ at each replacement, the procedure stops after at most
    $\lfloor4/c\rfloor$ replacements at a node. Denote the resulting function by $g_J$. If a
    single choice of $N$ and of the other functions still violated \eqref{eq:onecol}, it would
    give another update. Thus one $g_J$ works for all these choices. The exceptional set in
    \eqref{eq:onecol} may still depend on the length and on the other functions.

    Call $I_0$ and every node where scaling or replacement occurred root intervals for $f_i$.
    Denote the collection by $\mathcal R_i$. Each operation decreases the squared error by at
    least $c$, and the final error at every node is at most four. To bound the packing in a
    subtree rooted at $J_0\in\mathcal R_i$, write $E_J^{\mathrm{in}},E_J^{\mathrm{out}}$ for the
    incoming and outgoing errors and $u_J$ for the operation count at $J$.

    The two children $J_1,J_2$ of $J$ inherit the same function, but their normalized errors may
    differ. By \eqref{eq:energy} their weighted sum is
    $|J_1|E_{J_1}^{\mathrm{in}}+|J_2|E_{J_2}^{\mathrm{in}}=|J|E_J^{\mathrm{out}}$. If $J_0$ is a
    leaf the packing bound is immediate. Otherwise sum the energy decreases over all strict
    descendants, including the leaves. The inheritance identity cancels all intermediate terms.
    Writing $\mathcal F(J_0)$ for the set of leaves in this subtree, we obtain
    \[
        c\sum_{J\subsetneq J_0}|J|u_J
        \le\sum_{J\subsetneq J_0}|J|(E_J^{\mathrm{in}}-E_J^{\mathrm{out}})
        =|J_0|E_{J_0}^{\mathrm{out}}-\sum_{J\in\mathcal F(J_0)}|J|E_J^{\mathrm{out}}
        \le4|J_0|.
    \]
    Every strict descendant root has $u_J\ge1$. Consequently
    \begin{equation}\label{eq:singlepacking}
        \sum_{J\in\mathcal R_i,\,J\subseteq J_0}|J|\le(1+4/c)|J_0|.
    \end{equation}
    Both the list size and the packing bound depend only on $\tau$ and $k$. Every nonzero term
    was introduced at the current node or at an ancestor with the same $\tau,\eta$. Scaling
    changes only its coefficient. Hence Lemma~\ref{lem:localdetect} bounds its complexity
    independently of the depth of the node.

    We now choose the accuracies for the $k$ approximations in the order of the factors. Fix
    $0<\varepsilon,\alpha<1$. We need $\sum_i\alpha_i\le\alpha$ and
    $\sum_i(\prod_{h<i}L_h)\varepsilon_i\le\varepsilon$, allowing for the size of previously
    constructed approximations. In the order $i=1,\ldots,k$ define
    \[
        P_i=\prod_{h<i}L_h,\qquad \varepsilon_i=\varepsilon/(kP_i),\quad \alpha_i=\alpha/k,
        \quad c_i=c(\varepsilon_i),\quad L_i=L(\varepsilon_i).
    \]
    With the convention that an empty product is one, we have $\sum_i\alpha_i=\alpha$ and
    $\sum_iP_i\varepsilon_i=\varepsilon$. Since $L(\tau)$ and $c(\tau)^{-1}$ are bounded by
    polynomials in $\tau^{-1}$, it follows by induction on $i$ that
    $\varepsilon_i^{-1},c_i^{-1}$ and $L_i$ are bounded by polynomials in $\varepsilon^{-1}$.

    Construct the $k$ approximations on the same dyadic tree and take the union of their root
    intervals, counting each once. By \eqref{eq:singlepacking},
    \[
        \sum_{J_0\text{ is a root interval}}|J_0|
        \le\sum_{i=1}^k\sum_{J_0\in\mathcal R_i}|J_0|
        \le B_*|I_0|,\qquad B_*=\sum_i(1+4/c_i).
    \]
    For any node $J$, call the smallest root interval $J_0$ containing it its active root. Since
    none of the approximations changes on the path below $J_0$ to $J$, the same tuple
    $g=(g_1,\ldots,g_k)$ applies along that path, with $|g_i|\le L_i$.

    Suppose $|J|=S_j$ and $N\in\calT\cap[2^j,2^{j+1})$. In the tuple $v^{(i)}$, let $v_h^{(i)}$
    be $g_h/L_h$ for $h<i$, $f_i-g_i$ for $h=i$, and $f_h$ for $h>i$. Replacing the $f_i$ by the
    $g_i$ one at a time and averaging with weight $u$ gives
    $A_N^u(f;x)-A_N^u(g;x)=\sum_{i=1}^k P_i A_N^u(v^{(i)};x)$. All components of $v^{(i)}$ other
    than its $i$th component are bounded by one, so by \eqref{eq:onecol}, outside at most
    $\sum_i\alpha_i|J|=\alpha|J|$ points of $J$ the difference is at most
    $\sum_iP_i\varepsilon_i=\varepsilon$ at interior points. This proves
    \begin{equation}\label{eq:localapprox}
        \abs{\{x\in J:x\text{ is an interior point},\ |A_N^u(f;x)-A_N^u(g;x)|>\varepsilon\}}\le\alpha|J|.
    \end{equation}
    In each of the three partitions of Section~\ref{sec:prelim}, carry out this construction on
    every top interval meeting $I$. Their total length is at most
    $|I|+2S_{j_{\max}}\le(1+2S_0)|I|$. Let $Z_{\varepsilon,\alpha,N}$ be the set of points of
    $I$ for which there is a partition where the point is interior at $N$ and the error of the
    active approximation exceeds $\varepsilon$. For any integer interval $J'$ with $|J'|\ge N$,
    count only the nodes at scale $j$ meeting $I\cap J'$. They belong to top intervals on which
    the construction was carried out, and their total length is at most
    $|J'|+2S_j\le(1+2S_0)|J'|$. Apply \eqref{eq:localapprox} to these nodes and sum over the
    three partitions to get
    $|Z_{\varepsilon,\alpha,N}\cap J'|\le3\alpha(|J'|+2S_j)\le C_0'\alpha |J'|$. This proves
    \eqref{eq:badlocal} even when $J'\nsubseteq I$.

    Finally, fix a root and its tuple $g$. By the construction with a fixed list and
    \eqref{eq:update}, each $g_i$ is a linear combination of at most $L_i$ nonzero dual terms
    with coefficients bounded by one. List the dual functions with multiplicity, assigning the
    index $i_j=i$ to each term $D_j$ coming from $g_i$. Put $J_*=\sum_i L_i$ and
    $B_0=\prod_i L_i$. Expanding the product gives \eqref{eq:productexp} with at most $B_0$
    summands. Each coefficient is a product of $k$ numbers of modulus at most one, so
    $\sum_\nu|c_\nu|\le B_0$. Each term $P_{\nu,N}$ has the form \eqref{eq:weightedprod} with
    the same weight $u$. If some $g_i$ has no nonzero term, the sum is empty. By the recursive
    choice of the accuracies, $c_i^{-1},L_i$ and hence $B_*+J_*+B_0$ are polynomially bounded in
    $\varepsilon^{-1}$. For each Bohr set $B_j$ in the list for $g_i$,
    Lemma~\ref{lem:localdetect} bounds $1+\rank B_j+\log(1/w_j)$ polynomially in
    $(1+\log(1/\alpha_i))/\varepsilon_i$. Since $\alpha_i=\alpha/k$ and $\varepsilon_i^{-1}$ is
    polynomial in $\varepsilon^{-1}$, all ranks and logarithmic reciprocal widths are
    polynomially bounded in $(1+\log(1/\alpha))/\varepsilon$. Sum the rank parameters and their
    products with the width parameters over at most $J_*$ terms, and add $\log W$ in the
    definition of $B$ to obtain \eqref{eq:complexapprox}.
\end{proof}

\Needspace{5\baselineskip}
\begin{proposition}\label{prop:weightedapproxM}
    Let $\iota=1$. The conclusion of Proposition~\ref{prop:weightedapprox} holds for every
    periodic weight $u$ with $|u|\le M$, $M\ge1$, with the same accuracy $\varepsilon$ and
    density parameter $\alpha$. In the expansion we use the normalized weight $u/M$. The bounds
    may be taken to be
    \[
        \begin{aligned}
            B_*+J_*+B_0 &\le P_1(M+\varepsilon^{-1}), \\
            R+B &\le P_1\big(M(1+\log(1/\alpha))/\varepsilon\big)+\log W.
        \end{aligned}
    \]
    Here $d=\mathfrak d_{k+1}$ for every dual function. As usual we may enlarge the fixed
    polynomials.
\end{proposition}
\begin{proof}
    Apply Proposition~\ref{prop:weightedapprox} to $u/M$ with accuracy $\varepsilon/M$ and
    density parameter $\alpha$. Since $A_N^u=M A_N^{u/M}$, we keep the same roots, tuples and
    exceptional sets and multiply the coefficients in \eqref{eq:productexp} by $M$. The bounds
    follow from \eqref{eq:complexapprox} and $M/\varepsilon\le(M+\varepsilon^{-1})^2$. We use
    $\mathfrak d_{k+1}$ directions even when $u/M=1$.
\end{proof}

\pdfbookmark[2]{Exceptional sets at variable lengths}{sec:choose}
We now use Proposition~\ref{prop:structured} to pass from the density estimate at each fixed
length to an estimate for lengths chosen separately at each point. Since we shall compare two
successive approximations, we consider functions of the form
\begin{equation}\label{eq:Hgeneral}
    H_N(x)=h(x)+\sum_{\nu=1}^{V_0}c_\nu P_{\nu,N}(x),\qquad V_0\le B_0,\quad \sum_\nu|c_\nu|\le B_0,\quad
        B_0\ge1,
\end{equation}
where $h$ is independent of $N$, and each $P_{\nu,N}$ is taken from
Proposition~\ref{prop:structured} using the same list of dual functions. The periodic weights
have a common period $W$. Let $R,B$ denote the list complexity. Two lists may be combined,
adding the bounds for $R,B$ and the sum of coefficients, since
$\log\lcm(W_1,W_2)\le\log W_1+\log W_2$. An empty list may be augmented by an unused constant
function.

Fix $0<\varepsilon\le1$, $0<\eta\le1/2$ and put $\theta=\varepsilon/(2B_0)$. Take a stable
segment for $\theta,\eta$ or any consecutive subsegment, and let $U$ be its largest length.
Suppose $U\le|J_0|\le2U$ and $N_x\le M_x$ in that segment are chosen for $x\in X\subseteq J_0$
with at most $\gamma|J_0|^2$ conflicting ordered pairs. By \eqref{eq:structuredmean} and the
triangle inequality,
\begin{equation}\label{eq:linearosc}
    \frac1{|J_0|}\sum_{x\in X}|H_{N_x}(x)-H_{M_x}(x)|
    \le B_0(C\gamma^{2\kappa}+\theta\eta).
\end{equation}
For the same linear combination and each fixed $x$, we apply the last assertion of
Proposition~\ref{prop:structured} at threshold $\varepsilon/2\le1/2$ to obtain the bound
\begin{equation}\label{eq:fixedpoint}
    V_*=Q_0(R+B+b+2B_0/\varepsilon)
\end{equation}
for the number of disjoint grid segments containing a pair for which the difference of the
values of $H_N(x)$ has modulus at least $\varepsilon$, where $Q_0$ is a fixed polynomial.
Neither estimate requires assigning points or segments to individual summands.
\begin{lemma}\label{lem:select}
    Fix a node $J_0$ in one of the partitions of Section~\ref{sec:prelim}. Let
    $\varnothing\ne\calT'\subseteq\calT$ and suppose that $S_{j(M)}\le|J_0|$ for every
    $M\in\calT'$. Let $0<\varepsilon\le1$ and $0<\beta<1/4$. For each $M\in\calT'$ let
    $Y_M\subseteq J_0$ satisfy
    \begin{equation}\label{eq:Ysmall}
        |Y_M\cap J|\le\beta|J|,\quad J\subseteq J_0\text{ is an integer interval},\ |J|\ge M.
    \end{equation}
    Let $X\subseteq J_0$ and, for each $x\in X$, choose $N_x\in\calT'$ with $x\in Y_{N_x}$. Let
    $H_N$ be as in \eqref{eq:Hgeneral}. Suppose that whenever $x\in X$, $M\in\calT'$,
    $M\ge N_x$, $x$ is interior at $M$ and $x\notin Y_M$, we have
    \begin{equation}\label{eq:comparehyp}
        |H_{N_x}(x)-H_M(x)|\ge\varepsilon.
    \end{equation}
    Then
    \begin{equation}\label{eq:selectgoal}
        \frac{|X|}{|J_0|}\le Q_1(R+B+b+B_0+\varepsilon^{-1}+1+\log(1/\beta))\,\beta^{2\kappa},
    \end{equation}
    where $Q_1$ is a fixed polynomial and $\kappa=2^{-(kd+\iota)d}$, with $\iota$ as in
    Proposition~\ref{prop:structured}.
\end{lemma}
\begin{proof}
    Take $\theta=\varepsilon/(2B_0)$ and $\eta=\beta$, and apply
    Proposition~\ref{prop:structured} to $\calT'$. The stable segments are common to all
    subproducts. The number of discarded lengths and $\log L_*$ are at most
    $W_0=P_2(R+B+b+\log(2/(\theta\beta)))$ (after increasing the polynomial). By $|J_0|\ge M$,
    for each discarded length $M$ the number of points satisfying $N_x=M$ is at most
    $|Y_M|\le\beta|J_0|$. Their total contribution is at most $W_0\beta|J_0|$.

    Fix a stable segment $S$ with largest length $U$ and restrict to $N_x\in S$. We first count
    the points for which no comparison is possible. For the remaining points we estimate the
    number of conflicting pairs.

    Define $M_x$ to be the first length in $S$ satisfying
    \begin{equation}\label{eq:goodlength}
        M_x\ge N_x,\qquad x\text{ is interior at }M_x,\qquad x\notin Y_{M_x}.
    \end{equation}
    If no such length exists, set $M_x=\infty$. Since $x\in Y_{N_x}$, any finite $M_x$ satisfies
    $M_x>N_x$ and, by \eqref{eq:comparehyp}, $|H_{N_x}(x)-H_{M_x}(x)|\ge\varepsilon$. To count
    missing lengths and conflicts, for $T\in S$ define the waiting set
    $D_T=\{x\in X:N_x\in S,\ N_x\le T<M_x\}$. We claim that if $T$ belongs to scale $j$ and
    $D\subseteq J_0$ is a node of length $S_j$ in the partition, then
    \begin{equation}\label{eq:waiting}
        |D_T\cap D|\le4b\beta|D|.
    \end{equation}

    We prove \eqref{eq:waiting} by induction on $j$, simultaneously for all
    $T\in S\cap[2^j,2^{j+1})$ and nodes $D\subseteq J_0$ of length $S_j$. At the first scale
    represented in $S$, every waiting point has $N_x$ in that scale, so at most $b$ sets $Y_N$
    cover them, with total size at most $b\beta|D|$. Assume the estimate for all smaller
    represented scales and fix $T,D$. Remove points of $D$ in any $Y_N$ with $N\in S$, $N\le T$
    and $N$ in scale $j$ or $j-1$. Each scale has at most $b$ lengths and $|D|=S_j\ge T\ge N$.
    By \eqref{eq:Ysmall}, at most $2b\beta|D|$ points are removed.

    For any remaining $x\in D_T\cap D$, we have $x\in Y_{N_x}$, so $N_x$ must lie in scale $j-2$
    or lower. Also $x\notin Y_T$ (since $T$ lies in one of the recent scales), whereas $M_x>T$.
    If $x$ were interior at $T$, then $T$ would satisfy \eqref{eq:goodlength}, contradicting
    $M_x>T$. Thus $x$ is within $S_j/32$ of an endpoint, hence in an end quarter of $D$.

    If $S$ has no lengths in scale $j-2$ or lower, no points remain. Otherwise take the largest
    such length $T'$. Since $N_x\le T'<T<M_x$, the point belongs to $D_{T'}$. Thus
    \[
        D_T\cap D\subseteq
        \bigcup_{\substack{N\in S,\ N\le T\\ j(N)\in\{j-1,j\}}}(Y_N\cap D)
        \ \cup\ (D_{T'}\cap D_{\mathrm{end}}),
    \]
    where $D_{\mathrm{end}}$ is the union of the two end quarters of $D$. Omit the last set when
    there is no $T'$. Otherwise, if $j'=j(T')$, then $j'\le j-2$. Thus $S_{j'}$ divides $S_j/4$
    and the two quarters are unions of complete nodes at scale $j'$ by nesting. This also covers
    gaps in the list of scales. By induction their contribution is at most $4b\beta|D|/2$.
    Therefore $|D_T\cap D|\le2b\beta|D|+4b\beta|D|/2=4b\beta|D|$. This completes the induction.

    Take $T=U$. On the points under consideration, $N_x\le U$ and any finite $M_x$ belongs to
    $S$, so $D_U=\{x\in X:N_x\in S,\ M_x=\infty\}$. Partition $J_0$ into complete nodes at the
    scale of $U$. This is possible by the nesting and the hypothesis on their lengths. Summing
    \eqref{eq:waiting} over these nodes, we obtain $|D_U|\le4b\beta|J_0|$.

    Since $U\le|J_0|$, partition $J_0$ into integer intervals $J$ of lengths between $U$ and
    $2U$ by taking consecutive intervals of length $U$ and appending a final remainder of length
    less than $U$ to the preceding interval. For any $T\in S$ in scale $j$, the complete nodes
    of this scale meeting $J$ are contained in $J_0$ and have total length at most
    $|J|+2S_j\le(1+2S_0)|J|$. Hence
    \begin{equation}\label{eq:waitingJ}
        |D_T\cap J|\le4(1+2S_0)b\beta|J|.
    \end{equation}
    Fix $J$ and put $Z=\{x\in X\cap J:N_x\in S,\ M_x<\infty\}$ and $z=|Z|/|J|$. We claim that
    \begin{equation}\label{eq:conflictcount}
        \#\{(x,y)\in Z^2:x,y\text{ conflict}\}\le D_0\beta |J|^2,\qquad D_0=C_1b(1+\log L_*).
    \end{equation}
    Fix $y\in Z$ and count first the points $x\in Z$ satisfying $N_x\le N_y$ and conflicting
    with $y$. Conflict implies $M_x>N_y/L_*$. If $N_x\le N_y/L_*$, take the largest length $T$
    in $S$ not exceeding $N_y/L_*$. Then $N_x\le T<M_x$, so $x\in D_T\cap J$. By
    \eqref{eq:waitingJ} there are at most $4(1+2S_0)b\beta|J|$ such points. If no such $T$
    exists this class is empty.

    The remaining $x$ satisfy $N_y/L_*<N_x\le N_y$. This multiplicative interval contains at
    most $b(2+\lceil\log_2 L_*\rceil)$ listed lengths. For each fixed length there are at most
    $\beta|J|$ points by \eqref{eq:Ysmall} and $|J|\ge U\ge N_x$. Thus for fixed $y$ the two
    classes together contain at most $C_1'b(1+\log L_*)\beta|J|$ points, including ties and the
    diagonal. Sum over $y\in Z$ and interchange $x,y$ for the pairs with $N_x>N_y$. Since
    $|Z|\le|J|$, this proves \eqref{eq:conflictcount} with $C_1=2C_1'$.

    Apply \eqref{eq:linearosc} to $H$ on $Z$ with $\gamma=D_0\beta$ and $\eta=\beta$. By
    \eqref{eq:comparehyp}, its left-hand side is at least $\varepsilon z$. Hence
    \begin{equation}\label{eq:densityineq}
        z\le (CB_0/\varepsilon)(D_0\beta)^{2\kappa}+\beta/2.
    \end{equation}
    Multiply \eqref{eq:densityineq} by $|J|$ and sum over $J$ and the at most $R+2$ stable
    segments, adding the discarded specified lengths and points with $M_x=\infty$. We obtain
    \begin{equation}\label{eq:zbound}
        \frac{|X|}{|J_0|}\le W_0\beta+(R+2)\left((4b+1)\beta+(CB_0/\varepsilon)(D_0\beta)^{2\kappa}\right).
    \end{equation}
    Since $0<2\kappa\le1$, we have $\beta\le\beta^{2\kappa}$. Put
    $F=1+R+B+b+B_0+\varepsilon^{-1}+\log(1/\beta)$. The estimates for $W_0$ and $D_0$, with
    $\theta=\varepsilon/(2B_0)$, bound both by fixed polynomials in $F$. Extracting
    $\beta^{2\kappa}$ from the right-hand side of \eqref{eq:zbound} proves
    \eqref{eq:selectgoal}.
\end{proof}

\begin{remark}\label{rem:exponent}
    In Lemma~\ref{lem:simplex} we stopped after removing the first $d-1$ columns. It is for this
    reason that we obtain $\beta^{2\kappa}$ in \eqref{eq:selectgoal} from \eqref{eq:linearosc}.
    We shall use one factor $\beta^\kappa$ to absorb the polynomial in $\log(1/\beta)$.
\end{remark}

\pdfbookmark[2]{Successive approximations on joint roots}{part-19}
We apply Propositions~\ref{prop:weightedapprox} and~\ref{prop:weightedapproxM} and
Lemma~\ref{lem:select} to verify the hypotheses of Lemma~\ref{lem:count} for long lengths.
Consider two successive approximations on the same three partitions. We use the same $\iota$ and
$d$ for both approximations. The periodic weights may differ when $\iota=1$ and are both equal
to one when $\iota=0$.

In each partition write $H_N(x)$ for the difference of the two approximations there. We require
the representation in \eqref{eq:Hgeneral} only for $N\ge L_{\mathrm{cut}}$, where
$L_{\mathrm{cut}}\ge1$. We may replace the earlier approximation by a function $g(x)$
independent of $N$. In this case it contributes no roots or dual functions. Suppose that for
each $N\in\calT\cap[L_{\mathrm{cut}},\infty)$ there is a set $Y_N\subseteq I$ such that for
every interval $J'\subseteq\Z$ with $|J'|\ge N$,
\begin{equation}\label{eq:jointlocal}
    |Y_N\cap J'|\le\beta|J'|,\qquad x\in I\setminus Y_N,\ x\text{ interior at }N\quad\Longrightarrow\quad
        |H_N(x)|\le t/2,
\end{equation}
where $0<t\le1$, $\beta>0$. The second assertion is required in every partition, with the same
$Y_N$. Let $K$ bound the sum of the lengths of the roots from the two approximations, divided by
$|I|$, in each partition (by \eqref{eq:rootpacking}, one may take $(1+2S_0)(B_*+B_*')$). Let
$R,B,B_0\ge1$ bound the complexity and coefficient count of the difference of their fixed
structured expressions, using the combined lists, including the common period. Set
$F=1+R+B+B_0+b+t^{-1}+\max(0,\log(1/\beta))$.
\begin{proposition}\label{prop:joint}
    Under these assumptions the conditions in Lemma~\ref{lem:count} for $N\ge L_{\mathrm{cut}}$
    hold with threshold $t$, packing constant $K$ and
    \begin{equation}\label{eq:jointbounds}
        \rho=Q(F)\beta^{2\kappa},\qquad V=Q(F),\qquad \kappa=2^{-(kd+\iota)d},
    \end{equation}
    where $Q$ is a fixed polynomial. The bound is independent of the number of lengths and of
    $L_{\mathrm{cut}}$.
\end{proposition}
\begin{proof}
    In each partition take the union of the roots of both systems, without multiplicity, and
    call the elements joint roots. At each node use the smallest joint root containing it.
    Neither approximation changes on the path from that root to the node. For $x\in J\cap I$ let
    $U_J(x)$ consist of the lengths $N\in\calT$ with $N\ge L_{\mathrm{cut}}$ for which $J$ is
    the active joint root at $x$. Set $U_J(x)=\varnothing$ for $x\in I\setminus J$. Put
    $\calT_J'=\{N\in\calT:N\ge L_{\mathrm{cut}},\ S_{j(N)}\le |J|\}$. For each $x\in I$ the
    nonempty sets $U_J(x)$ partition $\calT\cap[L_{\mathrm{cut}},\infty)$. Indeed, the joint
    roots containing $x$ form a chain which includes the top interval. When the other term is
    $g$, one construction suffices. For $x\in J\cap I$, let $s_J(x)$ be the largest length of a
    joint root strictly contained in $J$ and containing $x$, or zero if there is none. By
    nesting, a node of length at most $|J|$ containing $x$ lies in a smaller joint root
    precisely when its length is at most $s_J(x)$. Hence
    $U_J(x)=\{N\in\calT_J':s_J(x)<S_{j(N)}\}$. Since $S_{j(N)}$ is nondecreasing in $N$, it
    follows that
    \begin{equation}\label{eq:jointup}
        N\in U_J(x),\quad M\in\calT_J',\ M\ge N\quad\Longrightarrow\quad M\in U_J(x).
    \end{equation}
    Thus $U_J(x)$ is a final segment of $\calT_J'$ and is consecutive in $\calT$. In particular,
    the same two approximations are active at every intermediate length, even when $x$ is not
    interior there. The tuples active at $J$ and their weights define $H_N^J$ for every
    $N\in\calT$. It is of the form \eqref{eq:Hgeneral}, equal to $H_N(x)$ at $x$ whenever
    $N\in U_J(x)$. We extend $g$ by zero outside $I$ when forming $H_N^J$. Packing follows by
    taking the union, and complexity by the bounds for \eqref{eq:Hgeneral}.

    Define the exceptional set associated with $J$ by
    \[
        E_J=\{x\in J\cap I:\exists N\in U_J(x),\ x\text{ interior at }N,\ |H_N(x)|>t\}.
    \]
    We claim that $|E_J|\le Q(F)\beta^{2\kappa}|J|$, with a fixed polynomial $Q$. If $\calT_J'$
    is empty, so is $E_J$. Otherwise for each $x\in E_J$ choose a length $N_x$ as in the
    definition of $E_J$. Equation \eqref{eq:jointlocal} implies $x\in Y_{N_x}$. For every
    $M\in\calT_J'$, $M\ge N_x$, with $x$ interior at $M$ and $x\notin Y_M$, we have
    $M\in U_J(x)$ by \eqref{eq:jointup}. Thus
    $|H_{N_x}^J(x)-H_M^J(x)|\ge |H_{N_x}(x)|-|H_M(x)|>t/2$. For $\beta<1/4$, apply
    Lemma~\ref{lem:select} to $\calT_J'$, $H^J$, the sets $Y_N\cap J$ and threshold $t/2$ to
    obtain $|E_J|\le Q(F)\beta^{2\kappa}|J|$. For $\beta\ge1/4$, the bound follows from
    $|E_J|\le|J|$ by increasing $Q$. Finally, apply \eqref{eq:fixedpoint} to $H^J$ on the whole
    list $\calT$ with $\varepsilon=t/2$. This counts every segment with oscillation greater than
    $2t$. Enlarging $Q$ if necessary gives $V\le Q(F)$ uniformly in $J$.
\end{proof}

\pdfbookmark[2]{Successive periodic approximations}{sec:rounds}
We now prove an estimate which is uniform in the number of lengths. We make no assumption on the
form of $B_N$ apart from the approximation and density conditions below. In particular, the
normalizing factor in $B_N$ may differ from that in the periodic averages.

\begin{proposition}\label{prop:multiround}
    Fix $\iota\in\{0,1\}$ and take $d,\kappa$ from \eqref{eq:kappadef}. Let $b\in\N$, let
    $\calT$ be a nonempty finite consecutive segment of $\mathcal N_b$, and let $I\subseteq\Z$
    be an interval with $|I|\ge\max\calT$. Let $0<\delta,\beta\le1$ and $g,B_N\colon I\to\C$ for
    $N\in\calT$. For each $N\in\calT$ assume that
    \[
        E_N=\{x\in I:|B_N(x)-g(x)|>\delta/16\},\qquad
        |E_N\cap I'|\le\beta |I'|,\quad |I'|\ge N.
    \]
    Put $\varepsilon_m=\delta/(128m(m+1))$ and $\alpha_m=\beta e^{-m}$ for $m\ge1$. Suppose
    there are periodic weights $u_m$ of periods $W_m$, numbers $M_m\ge\max(1,\|u_m\|_\infty)$
    and nondecreasing integer cutoffs $L_m\ge1$ satisfying
    \begin{equation}\label{eq:roundgrowth}
        M_m+\log W_m\le P(H+m),\qquad
        \log L_m\le P(H+m)\beta^{-\iota/4}e^{m/4},
    \end{equation}
    where $H\ge1+b+\delta^{-1}+\log(1/\beta)$ and $P$ is a fixed polynomial. When $\iota=0$,
    require $u_m=1$ and $M_m=W_m=1$. For some fixed tuple $f$ of normalized discrete inputs
    suppose that, whenever $N\in\calT$ and $N\ge L_m$,
    \begin{equation}\label{eq:roundreplace}
        \big|\{x\in I\cap I':|B_N(x)-A_N^{u_m}(f;x)|>\varepsilon_m/2\}\big|
        \le\alpha_m|I'|,\qquad |I'|\ge N.
    \end{equation}
    All interval conditions are for arbitrary integer intervals $I'$. Then, with $C$ depending
    only on $k$ and $P$,
    \begin{equation}\label{eq:roundgoal}
        \mathcal J_{\delta,\calT}(B,g;I)\le C H^C\beta^{2\kappa}.
    \end{equation}
\end{proposition}

\begin{proof}
    We construct the differences in \eqref{eq:counttelesc} on the same three partitions at every
    stage. Use Proposition~\ref{prop:weightedapprox} when $\iota=0$ and
    Proposition~\ref{prop:weightedapproxM} when $\iota=1$, at accuracy $\varepsilon_m/2$ and
    density $\alpha_m$, on the same three partitions for every $m$. In each partition set
    $G_{0,N}=g$ and, for $m\ge1$, put
    \[
        G_{m,N}(x)=
        \begin{cases}
            B_N(x), & N<L_m, \\
            A_N^{u_m}(g_m;x), & N\ge L_m,
        \end{cases}
    \]
    where $g_m$ is the tuple active at $(x,N)$ in that partition. For $N\ge L_m$ let $Z_{m,N}$
    be the union of the exceptional set in \eqref{eq:badlocal} for $(\varepsilon_m/2,\alpha_m)$
    and the set in \eqref{eq:roundreplace}. For $N<L_m$ set $Z_{m,N}=\varnothing$. These sets
    are common to the three partitions. With $C_2=C_0'+1$ we have
    $|Z_{m,N}\cap I'|\le C_2\alpha_m|I'|$ whenever $|I'|\ge N$. At each interior point outside
    $Z_{m,N}$, the two errors add up to at most $\varepsilon_m$, so
    $|G_{m,N}(x)-B_N(x)|\le\varepsilon_m$. Since $|I|\ge N$, we have
    $|Z_{m,N}|\le C_2\alpha_m|I|$ simultaneously for $N\in\calT$. If $m>\log(C_2\beta |I|)$,
    then $C_2\alpha_m|I|<1$. Since each cardinality is an integer, all the $Z_{m,N}$ are then
    empty, independently of $|\calT|$. Thus $G_{m,N}(x)\to B_N(x)$ at every interior pair.

    Let $H_{m,N}=G_{m,N}-G_{m-1,N}$, $t_1=\delta/4$ and $t_m=4\varepsilon_{m-1}$ for $m\ge2$.
    The telescoping condition \eqref{eq:counttelesc} now holds and
    $2\sum_{m\ge1}t_m=\delta/2+8\sum_{m\ge1}\varepsilon_m=9\delta/16<\delta$. Use
    Lemma~\ref{lem:count} with the three interior conditions and $e=1$.

    For $N<L_1$ take $S_{1,N}=E_N$. For $m\ge2$ the difference vanishes below $L_{m-1}$. On
    $L_{m-1}\le N<L_m$ it equals $B_N-G_{m-1,N}$, so we can take $S_{m,N}=Z_{m-1,N}$ throughout
    $N<L_m$. There are at most $Cb(1+\log L_m)$ grid lengths below $L_m$. For $m\ge2$ the
    product of $\alpha_{m-1}$ and the factor $\beta^{-\iota/4}e^{m/4}$ in \eqref{eq:roundgrowth}
    is $\beta^{1-\iota/4}\exp(1-3m/4)$. Hence
    \begin{align*}
        s_1 &\le Cb(1+\log L_1)\beta\le C H^C\beta^{1-\iota/4}, \\
        s_m &\le Cb(1+\log L_m)\alpha_{m-1}
            \le C H^C(m+1)^C\beta^{1-\iota/4}e^{-3m/4},\quad m\ge2.
    \end{align*}
    When $\iota=0$ we have $2\kappa\le1$, and when $\iota=1$ we have $2\kappa\le1/2$. In both
    cases $1-\iota/4\ge2\kappa$. This is why the factor $\beta^{-1/4}$ in the weighted cutoff is
    harmless.

    For $N\ge L_m$ both terms in $H_{m,N}$ are given by fixed expressions on each joint root,
    with earlier term $g$ when $m=1$. Set $Y_{1,N}=E_N\cup Z_{1,N}$ and
    $Y_{m,N}=Z_{m-1,N}\cup Z_{m,N}$ for $m\ge2$. Their local densities are bounded by
    $\beta_m=C_3\beta e^{-(m-1)}$ for a fixed $C_3\ge1$. At interior points off these sets we
    have
    \[
        |H_{1,N}|\le\delta/16+\varepsilon_1\le t_1/2,\qquad
        |H_{m,N}|\le\varepsilon_{m-1}+\varepsilon_m\le t_m/2,\quad m\ge2.
    \]
    Apply Proposition~\ref{prop:joint} with $t=t_m$, $L_{\mathrm{cut}}=L_m$ and $\beta_m$ in
    place of $\beta$. This includes $\beta_m\ge1/4$, when the trivial estimate for the
    exceptional set suffices. Since $\max(0,\log(1/\beta_m))\le\log(1/\beta)+m-1$, the constants
    in the packing and oscillation estimates and the argument $F$ in \eqref{eq:jointbounds} are
    bounded by polynomials in $H+m$. Indeed, $\varepsilon_m^{-1}=128m(m+1)/\delta$,
    $\log(1/\alpha_m)=m+\log(1/\beta)$, and the logarithm of the common period is at most
    $\log W_m+\log W_{m-1}$ when $m\ge2$. The cutoff $L_m$ makes no contribution to these
    quantities. It follows that
    \[
        (3+2V_m)K_m\rho_m\le C H^C(m+1)^C\beta^{2\kappa}e^{-2\kappa(m-1)}.
    \]
    With $s=3$ and $e=1$, \eqref{eq:abstractcount} gives
    \[
        \mathcal J_{\delta,\calT}(B,g;I)
        \le 3\sum_{m\ge1}\big(s_m+(3+2V_m)K_m\rho_m\big).
    \]
    The factor $2$ in front of $V_m$ allows successive jumps to share an endpoint. After we
    factor out $CH^C\beta^{2\kappa}$, the remaining summands are bounded by a fixed polynomial
    in $m$ times $e^{-3(m-1)/4}+e^{-2\kappa(m-1)}$. Their sum is finite, which proves
    \eqref{eq:roundgoal} uniformly in $|\calT|$.
\end{proof}

\begin{corollary}\label{cor:generaltransfer}
    Fix $v\colon\N\to\C$ and a polynomial $P$. For every $0<\delta\le1$ and integer $b\ge1$,
    suppose the periodic approximants satisfy \eqref{eq:roundgrowth} and \eqref{eq:roundreplace}
    with $\iota=1$, $\beta=1$, $B_N=A_N^v(f;\cdot)$ and $H=1+b+\delta^{-1}$, with the parameters
    and cutoff conditions of Proposition~\ref{prop:multiround}. Assume these estimates hold for
    all normalized inputs, every nonempty finite consecutive segment $\calT$ of $\mathcal N_b$
    and every interval $I$ with $|I|\ge\max\calT$. Then, with $C$ depending only on $k$ and $P$,
    \begin{equation}\label{eq:generalgridjump}
        \E_{x\in I}J_{\delta,\calT}^v(f;x)\le C(b+\delta^{-1})^C.
    \end{equation}
\end{corollary}
\begin{proof}
    Take $g=0$. The hypothesis on $E_N$ holds with $\beta=1$. Apply \eqref{eq:roundgoal} and
    drop the nonnegative first term in \eqref{eq:cost}.
\end{proof}

\Needspace{5\baselineskip}
\pdfbookmark[2]{The integer and periodic estimates}{sec:periodicproof}
\begin{proof}[Proof of Theorem~\ref{thm:finite} for the integer and periodic averages]
    Let $w$ be a periodic weight of period $q$ and modulus at most one. Use $\iota=0$ for $w=1$,
    $q=1$ and $\iota=1$ for the general periodic assertion. Put $B_N=A_N^w(f;\cdot)$. For
    $M\le N$, splitting the sum at $M$, we obtain $|B_N(x)-B_M(x)|\le 2(N-M)/N$. Choose
    $b=\lceil64/\delta\rceil$ so that \eqref{eq:modulus} holds. For
    $\calT=[J,L]\cap\mathcal N_b\ne\varnothing$ apply Proposition~\ref{prop:multiround} with
    threshold $\delta/2$, taking $u_m=w$, $W_m=q$ and $M_m=L_m=1$ for all $m$. Then
    $H=1+b+2/\delta+\log q+\log(1/\beta)$. The replacement error vanishes, and the fixed-length
    threshold is $(\delta/2)/16=\delta/32$. The result, also valid for the empty grid, is
    $\mathcal J_{\delta/2,\calT}(B,g;I)\le C H^C\beta^{2\kappa}$. Since
    $\sup_{t\ge0}(1+t)^C e^{-\kappa t}<\infty$, we may absorb the powers of $1+\log(1/\beta)$
    into one factor $\beta^\kappa$. Now \eqref{eq:finite} follows from Lemma~\ref{lem:round} and
    the inequality $\beta\le\beta^\kappa$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:jump}]
    Taking $\beta=1$, $g=0$ and $J=1$ in the full interval estimate \eqref{eq:finite}, applying
    \eqref{eq:transfercommon} and letting $L\to\infty$, we obtain \eqref{eq:periodicjump}. In
    particular, for $q=1$ and $w=1$ we have \eqref{eq:mainjump}. It follows from
    Section~\ref{sec:prelim} that for each such weight the averages converge $\mu$-almost
    everywhere. For arbitrary bounded functions we apply the result to
    $f_i/\max(1,\|f_i\|_\infty)$ and then multiply by the product of the normalizing constants.
    Since the averages are bounded by $\prod_i\|f_i\|_\infty$, convergence in $L^r(\mu)$ for
    $1\le r<\infty$ follows by dominated convergence.
\end{proof}

\section{Periodic approximation of the von Mangoldt function}\label{sec:arithmetic}
In this section we prove Theorem~\ref{thm:replace}. Given $\varepsilon$ and $\alpha$, we wish to
approximate $\Lambda$ in the sense of \eqref{eq:sievereplace} by the same periodic weight for
all sufficiently large $N$. We have to choose the period so that its logarithm is bounded by a
polynomial in $\varepsilon^{-1}$ and $1+\log(1/\alpha)$. For the logarithm of the lower bound on
$N$, \eqref{eq:roundgrowth} allows an additional factor $\alpha^{-1/4}$. We shall use this
distinction at the end of the proof.

\pdfbookmark[2]{Gowers norms}{sec:gowersprelim}
For higher order uniformity see Gowers \cite[Section~3]{Gowers} and Green and Tao
\cite[Appendix~B]{GT}. We use the normalizations of
\cite[Definition~1.1(ii),(iii)]{TaoTeravainen}. For $h\in G$ define the multiplicative
difference $\Delta_h F(x)=F(x)\overline{F(x+h)}$. For a positive integer $j$ and
$\bm h=(h_1,\ldots,h_j)\in G^j$ the cube expansion is
\[
    \Delta_{h_1}\cdots\Delta_{h_j}F(x)
    =\prod_{\omega\in\{0,1\}^j}\mathcal C^{|\omega|}F(x+\omega\cdot\bm h),
    \qquad |\omega|=\sum_{i=1}^j\omega_i.
\]
In particular the differences commute. On a finite abelian group equipped with uniform
probability measure we use
\[
    \|F\|_{U^j(G)}^{2^j}
    =\E_{x,h_1,\ldots,h_j\in G}
    \Delta_{h_1}\cdots\Delta_{h_j}F(x).
\]
For $j=1$ we have $\|F\|_{U^1(G)}=|\E_{x\in G} F(x)|$. Nonnegativity follows by induction from
$\|F\|_{U^{j+1}(G)}^{2^{j+1}}=\E_{h\in G}\|\Delta_hF\|_{U^j(G)}^{2^j}$. We use the triangle
inequality for $j\ge2$ and the monotonicity $\|F\|_{U^j(G)}\le\|F\|_{U^{j+1}(G)}$ from the
Gowers--Cauchy--Schwarz inequality \cite[(4.1)]{TaoTeravainen}. For $G=\Z/p\Z$, the Fourier
convention in Section~\ref{sec:prelim} gives
$\|F\|_{U^2(G)}^4=p^{-4}\sum_{\chi\in\widehat G}|\widehat F(\chi)|^4$. Indeed,
$\|F\|_{U^2(G)}^4=\E_h|\E_x F(x)\overline{F(x+h)}|^2$, to which Parseval applies. The same cube
formula and multiplicative difference convention are used for functions on $\Z$.

For functions on $\Z$ we use counting measure. If $F\colon\Z\to\C$ has finite support and
$j\ge2$, put
\[
    \norm{F}_{\widetilde U^j(\Z)}^{2^j}
    =\sum_{n,h_1,\ldots,h_j\in\Z}\prod_{\omega\in\{0,1\}^j}
    \mathcal C^{|\omega|}F(n+\omega\cdot\bm h).
\]
For $F$ supported on $[1,N]$, set
\[
    \norm{F}_{U^j[N]}=\frac{\norm{F}_{\widetilde U^j(\Z)}}{\norm{\1_{[1,N]}}_{\widetilde U^j(\Z)}}.
\]
For arbitrary $F$ on $\Z$ we first restrict to $[1,N]$. If $p>2N$, let $F_p$ be the zero
extension from this interval to $G=\Z/p\Z$. Green and Tao
\cite[(B.14), Lemma~B.5 and (B.15)]{GT}, with interval density $N/p$, give
\[
    \|F_p\|_{U^j(G)}
    =\|\1_{[1,N]}\|_{U^j(G)}\|F\|_{U^j[N]}
    \le\|F\|_{U^j[N]}.
\]
Taking $F=1$ on the interval identifies the constant in (B.15). We need only its upper bound by
one.

\pdfbookmark[2]{Arithmetic weights and sieve models}{sec:sieveprelim}
The von Mangoldt function is $\Lambda(n)=\log\ell$ if $n=\ell^v$ for a prime $\ell$ and an
integer $v\ge1$, and $\Lambda(n)=0$ otherwise. We use the prime number theorem in the forms
$\sum_{n\le N}\Lambda(n)\sim N$ and $\pi(N)\sim N/\log N$. Quantitative versions are recorded
where needed in Section~\ref{sec:primeproof}.

For real $w\ge2$ define
\[
    W(w)=\prod_{\substack{\ell<w\\\ell\text{ prime}}}\ell,\qquad
    \Cram_w(n)=\frac{W(w)}{\varphi(W(w))}\1_{(n,W(w))=1},\qquad
    Q(N)=\exp((\log N)^{1/10}).
\]
Here $\varphi$ is Euler's totient function. The weight $\Cram_w$ has period $W(w)$ and mean one
over a period. By \cite[Theorems~5.2 and~6.12]{Dusart}, $\log W(w)\ll w$ and
$\|\Cram_w\|_\infty\ll1+\log w$. For the second estimate see also \cite[Lemma~4.1]{KMTT}, with
the largest prime below $w$ as cutoff when $w>2$. We use $p$ for the modulus of the cyclic group
and $\ell$ for a prime in the sieve.

Over a common period the Chinese remainder theorem expresses the mean of a product of shifted
weights as a product of local factors. Lemma~\ref{lem:sieve} gives a uniform estimate on shorter
intervals and allows different cutoffs in the same product.

\pdfbookmark[2]{A Gowers norm estimate for the von Mangoldt function}{part-24}
Fix $j\ge2$ and put $Q=Q(N)$. We shall use
\begin{equation}\label{eq:gowersinput}
    \|\Lambda-\Cram_Q\|_{U^j[N]}\ll_{j,A}(\log N)^{-A}\qquad(A>0).
\end{equation}
We apply Green and Sawhney \cite[Proposition~4.4]{GS}. In their argument the estimates of Leng
\cite[Theorem~7]{Leng} and Tao and Ter\"av\"ainen \cite[Theorem~2.5]{TaoTeravainen} are used
together with the treatment of the possible exceptional character in \cite[(4.17)--(4.19)]{GS}.
The implied constant in \eqref{eq:gowersinput} may be ineffective.

Write $\Lambda'(n)=(\log n)\1_{\PP}(n)$ for $n\ge1$ and let $\Cram_Q^{\le}$ denote the model
with product over $\ell\le Q$. Take $X=N^2$ in \cite[(1.6), (1.7) and (4.10)--(4.13)]{GS}. The
interval is then $[1,N]$, the cutoff is $Q$ and the normalization agrees with ours.
Proposition~4.4 there estimates the $2^j$th power of the norm. Applying it with exponent
$\max(1,2^j A)$ and taking the $2^j$th root gives
$\|\Lambda'-\Cram_Q^{\le}\|_{U^j[N]}\ll_{j,A}(\log N)^{-A}$.

Two changes of convention remain. For any $D$ on $[1,N]$,
\[
    \|D\|_{U^j[N]}^{2^j}
    \ll_j \|D\|_\infty^{2^j-1}\E_{n\in[1,N]}|D(n)|.
\]
Indeed, at most $N^j$ cubes start at any given vertex, since its $j$ neighbours determine the
steps, and the denominator counts $\gg_j N^{j+1}$ cubes by \cite[(4.13)]{GS}. Put
$D=(\Lambda-\Lambda')+(\Cram_Q^{\le}-\Cram_Q)$. The higher prime powers contribute
$O(N^{-1/2}(\log N)^2)$ to the mean absolute value. The two models agree unless $Q$ is prime. In
that case their difference is $-\Cram_Q(n)$ on the multiples of $Q$ and $\Cram_Q(n)/(Q-1)$
elsewhere. As at most $N/Q$ integers in $[1,N]$ are divisible by $Q$, the mean absolute
difference is $O((1+\log Q)/Q)$. As $\|D\|_\infty\ll\log N$, we have
$\|D\|_{U^j[N]}\ll_{j,A}(\log N)^{-A}$ for every $A>0$. This proves \eqref{eq:gowersinput} by
the triangle inequality. The same bound holds for the zero extension to $G$ when $p>2N$ by
\cite[Lemma~B.5]{GT}.

We shall use the following generalized von Neumann inequality on $G=\Z/p\Z$ with $p>k$ prime. If
$g_i\colon G\to\C$ satisfy $|g_i|\le1$ for $0\le i\le k$ and $r_0\colon G\to\C$, then
\begin{equation}\label{eq:gvn}
    \left|\E_{x,n\in G} r_0(n)g_0(x)\prod_{i=1}^k g_i(x+i n)\right|
    \le\norm{r_0}_{U^{k+1}(G)}.
\end{equation}
Since $p>k$, the $k+2$ forms $n,x,x+n,\ldots,x+kn$ are pairwise linearly independent. Taking
singleton classes shows that their Cauchy--Schwarz complexity is at most $k$. If $r_0\ne0$,
apply \cite[Definition~3.1 and Lemma~3.2]{HL} with $r_0/\|r_0\|_\infty$ at the form $n$ and use
homogeneity and monotonicity of the Gowers norms. The case $r_0=0$ is immediate.
\pdfbookmark[2]{A sparse high-moment inequality}{part-25}
For $G=\Z/p\Z$ with $p$ prime and $r\colon G\to\C$, put
\begin{equation}\label{eq:cube}
    \mathcal K_r(h_1,\ldots,h_k)=\E_{n\in G}\Delta_{h_1}\cdots\Delta_{h_k}r(n).
\end{equation}
Thus $\mathcal K_r$ is the average in $n$ of the product over the $2^k$ vertices of the cube,
with conjugation at the vertices of odd parity. We shall need no uniform bound on $r$.

\Needspace{9\baselineskip}
\begin{lemma}\label{lem:sparse}
    Let $p>k$ be prime, $G=\Z/p\Z$ and $E\subseteq G$ a set of density $\alpha>0$. Let
    $r\colon G\to\C$ be arbitrary, and let $c,f_1,\ldots,f_k\colon G\to\C$ be bounded by one.
    Then for every real $q\ge 1+2^k(1+\log(1/\alpha))$,
    \begin{equation}\label{eq:sparse}
        \left|\E_{x\in E}\E_{n\in G}c(x)r(n)\prod_{i=1}^k f_i(x+i n)\right|^{2^k}
        \le C_k\norm{\mathcal K_r}_{L^q(G^k)}.
    \end{equation}
\end{lemma}
\begin{proof}
    Let $S$ denote the average on the left-hand side of \eqref{eq:sparse}. In eliminating the
    spatial factors we shall keep the normalized average over $E$. We first show how this leads
    to a probability measure on the successive differences. We then estimate its density $D$
    with respect to uniform probability on $G^k$. It suffices to prove that
    $\|D\|_{q/(q-1)}\ll_k1$ for $q\ge 1+2^k(1+\log(1/\alpha))$, since we can then apply
    H\"older's inequality.

    Since $p>k$, multiplication by each of $1,\ldots,k$ is a bijection of $G$. Thus for uniform
    independent $x\in E$ and $n\in G$, the variable $y=x+kn$ is uniform on $G$ and independent
    of $x$. We have
    \[
        S=\E_y f_k(y)\E_{x\in E}c(x)r((y-x)/k)
        \prod_{i<k}f_i(x+i(y-x)/k).
    \]
    Apply Cauchy--Schwarz in $y$ and expand the square with base points $x$ and $x'=x+b$. In
    this proof write $E_b^-=E\cap(E-b)$. Our choice $b=x'-x$ gives the same difference law
    $\lambda_E(b)=|E_b^-|/|E|^2$, since $E_b^-+b=E\cap(E+b)$. For $\lambda_E(b)>0$ the
    conditional law of $x$ is uniform on $E_b^-$. Returning to $n=(y-x)/k$, we obtain
    $|S|^2\le \E_{b\sim\lambda_E}|S_b|$, where $S_b$ is an average of the same form over $E_b^-$
    with $k-1$ spatial factors. Its time factor is $\Delta_{-b/k}r$, its coefficient is
    $c(x)\overline{c(x+b)}$ and its $i$th spatial factor is $f_i(z)\overline{f_i(z+(1-i/k)b)}$.
    The coefficient and the spatial factors are still bounded by one.

    For $1\le j<k$, suppose that after $j$ steps we have
    $|S|^{2^j}\le\E_{b_1,\ldots,b_j}|S_{b_1,\ldots,b_j}|$, with the same bounds on the spatial
    factors and the coefficient, and with an iterated difference of $r$ as the time factor. We
    square this inequality and apply Jensen's inequality to the joint distribution of
    $b_1,\ldots,b_j$. For each fixed choice of these differences we repeat the preceding
    argument with the spatial factor at $x+(k-j)n$. Thus
    \[
        |S|^{2^{j+1}}\le\E_{b_1,\ldots,b_j}|S_{b_1,\ldots,b_j}|^2
        \le\E_{b_1,\ldots,b_{j+1}}|S_{b_1,\ldots,b_{j+1}}|.
    \]
    For $1\le j\le k$ put $h_j=-b_j/(k+1-j)$ and write $\bm h(\bm b)=(h_1,\ldots,h_k)$. At step
    $j$ we eliminate the factor at $x+(k+1-j)n$, so after $k$ steps the time factor is
    $\Delta_{h_1}\cdots\Delta_{h_k}r$. Its average in $n$ is independent of $x$, and the
    remaining coefficient has modulus at most one. Hence
    \begin{equation}\label{eq:path}
        |S|^{2^k}\le\E_{\bm b\sim\mathsf P_{\mathrm{diff}}}|\mathcal K_r(\bm h(\bm b))|,
    \end{equation}
    where $\mathsf P_{\mathrm{diff}}$ is the joint law of $b_1,\ldots,b_k$ defined as follows.
    Start with $E_0=E$. Given $b_1,\ldots,b_{j-1}$, choose $b_j$ according to
    $\lambda_{E_{j-1}}$ and put $E_j=E_{j-1}\cap(E_{j-1}-b_j)$. A difference making $E_j$ empty
    has conditional probability zero. In the last step we used $|\E_{x\in E_k}c_k(x)|\le1$,
    where $c_k$ is the remaining coefficient.

    For a nonempty set $A\subseteq G$ of density $\alpha_A$, let $D_j^A$ be the density, with
    respect to uniform probability on $G^j$, of the first $j$ differences sampled by the above
    rule starting at $A$. For $0<u\le2^{-k}$ and $1\le j\le k$ we prove
    \begin{equation}\label{eq:density}
        \E_{G^j}(D_j^A)^{1+u}\le \alpha_A^{-2^{j-1}u}.
    \end{equation}
    Write $A_b^-=A\cap(A-b)$ and $Z(b)=p\lambda_A(b)=|A_b^-|/(p \alpha_A^2)$. Since
    $\E_b Z(b)=1$ and $0\le Z(b)\le \alpha_A^{-1}$, we have
    $\E_b Z(b)^{1+u}\le \alpha_A^{-u}\E_b Z(b)=\alpha_A^{-u}$. This proves \eqref{eq:density}
    for $j=1$.

    Suppose $2\le j\le k$ and the bound has been proved at $j-1$ for every nonempty starting
    set. For each $b$ with $Z(b)>0$, the remaining $j-1$ differences start at $A_b^-$, whose
    density is $\alpha_A^2 Z(b)$. Thus for $\bm b'=(b_2,\ldots,b_j)$ the joint density is
    $D_j^A(b,\bm b')=Z(b)D_{j-1}^{A_b^-}(\bm b')$ when $Z(b)>0$, and is zero otherwise. Applying
    the induction hypothesis to $A_b^-$ whenever $Z(b)>0$, we obtain
    \begin{align*}
        \E_{G^j}(D_j^A)^{1+u}
        &=\frac1p\sum_{b:Z(b)>0} Z(b)^{1+u}
            \E_{G^{j-1}}(D_{j-1}^{A_b^-})^{1+u} \\
        &\le \alpha_A^{-2^{j-1}u}\E_b Z(b)^{1+u(1-2^{j-2})} \\
        &\le \alpha_A^{-2^{j-1}u}.
    \end{align*}
    The last inequality is Jensen's inequality, since the exponent $1+u(1-2^{j-2})$ lies in
    $(0,1]$ and $\E_b Z=1$. Terms with $Z=0$ contribute zero. This proves \eqref{eq:density}.

    Apply it with $A=E$, $j=k$ and $u=1/(q-1)$, taking $q\ge 1+2^k$. The full path density
    $D=D_k^E$ satisfies $\norm{D}_{L^{q/(q-1)}(G^k)}\le\alpha^{-2^{k-1}/q}$. By H\"older's
    inequality in \eqref{eq:path} and the bijection $\bm b\mapsto\bm h(\bm b)$ of $G^k$, this
    gives
    \[
        |S|^{2^k}\le \alpha^{-2^{k-1}/q}\norm{\mathcal K_r}_{L^q(G^k)}.
    \]
    Since $2^{k-1}\log(1/\alpha)/q\le1/2$, the first factor is at most $e^{1/2}$.
\end{proof}

\pdfbookmark[2]{High moments for differences of Cram\'er models}{sec:cramer}
In the next two lemmas write $Q=Q(N)$ and fix the comparison constants in $p\asymp N$. Implicit
constants may depend on these bounds. The forms $n+t_j$ have the same linear part, whereas
\cite[Proposition~5.2]{TaoTeravainen} and \cite[Proposition~4.3]{KMTT} require pairwise linearly
independent linear parts. We therefore apply the fundamental lemma of sieve theory to the
excluded residues. For the comparison of the models in a fixed Gowers norm see
\cite[Lemma~4.5]{KMTT}. Here the order $q$ of the moment of $\mathcal K_r$ grows with
$\log(1/\alpha)$, as required by Lemma~\ref{lem:sparse}.

\begin{lemma}\label{lem:sieve}
    Fix an integer $s\ge1$. Suppose $N$ is sufficiently large, $p\asymp N$, $J$ is an integer
    interval of length at most $N$, and $t_1,\ldots,t_s\in\Z$ satisfy $n+t_j\in[1,N]$ for every
    $n\in J$ and $1\le j\le s$. For any $z_1,\ldots,z_s\in\{w,Q(N)\}$ with $2\le w\le Q(N)$,
    \begin{align}\label{eq:sievecount}
        \frac1p\sum_{n\in J}\prod_{j=1}^s\Cram_{z_j}(n+t_j)
        &=\frac{|J|}{p}\prod_{\ell<Q(N)}\beta_\ell+O_s\bigl(e^{-c_s(\log N)^{4/5}}\bigr), \\
        \beta_\ell &=(1-1/\ell)^{-|S_\ell|}(1-\rho_\ell/\ell),\notag
    \end{align}
    where all products indexed by $\ell$ are over primes, $S_\ell=\{j:\ell<z_j\}$ and
    $\rho_\ell$ is the number of distinct residue classes of $\{-t_j:j\in S_\ell\}$ modulo
    $\ell$. The error is uniform in the shifts and cutoffs.
\end{lemma}
\begin{proof}
    We may assume $J\ne\varnothing$ and $\rho_\ell<\ell$ for every sieve prime. Otherwise both
    the counting function and the proposed main term vanish. Put $Q=Q(N)$. Write
    \[
        Z=\prod_{j=1}^s\frac{W(z_j)}{\varphi(W(z_j))},\qquad
        g(\ell)=\rho_\ell/\ell,\quad \ell<Q.
    \]
    Put $g(1)=1$, set $g(\ell)=0$ for primes $\ell\ge Q$ and extend $g$ completely
    multiplicatively. Then $0\le g(d)<1$ for $d>1$. The left-hand side of \eqref{eq:sievecount}
    is $Z/p$ times the number of integers in $J$ avoiding all the excluded residue classes. We
    verify the hypotheses of \cite[Lemma~5.1]{TaoTeravainen} for this count.

    For square-free $d\mid W(Q)$ put $\rho(d)=\prod_{\ell\mid d}\rho_\ell$, with $\rho(1)=1$. By
    the Chinese remainder theorem there are exactly $\rho(d)$ residue classes modulo $d$ whose
    reduction modulo each prime $\ell\mid d$ is one of the excluded classes. Thus $|J|g(d)+r_d$
    integers in $J$ lie in these classes, with $|r_d|\le\rho(d)\le s^{\omega(d)}$, where
    $\omega(d)$ is the number of distinct prime factors of $d$. This bound is uniform in the
    shifts and in the cutoffs.

    We verify the product condition \cite[(5.1)]{TaoTeravainen} uniformly for
    $2\le v\le z\le Q$. For $\ell>2s$ we have
    $(1-g(\ell))^{-1}\le(1-s/\ell)^{-1}\le(1-1/\ell)^{-s}(1+C_s/\ell^2)$. For the finitely many
    primes $\ell\le2s$ the factors are bounded by $\ell$, since $\rho_\ell<\ell$. Since
    $\sum_\ell\ell^{-2}<\infty$, it follows from Mertens' estimate \cite[Theorem~6.12]{Dusart}
    that
    \[
        \prod_{v\le\ell<z}(1-g(\ell))^{-1}
        \le K_s\left(\frac{\log z}{\log v}\right)^s
    \]
    with $K_s$ depending only on $s$.

    For $n\in J$ define the square-free integer
    \[
        d(n)=\prod_{\substack{\ell<Q\text{ prime}\\ n\bmod\ell\in\{-t_j\bmod\ell:j\in S_\ell\}}}\ell,
        \qquad a_m=|\{n\in J:d(n)=m\}|,\quad m\ge1.
    \]
    Put $a_m=0$ for $m\le0$. The sequence $(a_m)$ is nonnegative, and the sifted sum
    $\sum_{(m,W(Q))=1}a_m$ counts exactly the points avoiding every excluded residue. By the
    preceding count, $\sum_{m:\,d\mid m}a_m=|J|g(d)+r_d$ for each $d\mid W(Q)$, with $r_1=0$.

    Take the sieve dimension to be $s$, the mass parameter to be $|J|$, and the level to be
    $D=N^{1/4}$. Then $\log D/\log Q=\tfrac14(\log N)^{9/10}$, so $D\ge Q^{9s+1}$ for large $N$.
    By \cite[Lemma~5.1]{TaoTeravainen} the sifted sum equals
    \begin{equation}\label{eq:sieveunnormalized}
        |J|\prod_{\ell<Q}(1-g(\ell))
        \bigl(1+O_s(e^{-c_s(\log N)^{9/10}})\bigr)
            +O\left(\sum_{\substack{d\le D\\d\mid W(Q)}}|r_d|\right).
    \end{equation}
    For square-free $d$, $s^{\omega(d)}=\tau_s(d)$, the number of ordered factorizations of $d$
    into $s$ positive factors. Summing first in the last factor gives
    \[
        \sum_{\substack{d\le D\\d\mid W(Q)}}|r_d|\le\sum_{d\le D}\tau_s(d)
        \le D(1+\log D)^{s-1}.
    \]
    Since $Z\ll_s(1+\log Q)^s$ and $Z\prod_{\ell<Q}(1-g(\ell))=\prod_{\ell<Q}\beta_\ell$,
    multiplication of \eqref{eq:sieveunnormalized} by $Z/p$ gives the desired main term. The
    absolute error is at most
    \[
        C_s(1+\log Q)^s
        \big(e^{-c_s(\log N)^{9/10}}+N^{-3/4}(1+\log N)^{s-1}\big)
        \ll_s e^{-c_s'(\log N)^{4/5}},
    \]
    uniformly even for short $J$, since $|J|\le N$ and $p\asymp N$.
\end{proof}

\begin{lemma}\label{lem:cramermoment}
    Fix $k$ and put $s=2^k$. Let $N$ be sufficiently large and $p\asymp N$, with $p>2N$ prime,
    and regard $r(n)=\1_{[1,N]}(n)(\Cram_{Q(N)}(n)-\Cram_w(n))$ as a function on $G=\Z/p\Z$
    extended by zero. For every real $q\ge1$ and $C_kq\le w\le Q(N)$, we have
    \begin{equation}\label{eq:cramermoment}
        \norm{\mathcal K_r}_{L^q(G^k)}
        \ll_k (1+\log w)^s\frac qw+(\log N)^s p^{-1/q}+e^{-c_k(\log N)^{4/5}}.
    \end{equation}
\end{lemma}
\begin{proof}
    For cubes with distinct vertices we use cancellation between the two cutoffs. We treat
    repeated vertices separately.

    First consider distinct integer shifts $t_1,\ldots,t_s$ and an interval $J$ satisfying the
    hypotheses of Lemma~\ref{lem:sieve}. Put $D_t=\prod_{i<j}|t_i-t_j|$ and define
    \[
        V_w(D_t)=\sum_{\ell\ge w}\left(\ell^{-2}+\frac{\1_{\ell\mid D_t}}\ell\right),
    \]
    where the sum runs over primes. For $w\le\ell<Q=Q(N)$ with $\ell\nmid D_t$, the active
    shifts are distinct modulo $\ell$, so $\beta_\ell=1+O_s(\ell^{-2})$. If $\ell\mid D_t$, we
    still have $\beta_\ell=1+O_s(\ell^{-1})$. Hence
    \begin{equation}\label{eq:largeprime}
        \left|\prod_{w\le\ell<Q}\beta_\ell-1\right|\le e^{C_s V_w(D_t)}-1.
    \end{equation}
    For the cancellation, write $z_j(\epsilon)=Q$ if $\epsilon_j=1$ and $z_j(\epsilon)=w$
    otherwise, for $\epsilon\in\{0,1\}^s$. Expand the product as
    \[
        \prod_{j=1}^s(\Cram_Q(n+t_j)-\Cram_w(n+t_j))
        =\sum_{\epsilon\in\{0,1\}^s}(-1)^{s-|\epsilon|}
        \prod_{j=1}^s\Cram_{z_j(\epsilon)}(n+t_j).
    \]
    In Lemma~\ref{lem:sieve}, the product of local factors over $\ell<w$ is the same for every
    $\epsilon$, since every shift is active at these primes. Denote this common product by
    $B_w(t)$. By Mertens' estimate,
    $0\le B_w(t)\le\prod_{\ell<w}(1-1/\ell)^{-s}\ll_s(1+\log w)^s$. If
    $B_\epsilon^{\mathrm{large}}$ is the remaining product over $w\le\ell<Q$, the sum of main
    terms is
    \[
        \frac{|J|}p B_w(t)\sum_\epsilon(-1)^{s-|\epsilon|}
        (B_\epsilon^{\mathrm{large}}-1),
    \]
    since $\sum_\epsilon(-1)^{s-|\epsilon|}=0$. Applying \eqref{eq:largeprime} to each
    difference and adding the $2^s$ error terms in Lemma~\ref{lem:sieve}, we obtain
    \begin{multline}\label{eq:shiftprod}
        \left|\frac1p\sum_{n\in J}\prod_{j=1}^s(\Cram_Q-\Cram_w)(n+t_j)\right| \\
        \ll_s (1+\log w)^s(e^{C_s V_w(D_t)}-1)+e^{-c_s(\log N)^{4/5}}.
    \end{multline}

    To average the right-hand side of \eqref{eq:shiftprod} over random cube shifts, we estimate
    high moments of $V_w$. Put $Z_w(0)=0$ and $Z_w(u)=\sum_{\ell\ge w,\,\ell\mid u}\ell^{-1}$
    for $1\le u<p$. Let $u$ be uniform on $\{0,\ldots,p-1\}$. Expanding a nonnegative Euler
    product and using that the proportion of nonzero multiples of $d$ in this set is at most
    $1/d$, for $0<t\le w$ we obtain
    \begin{align}\label{eq:expmoment}
        \E_u e^{tZ_w(u)}
        &\le\prod_{\ell\ge w}\left(1+\frac{e^{t/\ell}-1}{\ell}\right)
            \le\exp\left(Ct\sum_{\ell\ge w}\ell^{-2}\right)\le e^{Ct/w}.
    \end{align}
    Indeed, first expand the product over $\ell<p$ on $u\ne0$. The constant term contributes
    exactly one after restoring $u=0$ with $Z_w(0)=0$. Each remaining term is supported on
    nonzero multiples of a square-free $d$ and has mean at most its coefficient divided by $d$.
    Now enlarge the product and use $e^{t/\ell}-1\le(e-1)t/\ell$ for $\ell\ge w$.

    Take $\bm h$ uniform on $G^k$. For any two distinct cube vertices $\omega,\omega'$, the
    difference $(\omega-\omega')\cdot\bm h$ is uniform on $G$, since some coefficient is $1$ or
    $-1$. Fix an order on the vertices and write $u_{\omega,\omega'}$ for the representative of
    $(\omega-\omega')\cdot\bm h$ in $[0,p-1]$. With the negative argument reduced modulo $p$,
    set
    \[
        V(\bm h)=\sum_{\ell\ge w}\ell^{-2}
        +\sum_{\omega<\omega'}\bigl(Z_w(u_{\omega,\omega'})+Z_w(-u_{\omega,\omega'}\bmod p)\bigr).
    \]
    This variable is defined on all of $G^k$. The integer shifts used below satisfy
    $t_\omega\equiv\omega\cdot\bm h\pmod p$ and $|t_\omega-t_{\omega'}|\le 2(N-1)<p$. Thus when
    the vertices are distinct modulo $p$ this absolute difference is either $u_{\omega,\omega'}$
    or $p-u_{\omega,\omega'}$. Every prime dividing $D_t$ divides at least one such difference,
    so $V_w(D_t)\le V(\bm h)$.

    The vertex differences need not be independent. Only the marginal laws will enter the moment
    estimate. Put $m_0=2\binom{s}{2}$ and enumerate the terms $Z_w$ in $V$ as
    $Z_1,\ldots,Z_{m_0}$. Each has the law of $Z_w(u)$ for uniform $u\in G$. For $0<t\le c_s w$,
    where $c_s=1/m_0$, H\"older's inequality and \eqref{eq:expmoment} give
    \[
        \E_{\bm h}e^{tV(\bm h)}
        \le e^{C_s t/w}\prod_{l=1}^{m_0}(\E e^{m_0t Z_l})^{1/m_0}
        \le e^{C'_s t/w}.
    \]
    It remains to bound $\norm{e^{C_s V}-1}_q$. For $v\ge0$, use
    $e^{C_s v}-1\le C_s v e^{C_s v}$ and
    $v^q\le\left(\frac{2q}{e c_s w}\right)^q e^{c_s w v/2}$. If $w\ge C'_s q$ with $C'_s$
    sufficiently large, then $C_s q\le c_s w/2$. Consequently
    \begin{equation}\label{eq:expdifference}
        \E_{\bm h}(e^{C_s V}-1)^q\le\left(\frac{C'_s q}{w}\right)^q\E_{\bm h}e^{c_s w
            V}\ll_s\left(\frac{C'_s q}{w}\right)^q.
    \end{equation}
    Taking the $q$th root, we obtain $\norm{e^{C_s V}-1}_q\ll_s q/w$.

    We now apply the estimate to the cube in \eqref{eq:cube}. For fixed $\bm h$, a vertex
    contributes only when its representative belongs to $[1,N]$. In particular the initial
    vertex forces $n\in[1,N]$. If the cube contributes, the shift $\omega\cdot\bm h$ has a
    representative $t_\omega\in[-(N-1),N-1]$, obtained by subtracting $n$ from the
    representative of that vertex. Since $p>2N$, this representative is unique and does not
    depend on $n$. If any such representative is missing then $\mathcal K_r(\bm h)=0$. Otherwise
    the admissible starting points form exactly the integer interval
    $J=\bigcap_{\omega\in\{0,1\}^k}([1,N]-t_\omega)$ which may be empty. For distinct vertices
    the shifts are distinct. Since $r$ is real and $V_w(D_t)\le V(\bm h)$, \eqref{eq:shiftprod}
    followed by \eqref{eq:expdifference} gives the asserted bound on this part of the $L^q$
    norm.

    Degeneracy occurs when some pair of distinct vertices satisfies
    $(\omega-\omega')\cdot\bm h=0$, an event of probability at most $\binom{s}{2}/p$. Use the
    trivial bound $|\mathcal K_r|\ll_s(\log N)^s$ on this event. Its $L^q$ contribution is at
    most $C_s(\log N)^s p^{-1/q}$. Combining the estimates proves \eqref{eq:cramermoment}.
\end{proof}

\Needspace{5\baselineskip}
\pdfbookmark[2]{Uniform local replacement}{part-27}
\begin{theorem}\label{thm:replace}
    Fix $k\ge1$ and let $0<\alpha,\varepsilon<1$. There exist $w\ge2$ and an integer
    $L_{\Lambda}=L_{\Lambda}(\alpha,\varepsilon)$ satisfying
    \begin{align}
        w &\le C(1+\varepsilon^{-1}+\log(1/\alpha))^C, \label{eq:wcomplex} \\
        \log L_{\Lambda} &\le C(1+\varepsilon^{-1}+\log(1/\alpha))^C\alpha^{-1/4}, \label{eq:Ncomplex}
    \end{align}
    such that for every $N\ge L_{\Lambda}$, every interval $I$ of integers with $|I|\ge N$ and
    all functions $f_i\colon\Z\to\C$ with $|f_i|\le1$,
    \begin{equation}\label{eq:sievereplace}
        \left|\{x\in I:|A_N^\Lambda(f;x)-A_N^{\Cram_w}(f;x)|>\varepsilon\}\right|\le\alpha |I|.
    \end{equation}
\end{theorem}
\begin{proof}
    Partitioning $I$ into intervals of lengths between $N$ and $2N$ reduces the proof to
    $N\le|I|\le2N$. By Bertrand's postulate \cite[\S1]{Ramanujan} take a prime
    $(k+2)N<p<2(k+2)N$. All $x\in I$ and $x+i n$ for $1\le i\le k$ and $1\le n\le N$ lie in
    $[\min I,\max I+kN]$, an interval of length at most $(k+2)N$. Reduction modulo $p$ is
    injective there. Extend each spatial function by zero off the image of this interval in
    $G=\Z/p\Z$. In particular, $p>2N$ and $p>k$.

    It suffices to establish separately the two bounds
    \begin{align*}
        |\{x\in I:|A_N^{\Cram_Q}(f;x)-A_N^{\Cram_w}(f;x)|>\varepsilon/2\}| &\le\alpha|I|/2, \\
        |\{x\in I:|A_N^\Lambda(f;x)-A_N^{\Cram_Q}(f;x)|>\varepsilon/2\}| &\le\alpha|I|/2,
    \end{align*}
    where $Q=Q(N)$. We shall choose $w$ in the proof of the first estimate and then choose
    $L_{\Lambda}$ so that both estimates hold for all $N\ge L_{\Lambda}$.

    We first compare the two sieve weights. Put $s=2^k$ and $c_0=1/(4(k+2))$, so that
    $N/(2p)>c_0$ for every admissible $p$. Independently of $N$, $I$ and the functions $f_i$,
    choose
    \[
        q=\left\lceil1+s\big(1+\log(1/(c_0\alpha))\big)\right\rceil,
        \qquad R_*=1+q+\varepsilon^{-1},\qquad w=\lceil A_0R_*^{2s+4}\rceil.
    \]
    First take $A_0$ sufficiently large, and then take $A_1$ sufficiently large in terms of
    $A_0$ and the fixed parameters. For $L=\log N\ge A_1R_*^4$ we have $C_kq\le w\le Q(N)$ as
    required in Lemma~\ref{lem:cramermoment}. Indeed,
    $(\log w)^{10}\ll_{A_0,k}(1+\log R_*)^{10}\ll_{A_0,k}R_*^4$.

    Let $E$ be the exceptional set in the first estimate. Suppose that $|E|>\alpha|I|/2$. Then
    $|E|/p\ge c_0\alpha$, so $q\ge1+2^k(1+\log(p/|E|))$. Put $r=\1_{[1,N]}(\Cram_Q-\Cram_w)$ and
    choose unimodular phases $\omega(x)$ to obtain
    \[
        \left|\E_{x\in E,n\in G}\omega(x)r(n)\prod_i f_i(x+i n)\right|
        >\frac{N}{2p}\varepsilon\ge c_0\varepsilon.
    \]
    By Lemmas~\ref{lem:sparse} and~\ref{lem:cramermoment},
    \begin{equation}\label{eq:contradiction}
        (c_0\varepsilon)^s\le C_k\left((1+\log w)^s\frac qw+
        L^s p^{-1/q}+e^{-c_k L^{4/5}}\right).
    \end{equation}
    By the choice of $w$ and the inequality $t^{2s}e^{-t}\ll_s1$ at $t=L/q$, the first two terms
    satisfy
    \begin{align*}
        (1+\log w)^s q/w &\ll_s q/\sqrt w\le A_0^{-1/2}R_*^{-s-1}, \\
        L^s p^{-1/q} &\le L^s e^{-L/q}\ll_s q^{2s}L^{-s}\le A_1^{-s}R_*^{-2s}.
    \end{align*}
    Since $R_*\ge\varepsilon^{-1}$, we can thus make each of the three terms, including the
    constant $C_k$, less than $(c_0\varepsilon)^s/4$ uniformly for $L\ge A_1R_*^4$. This
    contradicts \eqref{eq:contradiction} and proves the first estimate.

    For the second estimate we use \eqref{eq:gowersinput}. Let $E$ now denote the exceptional
    set in the second estimate and put $r_0=\1_{[1,N]}(\Lambda-\Cram_Q)$. Suppose that
    $|E|>\alpha|I|/2$. Choose phases $\omega(x)$ as before and put $g_0=\1_E\omega$. This time
    both variables are averaged over $G$. By \eqref{eq:gvn} and \eqref{eq:gowersinput} with
    $j=k+1$ and $A=16$,
    \[
        c\alpha\varepsilon\le \frac{|E|}{p}\frac{N\varepsilon}{2p}
        \le\|r_0\|_{U^{k+1}(G)}\ll_k(\log N)^{-16}.
    \]
    We now use the extra factor allowed in the bound for $\log L_{\Lambda}$. If
    $\log N\ge C R_*^C\alpha^{-1/4}$, then $(\log N)^{-16}\le C^{-16} R_*^{-16C}\alpha^4$. Since
    $R_*\ge\varepsilon^{-1}$ and $0<\alpha,\varepsilon<1$, we can choose the constant and
    exponent so that the right-hand side, even after multiplication by the implicit constant, is
    less than $c\alpha\varepsilon$. This contradiction proves the second estimate.

    Take $L_\Lambda=\lceil\exp(C R_*^C\alpha^{-1/4})\rceil$ with $C$ large enough for both
    estimates. For every $N\ge L_\Lambda$ the union of the two exceptional sets has size at most
    $\alpha|I|$. This gives \eqref{eq:sievereplace} with the same $w$ for every such $N$. The
    choices of $w$ and $L_\Lambda$ give \eqref{eq:wcomplex} and \eqref{eq:Ncomplex}.
\end{proof}

Since $\log W(w)\ll w$, the logarithmic period is polynomially bounded in $\varepsilon^{-1}$ and
$\log(1/\alpha)$, as needed in the iteration.

\section{The two prime averages}\label{sec:primeproof}
We now prove Theorem~\ref{thm:finite} for $A_N^\Lambda$ and $A_N^{\PP}$. At each stage we use
Theorem~\ref{thm:replace} for sufficiently large lengths. To count the jumps at the remaining
lengths we use the same grid at every stage. The grid depends only on the size of the jumps.

\pdfbookmark[2]{A uniform comparison and a modulus in the length}{part-28}
For a complex sequence $(F_n)$ with $|F_n|\le1$, put
\[
    B_N^\Lambda=\frac1N\sum_{n\le N}\Lambda(n)F_n\quad(N\ge1),\qquad
    B_N^{\PP}=\frac1{\pi(N)}\sum_{p\le N}F_p\quad(N\ge2),
\]
where $p$ runs over primes in this section. We use the following forms of the prime number
theorem (see \cite[Theorems~5.2 and~6.9]{Dusart}).
\begin{equation}\label{eq:pnt}
    \psi(t):=\sum_{n\le t}\Lambda(n)=t+O(t/\log t),\qquad
    \pi(t)=\frac{t}{\log t}+O\left(\frac{t}{(\log t)^2}\right),\quad t\ge3.
\end{equation}
For the first estimate use $0\le\psi(t)-\sum_{p\le t}\log p\ll\sqrt t\,(\log t)^2$, by counting
prime powers. Frantzikinakis, Host and Kra \cite[Lemma~1]{FHK} show that the difference of the
two averages tends to zero. They sum over $p<N$ and $0\le n<N$. Taking the term at zero to be
zero, the change of endpoints costs at most $1/\pi(N)+(\log N)/N$. To use the same grid for both
averages, we need a uniform rate and an estimate for the change from $M$ to $N$.

\begin{lemma}\label{lem:primemod}
    Uniformly in $F$, for $N\ge3$ we have
    \begin{equation}\label{eq:primecomparison}
        |B_N^{\PP}-B_N^\Lambda|\le C/\log N.
    \end{equation}
    For $0<\delta\le1$ there is an integer $b\le C\delta^{-2}$ such that both sequences satisfy
    \eqref{eq:modulus} throughout their respective domains, uniformly in $F$.
\end{lemma}
\begin{proof}
    First replace $1/\pi(N)$ by $(\log N)/N$ in the average over the primes. The coefficients
    then dominate $(\log p)/N$ for each $p\le N$. Thus, writing
    $\vartheta(N)=\sum_{p\le N}\log p$, we obtain
    \begin{align*}
        |B_N^{\PP}-B_N^\Lambda|
        &\le \left|1-\frac{\pi(N)\log N}{N}\right|
            +\frac{\pi(N)\log N-\vartheta(N)}{N}
            +\frac{\psi(N)-\vartheta(N)}{N} \\
        &\ll 1/\log N
    \end{align*}
    by \eqref{eq:pnt} and the prime power estimate. This proves \eqref{eq:primecomparison}
    uniformly in the sequence.

    Choose $T_0=\lceil\exp(D_0/\delta)\rceil$ with $D_0$ large enough that for every $n\ge T_0$
    both $|\psi(n)/n-1|$ and $|B_n^{\PP}-B_n^\Lambda|$ are at most $\delta/128$. Take
    $b=\lceil D_1\delta^{-2}\rceil$ with $D_1\ge 256$ to be fixed. Suppose $0\le N-M\le4N/b$. If
    $N\ge2T_0$, then $M\ge T_0$ and
    \begin{align*}
        |B_N^\Lambda-B_M^\Lambda|
        &\le (1-M/N)\frac{\psi(M)}M+\frac{\psi(N)-\psi(M)}N \\
        &\le 2(1-M/N)+\delta/64.
    \end{align*}
    Indeed, writing $e_j=\psi(j)/j-1$, the error in the first line is $e_N+(1-2M/N)e_M$. The
    comparison at the two endpoints adds at most $\delta/64$ for $B^{\PP}$. Thus in both cases
    the difference is bounded by $8/b+\delta/32\le\delta/16$.

    For $N<2T_0$ we use $\Lambda(n)\le\log(2T_0)$ for $n\le N$ to obtain
    $|B_N^\Lambda-B_M^\Lambda|\le 2\log(2T_0)(N-M)/N$. For $2\le M\le N$ we also have
    \[
        |B_N^{\PP}-B_M^{\PP}|\le
        2\frac{\pi(N)-\pi(M)}{\pi(N)}\ll\log(2T_0)(N-M)/N,
    \]
    using $\pi(N)\gg N/\log(2N)$. Since $\log(2T_0)\ll\delta^{-1}$, increasing the absolute
    constant $D_1$ proves the claim.
\end{proof}

\Needspace{5\baselineskip}
\pdfbookmark[2]{Local density and transference}{part-29}
\begin{proof}[Proof of Theorem~\ref{thm:finite} for both prime averages]
    Take $B_N(x)=A_N^\Lambda(f;x)$ or $B_N(x)=A_N^{\PP}(f;x)$ in the discrete setting. Apply
    Lemma~\ref{lem:primemod} with $F_n=\prod_i f_i(x+i n)$ to choose $b\ll\delta^{-2}$
    independently of $x$. By Lemma~\ref{lem:round} we need only bound
    $\mathcal J_{\delta/2,\calT}(B,g;I)$ for a nonempty $\calT=[J,L]\cap\mathcal N_b$.

    We verify Proposition~\ref{prop:multiround} with $\iota=1$, threshold $\delta/2$, and
    parameters
    \[
        H=1+b+2/\delta+\log(1/\beta),\qquad
        \varepsilon_m=\frac{\delta}{256m(m+1)},\qquad \alpha_m=\beta e^{-m}.
    \]
    Here $(\delta/2)/16=\delta/32$, so the initial sets are exactly the $E_N$ in
    \eqref{eq:localhyp}. Apply Theorem~\ref{thm:replace} at density $\alpha_m$ and accuracy
    $\varepsilon_m/4$. The resulting $w_m$ and $L_m'=L_\Lambda(\alpha_m,\varepsilon_m/4)$
    satisfy
    \begin{equation}\label{eq:params}
        w_m\le C(H+m)^C,\qquad
        \log L_m'\le C(H+m)^C\beta^{-1/4}e^{m/4}.
    \end{equation}
    Set $u_m=\Cram_{w_m}$, $W_m=W(w_m)$ and $M_m=\max(1,\|u_m\|_\infty)$. Since
    $\log W_m\ll w_m$ and $M_m\ll1+\log w_m$, we have $M_m+\log W_m\le C(H+m)^C$. To include the
    ordinary prime averages and ensure that the cutoffs are nondecreasing, put
    \[
        L_m=\max_{1\le j\le m}\big\{L_j',3,\lceil\exp(4C_*/\varepsilon_j)\rceil\big\},
    \]
    where $C_*$ is the constant in \eqref{eq:primecomparison}. The right-hand side of the second
    bound in \eqref{eq:params} increases in $m$ and dominates $1+4C_*/\varepsilon_m$ after
    enlarging $C$. This proves \eqref{eq:roundgrowth}.

    For $N\ge L_m$ the two prime averages differ by at most $\varepsilon_m/4$ at every point.
    Thus for either choice of $B_N$,
    \[
        \{|B_N-A_N^{u_m}|>\varepsilon_m/2\}
        \subseteq\{|A_N^\Lambda-A_N^{u_m}|>\varepsilon_m/4\}.
    \]
    By \eqref{eq:sievereplace} the latter set meets each interval $I'$ of length at least $N$ in
    at most $\alpha_m|I'|$ points. Intersecting with $I$ gives \eqref{eq:roundreplace}.
    Proposition~\ref{prop:multiround} now yields
    $\mathcal J_{\delta/2,\calT}(B,g;I)\le C H^C\beta^{2\kappa}$. It follows from
    Lemma~\ref{lem:round} that the left-hand side of \eqref{eq:finite} is at most
    $18b\beta+2CH^C\beta^{2\kappa}$. Since $b\ll\delta^{-2}$ and
    $(1+\log(1/\beta))^C\beta^\kappa\ll_{C,\kappa}1$, this is bounded by
    $C'\delta^{-C'}\beta^\kappa$, as required.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:prime}]
    First suppose that $f$ is normalized. In Theorem~\ref{thm:finite} take $\beta=1$ and $g=0$.
    We start at $J=1$ for $A^\Lambda$ and at $J=2$ for $A^{\PP}$. Applying
    \eqref{eq:transfercommon} and letting the upper endpoint tend to infinity, we obtain
    \eqref{eq:mainprime} by adding the two estimates.

    By the dyadic jump criterion both sequences converge on a common set of full measure.
    Applying \eqref{eq:primecomparison} to $F_n=\prod_i f_i(T^{i n}x)$, we see that the two
    limits agree on this set. Since $\psi(N)/N$ is bounded, convergence in $L^r(\mu)$ for
    $1\le r<\infty$ follows by dominated convergence. The general case follows by rescaling the
    functions.
\end{proof}

\begin{remark}\label{rem:primeequivalence}
    There is also a pointwise comparison of jump counts for every sequence $|F_n|\le1$. For
    $0<\delta\le1$,
    \[
        J_\delta(B^{\PP})\le J_{\delta/2}(B^\Lambda)+C\delta^{-2},\qquad
        J_\delta(B^\Lambda)\le J_{\delta/2}(B^{\PP})+C\delta^{-2}.
    \]
    Indeed, put $L=\lceil\exp(C/\delta)\rceil$. For $N\ge L$ the two averages differ by at most
    $\delta/4$. Hence each $\delta$-jump of one sequence with both endpoints in $[L,\infty)$ is
    a $\delta/2$-jump of the other. At most one pair of endpoints straddles $L$. Up to $L$ the
    total variation of $B^{\PP}$ is at most $2\sum_{j\le\pi(L)}1/j$. For $B^\Lambda$ we use
    $|B_{n+1}^\Lambda-B_n^\Lambda|\le(\Lambda(n+1)+C)/(n+1)$ and the estimate
    $\sum_{n\le L}\Lambda(n)/n\ll 1+\log L$ obtained by summation by parts. Thus each total
    variation up to $L$ is $O(1+\log L)$. Even when two pairs share an endpoint, their half-open
    intervals use disjoint sets of consecutive increments. Hence the number of early jumps is at
    most the total variation divided by $\delta$, giving the additive term $O(\delta^{-2})$.
    This term does not decrease with $\beta$. For this reason the proof of
    Theorem~\ref{thm:finite} above treats the two normalizations together on the grid.
\end{remark}

\section{Polynomial phases, mean approximation and nilsequences}\label{sec:weightedapplications}
\pdfbookmark[2]{Polynomial phases}{part-30}
Recall that $e(t)=\exp(2\pi it)$. We denote the sequence $(e(P(n)))_{n\ge1}$ by $e(P)$. We first
consider averages weighted by a polynomial phase. The estimates below are uniform in the
coefficients of $P$. For phases of degree at most $s$ we pass to a product system and use the
$k+s+1$ consecutive multiples $n,2n,\ldots,(k+s+1)n$.

\begin{corollary}\label{cor:phaseweights}
    Let $(X,\mathcal B,\mu,T)$ be an invertible measure preserving system. Fix integers
    $k,s\ge1$ and let $f_1,\ldots,f_k\in L^\infty(\mu)$ satisfy $\|f_i\|_\infty\le1$ for
    $1\le i\le k$. Then for $0<\delta\le1$,
    \begin{equation}\label{eq:phasejump}
        \sup_{\substack{P\in\R[t]\\\deg P\le s}}\int_X
        \big(J_\delta^{e(P)}+J_\delta^{\Lambda e(P)}+J_\delta^{\PP,e(P)}\big)(f;x)\,d\mu(x)
        \le C\delta^{-C}.
    \end{equation}
    For a $q$-periodic $v$ of modulus at most one,
    \begin{equation}\label{eq:phasejumpint}
        \sup_{\substack{P\in\R[t]\\\deg P\le s}}\int_X J_\delta^{v e(P)}(f;x)\,d\mu(x)
        \le C(1+\delta^{-1}+\log q)^C.
    \end{equation}
    Here $C$ depends only on $k$ and $s$ and may be ineffective in \eqref{eq:phasejump}. The
    estimates in Corollary~\ref{cor:oscvariation} hold for these averages, with the constants
    and the lower bound on $r$ also depending on $s$. For arbitrary
    $f_1,\ldots,f_k\in L^\infty(\mu)$ and each fixed phase and weight, the averages converge
    $\mu$-almost everywhere and in $L^r(\mu)$ for every $1\le r<\infty$. The two prime averages
    have the same limit.
\end{corollary}
\begin{proof}
    Fix $P(t)=\sum_{r=0}^s\theta_rt^r\in\R[t]$. We shall write $e(P(n)-\theta_0)$ as a product
    of functions evaluated along the iterates $(k+1)n,\ldots,(k+s+1)n$ of a single
    transformation. The identity will hold at every point of the auxiliary system.

    Let $Y=\prod_{r=1}^s\T^r$, with product Haar probability $m_Y$. Denote the coordinates of
    $y\in Y$ by $y_{r,l}$, $1\le l\le r\le s$. Define an affine transformation on the $r$th
    torus by
    \[
        R_r(y_1,\ldots,y_r)=(y_1+\theta_r,y_2+y_1,\ldots,y_r+y_{r-1})
    \]
    (with $R_1(y_1)=y_1+\theta_1$), all coordinates being taken modulo one. Its linear part is a
    triangular integer matrix of determinant one, so $R_r$ is invertible and preserves Haar
    probability. Set $R=\prod_{r=1}^sR_r$. For each integer $m\ge0$, the last coordinate of the
    $r$th component satisfies
    \begin{equation}\label{eq:phaseiterate}
        (R^m y)_{r,r}=y_{r,r}+\sum_{l=1}^{r-1}\binom ml y_{r,r-l}+\binom mr\theta_r\pmod 1.
    \end{equation}
    This follows by induction on $m$ from the update rule in each coordinate and the identity
    $\binom{m+1}l=\binom ml+\binom m{l-1}$. In particular, with any real representatives of the
    coordinates, the right-hand side is a polynomial in $m$ of degree at most $r$ with
    coefficient $\theta_r/r!$ in degree $r$.

    Set $b_j=k+1+j$ for $0\le j\le s$. We claim that for $1\le r\le s$,
    \begin{equation}\label{eq:phasefinite}
        \sum_{j=0}^r(-1)^{r-j}\binom rj (R^{b_jn}y)_{r,r}
        =\theta_r n^r\pmod1.
    \end{equation}
    Indeed, if $Q_r(m)$ denotes the polynomial on the right of \eqref{eq:phaseiterate} before
    reduction modulo one, then $j\mapsto Q_r((k+1+j)n)$ has degree at most $r$ and coefficient
    $\theta_r n^r/r!$ in degree $r$. The $r$th forward difference at zero annihilates all
    monomials of degree less than $r$ and maps $j^r$ to $r!$. Since its coefficients are the
    integers $(-1)^{r-j}\binom rj$, it is also well defined after reduction modulo one. This
    proves \eqref{eq:phasefinite}.

    For each $0\le j\le s$ define a function of modulus one on $Y$ by
    \[
        \phi_j(y)=e\!\left(\sum_{r=\max(1,j)}^s(-1)^{r-j}\binom rj y_{r,r}\right).
    \]
    By \eqref{eq:phasefinite}, we have
    \begin{equation}\label{eq:phaseproduct}
        \prod_{j=0}^s\phi_j(R^{b_jn}y)
        =e\!\left(\sum_{r=1}^s\theta_r n^r\right)=e(P(n)-\theta_0)
    \end{equation}
    for every $y\in Y$ and every $n\in\N$.

    The product transformation $T\times R$ is invertible and preserves $\mu\times m_Y$. Put
    $F_i(x,y)=f_i(x)$ for $1\le i\le k$ and $F_{k+1+j}(x,y)=\phi_j(y)$ for $0\le j\le s$.
    Write $\widetilde A_N$ for the average of these $k+s+1$ functions at consecutive multiples
    of $n$. Term by term, for every $(x,y)$,
    \[
        \widetilde A_N^v(x,y)=e(-\theta_0) A_N^{v e(P)}(f;x),\qquad
        \widetilde A_N^{\PP}(x,y)=e(-\theta_0) A_N^{\PP,e(P)}(f;x),
    \]
    where the first identity holds for every time weight $v$, in particular for $v=1$ and
    $v=\Lambda$. Both expressions are independent of $y$, and the factor $e(-\theta_0)$ does not
    affect the number of jumps. Apply Theorems~\ref{thm:jump} and~\ref{thm:prime} with $k+s+1$
    in place of $k$ and integrate over $Y$. This gives \eqref{eq:phasejump} and
    \eqref{eq:phasejumpint} with constants independent of $P$. The remaining assertions follow
    from \eqref{eq:variationfromjumps}, the dyadic jump criterion, \eqref{eq:primecomparison}
    and dominated convergence.
\end{proof}
In \eqref{eq:phasejump} and \eqref{eq:phasejumpint} the supremum is outside the integral. The
preceding proof therefore allows the exceptional set to depend on the phase. For the integer
averages Corollary~\ref{cor:nilweights} below gives a common set for all phases and periodic
weights. Indeed, apply Chu \cite[Proposition~2.1]{Chu} to the rotation $t\mapsto t+\theta_r$ on
$\T$, the polynomial $n^r$, the initial point $0$ and the function $e(t)$. Thus
$(e(\theta_r n^r))_n$ is a basic nilsequence for each $r\ge1$. A periodic weight is also a basic
nilsequence, as one sees by using a rotation of a finite cyclic group. Taking products and
multiplying by the constant $e(\theta_0)$ gives the assertion.

\Needspace{5\baselineskip}
\pdfbookmark[2]{Finite phase sums and mean approximation}{part-31}
\begin{corollary}\label{cor:phasesums}
    Under the hypotheses of Corollary~\ref{cor:phaseweights}, let
    $w=\sum_{\ell=1}^M c_\ell e(P_\ell)$, $\deg P_\ell\le s$, and
    $L_0=\max(1,\sum_\ell|c_\ell|)$. Then for $0<\delta\le1$,
    \begin{equation}\label{eq:sumjump}
        \int_X\big(J_\delta^w+J_\delta^{\Lambda w}+J_\delta^{\PP,w}\big)(f;x)\,d\mu(x)\le CM(L_0/\delta)^C.
    \end{equation}
    For each fixed $w$ all three averages converge almost everywhere. If $v$ is any $q$-periodic
    weight with $|v|\le1$, then
    \begin{equation}\label{eq:periodicprimejump}
        \int_X (J_\delta^{\Lambda v}+J_\delta^{\PP,v})(f;x)\,d\mu(x)\le C(q+\delta^{-1})^C.
    \end{equation}
    The constants depend only on $k$ and $s$ (take $s=1$ in the periodic estimate), and may be
    ineffective for prime weights.
\end{corollary}
\begin{proof}
    For each of the three averages write $B_N=\sum_\ell c_\ell B_{\ell,N}$, where $B_{\ell,N}$
    is the corresponding average with phase $e(P_\ell)$. By the triangle inequality, each
    $\delta$-jump of $B$ is a $\delta/L_0$-jump of at least one $B_\ell$. Assign each pair of
    endpoints to one such $\ell$. The subsequence assigned to each $\ell$ still satisfies the
    ordering in \eqref{eq:jumps}. Hence $J_\delta(B)\le\sum_\ell J_{\delta/L_0}(B_\ell)$, and
    \eqref{eq:sumjump} follows from Corollary~\ref{cor:phaseweights}. Almost everywhere
    convergence follows by considering the dyadic thresholds.

    For the $q$-periodic weight $v$ with $|v|\le1$, write
    \[
        c_h=\frac1q\sum_{u=0}^{q-1}v(u)e(-hu/q),\qquad
        v(n)=\sum_{h=0}^{q-1}c_he(hn/q).
    \]
    Here $c_h$ are normalized coefficients. Parseval's identity gives
    $\sum_{h=0}^{q-1}|c_h|^2\le1$, so $\sum_{h=0}^{q-1}|c_h|\le\sqrt q$. Applying
    \eqref{eq:sumjump} with $s=1$ and $M=q$ gives \eqref{eq:periodicprimejump}. For averages
    over the integers the bound in Theorem~\ref{thm:jump} is polynomial in $\delta^{-1}$ and
    $\log q$.
\end{proof}

For bounded weights define the two mean seminorms by
\[
    \|w\|_{B^1}=\limsup_{N\to\infty}\frac1N\sum_{n=1}^N|w(n)|,\qquad
    \|w\|_{B^1(\PP)}=\limsup_{N\to\infty}\frac1{\pi(N)}\sum_{\substack{p\le N\\p\in\PP}}|w(p)|.
\]
A trigonometric polynomial is a finite linear combination of the sequences
$(e(\theta n))_{n\ge1}$ with $\theta\in\R$, and a Bohr almost periodic weight is a uniform limit
of such polynomials.
\begin{corollary}\label{cor:besicovitch}
    Let $(X,\mathcal B,\mu,T)$ be an invertible measure preserving system and let
    $k\ge1$. Let $f$ be normalized and let $w$ be a fixed bounded weight.
    \begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
        \item If $w$ is a limit of trigonometric polynomials in $B^1$, then $A_N^w$ converges
            almost everywhere.
        \item If the approximation holds in $B^1(\PP)$, then $A_N^{\PP,w}$ and $A_N^{\Lambda w}$
            converge almost everywhere with equal limits.
        \item If $w$ is Bohr almost periodic, all three averages converge almost everywhere, and
            the jump counts are integrable at every positive threshold.
    \end{enumerate}
    In (i) and (ii) one may use finite sums of polynomial phases as approximants. In (iii) put
    $C_1=\max(1,\sup_N N^{-1}\sum_{n\le N}\Lambda(n))$. For $0<\delta\le1$, if a trigonometric
    polynomial with $M$ terms and sum of absolute values of coefficients at most $L_0$, where
    $L_0\ge1$, approximates $w$ uniformly to within $\delta/(4C_1)$, then the sum of the three
    jump integrals is bounded by $CM(L_0/\delta)^C$.
\end{corollary}
\begin{proof}
    For (i) and (ii), choose finite sums of polynomial phases $Q_j$ with approximation error at
    most $2^{-j}$ in the indicated seminorm. By Corollary~\ref{cor:phasesums} the corresponding
    averages converge for every $j$ on a common set of full measure. At each point of this set,
    $\limsup_{M,N\to\infty}|A_M^w(f;x)-A_N^w(f;x)|\le2\|w-Q_j\|_{B^1}$ in (i), since the $f_i$
    are bounded by one. In (ii) the same estimate holds for the prime averages with $B^1(\PP)$
    in place of $B^1$. Let $j\to\infty$. In (ii) apply \eqref{eq:primecomparison} to
    $w(n)\prod_i f_i(T^{i n}x)$ after rescaling. The two prime averages differ by at most
    $C\|w\|_\infty/\log N$, so they have the same limit.

    For (iii), let $Q_\delta$ be a trigonometric polynomial as in the statement. Replacing $w$
    by $Q_\delta$ changes each average by at most $\delta/4$ at every length. Hence every
    $\delta$-jump for $w$ is a $\delta/2$-jump for $Q_\delta$. Now use \eqref{eq:sumjump} with
    $s=1$ and threshold $\delta/2$. For $\delta>1$ use monotonicity of the counts. The
    convergence assertions extend to arbitrary bounded functions by rescaling.
\end{proof}

The hypothesis in (i) does not suffice for (ii). Let $p_l$ be the $l$th prime. Put $M_0=0$ and
$M_j=2^{2^j}$ for $j\ge1$. Set $w(p_l)=(-1)^j$ for $M_{j-1}<l\le M_j$ and $w(n)=0$ off the
primes. Since the primes have density zero, $\|w\|_{B^1}=0$. Among the first $M_j$ primes the
last block has proportion $1-M_{j-1}/M_j\to1$. Hence the prime means have subsequences tending
to $1$ and $-1$. It suffices to take $f_i=1$ for every $i$.

\pdfbookmark[2]{Nilsequence weights and universal return times}{sec:nilweights}
We recall the definitions in \cite[Section~3.1]{HKseq}. Let $s\ge1$. A basic $s$-step
nilsequence is a sequence $(F(g^ny))_{n\in\Z}$, where $G$ is a nilpotent Lie group of step at
most $s$, $\Gamma$ is a discrete cocompact subgroup, $g\in G$, $y\in G/\Gamma$ and
$F\in C(G/\Gamma)$. An $s$-step nilsequence is a uniform limit of basic $s$-step nilsequences.
In the following corollary we also allow uniform limits of nilsequences of possibly unbounded
step.

For $f(T^n x)$ on an ergodic system, the existence of a common set of full measure for all
nilsequence weights is due to Host and Kra \cite[Theorem~2.22]{HKseq}. Eisner and Zorin-Kranich
\cite[Theorem~1.2]{EZK} give a uniform estimate for nilsequence weights on a fixed nilmanifold
with a rational filtration, with a Sobolev norm on the test function, under orthogonality to the
corresponding Host--Kra factor.

For two bounded functions on a standard ergodic system, Assani, Duncan and Moore
\cite[Theorem~2.3(1)--(2)]{ADM} prove uniform decay for linear phases when one function is
orthogonal to $\mathcal Z_2$ and simultaneous convergence when both are measurable with respect
to $\mathcal Z_2$. For nilsequence weights the assertion in (i) below for two functions is
\cite[Theorem~1.7]{AssaniNil}. In this case (ii) follows from Assani and Moore
\cite[Theorem~1.5]{AMnorm} by inserting the constant function $1$ at the unused positive powers
of the second transformation.

On an invertible ergodic system, Theorem~\ref{thm:jump} gives property $P_k$ along $[1,N]$ for
the parameters $1,\ldots,k$. Thus (i) follows in this case from Zorin-Kranich
\cite[Proposition~1.3 and Corollary~1.4]{ZKWW}. We give a proof which does not require
ergodicity. The averages in (i) are over the integers. For convergence of the mean of a
nilsequence itself along the primes see Eisner \cite[Theorem~1.3]{EisnerPrime}.

\Needspace{8\baselineskip}
\begin{corollary}\label{cor:nilweights}
    Let $(X,\mathcal B,\mu,T)$ be an invertible measure preserving system and let
    $k\ge1$. For any $f_1,\ldots,f_k\in L^\infty(\mu)$ there exists a measurable set
    $X_0\subseteq X$ with $\mu(X_0)=1$ such that for every $x\in X_0$ the following assertions
    hold.
    \begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
        \item For every nilsequence $b=(b_n)$, the limit
            \begin{equation}\label{eq:nilmain}
                \lim_{N\to\infty}\frac1N\sum_{n=1}^N b_n\prod_{i=1}^k f_i(T^{i n}x)
            \end{equation}
            exists.
        \item For every invertible measure preserving system $(Y,\mathcal D,\nu,S)$, every
            $\ell\ge1$, all distinct positive integers $c_1,\ldots,c_\ell$, and all
            $g_1,\ldots,g_\ell\in L^\infty(\nu)$, the averages
            \begin{equation}\label{eq:nilreturn}
                \frac1N\sum_{n=1}^N\prod_{i=1}^k f_i(T^{i n}x)\prod_{j=1}^\ell g_j(S^{c_j n}y)
            \end{equation}
            converge in $L^2(\nu)$.
    \end{enumerate}
\end{corollary}
\begin{proof}
    We first prove (i) when $(X,\mathcal B,\mu)$ is a Lebesgue probability space. It suffices
    to consider real functions bounded by one, since we can rescale, expand into real and
    imaginary parts and intersect finitely many sets of full measure. We choose representatives
    satisfying the bounds everywhere.

    Write $T^n F=F\circ T^n$. For a real bounded function $F$, denote by $\HKnorm{F}_{q,T}$ the
    Host--Kra seminorm of order $q$ and by $\mu^{[q]}$ the corresponding cube measure. We use
    the definitions in \cite[Section~2.2]{CFH}, which do not require ergodicity. Let
    $\mathbf I=([1,N])_{N\ge1}$. For real functions $F_1,\ldots,F_k$ bounded by one put
    $u_x(n)=\prod_{i=1}^k F_i(T^{i n}x)$ for $n\in\Z$. We claim that for $r\ge2$ the local
    seminorm $\|u_x\|_{\mathbf I,r}$ of \cite[Definition~2.3]{HKseq} exists almost everywhere
    and that, for every $1\le j\le k$,
    \begin{equation}\label{eq:localHK}
        \int_X\|u_x\|_{\mathbf I,r}^{2^r}\,d\mu(x)
        \le k j^{r/2^k}\HKnorm{F_j}_{k+r,T}^{2^r}.
    \end{equation}

    We first show that for real functions $H_1,\ldots,H_k$ bounded by one and $1\le j\le k$,
    \begin{equation}\label{eq:scalarHK}
        \limsup_{N\to\infty}\left|\int_X \E_{1\le n\le N}
        \prod_{i=1}^k T^{i n}H_i\,d\mu\right|\le k\HKnorm{H_j}_{k,T}.
    \end{equation}
    Write $\mu=\int_X\mu_z\,d\mu(z)$ for the ergodic decomposition. For almost every $z$, Host
    and Kra \cite[Theorem~12.1, (33)]{HK} bound the limsup of the $L^2(\mu_z)$ norms of these
    averages by $j\HKnorm{H_j}_{k,\mu_z}$. Changing the range of summation from $0\le n<N$ to
    $1\le n\le N$ costs at most $2/N$. By Cauchy--Schwarz the same bound holds for the limsup of
    the absolute values of the integrals on that component. Since the averages are bounded by
    one and $j\le k$, the reverse Fatou inequality, H\"older's inequality and \cite[(9)]{CFH}
    bound the left-hand side of \eqref{eq:scalarHK} by
    \[
        k\int_X\HKnorm{H_j}_{k,\mu_z}\,d\mu(z)
        \le k\left(\int_X\HKnorm{H_j}_{k,\mu_z}^{2^k}\,d\mu(z)\right)^{1/2^k}
        =k\HKnorm{H_j}_{k,T}.
    \]
    Here the subscript $\mu_z$ indicates the seminorm on the corresponding ergodic component.

    For $\bm h=(h_1,\ldots,h_r)\in\Z^r$ write
    \[
        \Delta_{\bm h}^{T}F=\prod_{\omega\in\{0,1\}^r}T^{\omega\cdot\bm h}F,
        \qquad D_H=\{0,\ldots,H-1\}.
    \]
    We shall use the identity
    \begin{equation}\label{eq:cubeHK}
        \lim_{H\to\infty}\E_{\bm h\in D_H^r}
        \HKnorm{\Delta_{\bm h}^T F}_{k,T}^{2^k}
        =\HKnorm{F}_{k+r,T}^{2^{k+r}}.
    \end{equation}
    To see this, let $R=T^{[k]}$ act diagonally on the cube system with measure $\mu^{[k]}$ and
    put $G((x_v)_v)=\prod_{v\in\{0,1\}^k}F(x_v)$. The summand on the left is
    $\int\Delta_{\bm h}^R G\,d\mu^{[k]}$, since $F$ is real. By the cubic average formula for
    general systems \cite[Section~3.1, (14)--(15)]{CFH}, its average tends to
    $\HKnorm{G}_{r,R}^{2^r}$. Replacing $[1,H]^r$ by $D_H^r$ changes a proportion $O_r(1/H)$ of
    the terms. By the recursive definition using relatively independent squares, the $r$th cube
    measure of this system is $\mu^{[k+r]}$ after grouping the coordinates. This proves
    \eqref{eq:cubeHK} with a single limit in $H$.

    For every $\bm h\in\Z^r$ we have
    \[
        \prod_{\omega\in\{0,1\}^r} u_x(n+\omega\cdot\bm h)
        =\prod_{i=1}^k (\Delta_{i\bm h}^{T}F_i)(T^{i n}x).
    \]
    For each $\bm h$ the averages of the right-hand side converge almost everywhere by
    Theorem~\ref{thm:jump}. Since $\Z^r$ is countable, a single set of full measure works for
    all $\bm h$. Denote their limits by $c_x(\bm h)$. This is property $P(r)$ of
    \cite[Definition~2.1]{HKseq} for $u_x$, since the functions are real. By
    \cite[Proposition~2.2 and Definition~2.3]{HKseq},
    \[
        \|u_x\|_{\mathbf I,r}^{2^r}
        =\lim_{H\to\infty}\E_{\bm h\in D_H^r} c_x(\bm h).
    \]
    Set the limits equal to zero off this set. By dominated convergence, first for the
    $H$-average and then for each fixed $\bm h$ in the $n$-average, we may apply
    \eqref{eq:scalarHK} and H\"older's inequality to obtain
    \begin{align*}
        \int_X\|u_x\|_{\mathbf I,r}^{2^r}\,d\mu(x)
        &=\lim_{H\to\infty}\E_{\bm h\in D_H^r}\int_X c_x(\bm h)\,d\mu(x) \\
        &\le k\limsup_{H\to\infty}
            \left(\E_{\bm h\in D_H^r}\HKnorm{\Delta_{j\bm h}^T F_j}_{k,T}^{2^k}
            \right)^{1/2^k}.
    \end{align*}
    The map $\bm h\mapsto j\bm h$ embeds $D_H^r$ in $D_{jH}^r$. Since the summands are
    nonnegative and $|D_{jH}^r|/|D_H^r|=j^r$, the last mean is at most $j^r$ times the mean of
    $\HKnorm{\Delta_{\bm h}^T F_j}_{k,T}^{2^k}$ over $D_{jH}^r$. Taking the $2^k$th root and
    using \eqref{eq:cubeHK} gives \eqref{eq:localHK}.

    We now use this estimate to obtain a set of full measure independent of the weight. Fix
    $s\ge1$ and put $r=s+1$ and $d=k+r-1$. If $\HKnorm{F_j}_{k+r,T}=0$ for some $j$, then
    $\|u_x\|_{\mathbf I,r}=0$ almost everywhere by \eqref{eq:localHK}. At every point where
    property $P(r)$ holds and this seminorm vanishes, \cite[Corollary~2.14]{HKseq} gives, for
    every $s$-step nilsequence $b$ and every $\eta>0$,
    \[
        \limsup_{N\to\infty}\left|\E_{1\le n\le N} b_n u_x(n)\right|
        \le C(b,\eta)\|u_x\|_{\mathbf I,r}+\eta\|u_x\|_\infty\le\eta.
    \]
    Thus all these limits are zero on a set chosen before $b$.

    Let $z_i=\E_\mu(f_i\mid\mathcal Z_d(T))$, where $\mathcal Z_d(T)$ is the Host--Kra factor of
    order $d$. Choose representatives with $|z_i|\le1$ everywhere. By \cite[(10)]{CFH},
    $\HKnorm{f_i-z_i}_{k+r,T}=0$. Replace the $f_i$ by the $z_i$ one at a time. Each difference
    contains a factor $f_i-z_i$, which we divide by two to apply the preceding argument. It
    therefore suffices to prove (i) with the $z_i$.

    Apply Chu, Frantzikinakis and Host \cite[Proposition~3.1(i)--(iii)]{CFH} to $z_i$ and the
    linear polynomial $n\mapsto i n$. For every $l\ge1$ we obtain $z_{i,l}$ with
    $\|z_{i,l}\|_\infty\le1$ and $\|z_i-z_{i,l}\|_{L^1(\mu)}\le2^{-l}$ such that for almost
    every $x$ the sequence $(z_{i,l}(T^{i n}x))_{n\ge1}$ is a $d$-step nilsequence. We choose
    representatives bounded by one everywhere.

    Apply Birkhoff's ergodic theorem \cite[Theorem~6.2.1]{Durrett} to $|z_i-z_{i,l}|$ and the
    measure preserving transformation $T^i$. Changing the range from $0\le n<N$ to $1\le n\le N$
    costs at most $2/N$. Thus the limits
    \[
        e_{i,l}(x)=\lim_{N\to\infty}\E_{1\le n\le N}|z_i-z_{i,l}|(T^{i n}x)
    \]
    exist almost everywhere and in $L^1(\mu)$. Since
    $\int e_{i,l}\,d\mu=\|z_i-z_{i,l}\|_1\le2^{-l}$, we have
    $\sum_{i,l}\int e_{i,l}\,d\mu\le k$. It follows that $\sum_i e_{i,l}(x)\to0$ almost
    everywhere. Take a common set of full measure for the nilsequence and convergence assertions
    for all $i,l$ and for this last limit. At each of its points the sequence
    $b_n\prod_i z_{i,l}(T^{i n}x)$ has a mean for every $s$-step nilsequence $b$. Indeed,
    products of basic nilsequences are basic nilsequences on the product nilmanifold and have a
    mean by Host and Kra \cite[Corollary~3.4]{HKseq}. Uniform approximation on the positive
    integers suffices to pass to the limit. Moreover,
    \[
        \limsup_{N\to\infty}\left|\E_{1\le n\le N}b_n
        \left(\prod_i z_i(T^{i n}x)-\prod_i z_{i,l}(T^{i n}x)\right)\right|
        \le\|b\|_\infty\sum_i e_{i,l}(x).
    \]
    The Cauchy criterion proves convergence for the $z_i$. Intersect this set with those
    obtained for the $k$ differences and then take the intersection over $s\ge1$. This gives a
    set of full measure valid for all finite steps. On this same set, changing $b$ to $b'$
    changes each normalized average by at most $\|b-b'\|_\infty$. This proves (i) also for
    uniform limits with unbounded steps.

    We now prove (i) on an arbitrary probability space. Let $K\subset\C$ be a closed disk
    containing the ranges of the bounded representatives chosen in Section~\ref{sec:prelim}.
    Let $\sigma$ be the left shift on $\Omega=(K^k)^\Z$. Define $\pi\colon X\to\Omega$ by
    $\pi(x)_n=(f_1(T^n x),\ldots,f_k(T^n x))$ for $n\in\Z$. Since $T$ is invertible, this map
    is well defined and measurable, and $\pi\circ T=\sigma\circ\pi$. Thus $\pi_*\mu$ is
    invariant under the invertible shift $\sigma$. As $\Omega$ is compact and metrizable, the
    completion of this Borel probability space is a Lebesgue probability space.

    For $F_i(\omega)=\omega_{0,i}$ we have $F_i(\sigma^{i n}\pi(x))=f_i(T^{i n}x)$. Apply
    (i) on the completed shift system to $F_1,\ldots,F_k$. The resulting set of full measure
    contains a Borel set $B$ of full measure. Hence $X_0=\pi^{-1}(B)$ is measurable and has
    full measure, and \eqref{eq:nilmain} converges there for every nilsequence.

    To prove (ii), fix $x\in X_0$ and put $u_x(n)=\prod_{i=1}^k f_i(T^{i n}x)$ for $n\in\Z$.
    Let $c_*=\max_{1\le j\le\ell}c_j$. By (i), the averages of $u_x(n)b_n$ converge for every
    $c_*$-step nilsequence $b$. Changing $[1,N]$ to $[0,N-1]$ affects only two bounded terms.

    We may assume that $(Y,\mathcal D,\nu)$ is a Lebesgue probability space. Indeed, applying
    the same construction to $S$ and $g_1,\ldots,g_\ell$, we obtain a two-sided shift system.
    The averages in \eqref{eq:nilreturn} are the pullbacks of the corresponding averages of
    its coordinate functions. The $L^2$ norms of differences are therefore the same on the
    two systems. By the Cauchy criterion it suffices to prove convergence on the shift system.

    For $1\le m\le c_*$ put $G_m=g_j$ if $m=c_j$ and $G_m=1$ otherwise. Host and Kra
    \cite[Theorem~2.24]{HKseq} give convergence in $L^2(\nu)$ for these consecutive powers
    with weight $u_x$. Returning to $[1,N]$ costs at most
    $2\|u_x\|_\infty\prod_j\|g_j\|_\infty/N$ in $L^2(\nu)$. This proves (ii) for the same
    $x$, independently of the second system, the $c_j$ and the $g_j$.
\end{proof}

\Needspace{6\baselineskip}
\begin{remark}\label{rem:commonset}
    The set $X_0$ in Corollary~\ref{cor:nilweights} is independent of the nilsequence. This
    assertion does not provide a rate of convergence uniform in the weight. In both
    \eqref{eq:phasejump} and \eqref{eq:phasejumpint} the supremum is taken outside the integral.
    Both assertions of the corollary use the unweighted pointwise theorem.
\end{remark}

\appendix
\section{Auxiliary estimates for Bohr sets}\label{app:bohr}
In this appendix we prove the auxiliary estimates used in Section~\ref{sec:detect}. We use the
notation of Section~\ref{sec:prelim} for Fourier transforms and Bohr sets. For a set
$U\subseteq\widehat G$ write $\langle U\rangle_\pm$ for the sums
$\sum_{\chi\in U}\epsilon_\chi\chi$ with $\epsilon_\chi\in\{0,\pm1\}$. We say that $U$ is
dissociated if the only such sum representing zero has all coefficients zero.

\begin{proof}[Proof of Lemma~\ref{lem:spectrum}]
    Let $m$ be uniform probability on $G$ and write $F=p\sigma$ for the density with respect to
    $m$. We have $\E_m F=1$ and $\E_m F\log F\le R$, where $0\log0=0$. The Fourier coefficients
    of this density with respect to $m$ are $\widehat\sigma(\chi)$. See also
    \cite[Lemma~3.1]{Chang} and \cite[Lemma~3.5]{SandersRoth}.

    Put $\eta=\tau^2/4$ and $S_\eta=\{\chi:|\widehat\sigma(\chi)|\ge\eta\}$. Let $\Gamma$ be a
    maximal dissociated subset of $S_\eta$. Then $S_\eta\subseteq\langle\Gamma\rangle_\pm$ by
    maximality. Lee uses a strict inequality in the definition of the spectrum. Since
    $S_\eta\subseteq\operatorname{Spec}_t(F)$ for $0<t<\eta$, \cite[Lemma~3.5]{Lee} gives
    $|\Gamma|\le4R/t^2$. Letting $t\uparrow\eta$ gives $r=|\Gamma|\le4R/\eta^2=64R\tau^{-4}$.
    Regularize the width $\tau/(10(1+r))$ for the frequency set $\Gamma$, and denote the
    resulting set by $T$. On $S_\eta$, $|1-\chi(t)|\le2\pi r w(T)\le\tau$ for $t\in T$. Off it,
    $|\widehat\sigma(\chi)|<\tau^2/4$. This proves the Fourier bound in \eqref{eq:spectrum}.
    Also $w(T)\ge\tau/(20(1+r))\gg\tau^5/(1+R)$ by regularization, and
    $\log(p/|T|)\le r\log(1/w(T))$ by \eqref{eq:bohrsize}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:event}]
    Put $\beta_D=|D|/p$. If $\beta_D\le\varepsilon\alpha/4$, then
    $\lambda_A(D-t)\le |D|/|A|\le\varepsilon/4$ for every $t\in G$, since
    $\|\lambda_A\|_{\ell^\infty}\le |A|^{-1}$. In this case we may take the whole group.
    Otherwise put $F=\mu_A*\1_D$ and choose $q=2\lceil2+\log(1/\alpha)\rceil$. By symmetry of
    $\lambda_A$ and H\"older's inequality,
    \begin{equation}\label{eq:eventholder}
        |\lambda_A(D-t)-\lambda_A(D)|
        =|\E_{a\in A}(F(a+t)-F(a))|
        \le\alpha^{-1/q}\norm{\tau_t F-F}_{L^q(G)}\le2\norm{\tau_t F-F}_{L^q(G)}.
    \end{equation}
    Here $\alpha^{-1/q}\le e^{1/2}<2$. It suffices to make $\|\tau_t F-F\|_q\le\varepsilon/2$
    for all $t$ in a regular Bohr set of the required complexity. We apply Croot, \L{}aba and
    Sisask~\cite[Theorem~7.4]{CLS} to the sets $A$, $D$ and $S=G$, with exponent $q$ and error
    $\varepsilon/4$. The sumset hypotheses follow from $|A+S|=p=|A|/\alpha$ and
    $|A+D|\le p=|D|/\beta_D$, so we may take $K_1=1/\alpha$ and $K_2=1/\beta_D$. Their
    convolution of the normalized density of $A$ with $\1_D$, taken with respect to uniform
    probability, coincides with $F$ in our counting measure convention. We thus obtain a Bohr
    set of almost periods on which $\norm{\tau_t F-F}_{L^q}\le(\varepsilon/4)\beta_D^{1/q}$. In
    the notation of that theorem put $r_0=(c\varepsilon/4)\sqrt{\alpha/\beta_D}\,\beta_D^{1/q}$.
    Since $q>2$ and $\beta_D\le1$, we have $r_0\gg\varepsilon\sqrt\alpha$. Also
    $\beta_D>\varepsilon\alpha/4$ implies
    $\varepsilon\sqrt{\alpha/\beta_D}\le2\sqrt\varepsilon$. Decrease the absolute constant $c$
    so that $r_0\le1/2$. Let $r_*\ge1$ be the ceiling of the rank bound
    $Cq(\log(1/r_0))^2\varepsilon^{-2}\log(2/\alpha)$, enlarged if necessary. The additional
    rank term in Theorem~7.4 involving the density of its third set vanishes because we take
    that set to be $G$. In the chord distance of \cite[Definition~2.1]{CLS} the radius is at
    least $r_0/r_*$. Since $|1-e(t)|\le2\pi\|t\|_{\T}$, we may take the angular width
    $\min(1/8,r_0/(2\pi r_*))$ and regularize by Lemma~\ref{lem:regular}. Writing
    $M=(1+\log(1/\alpha))/\varepsilon$, we have $r_*\ll M^6$ and $\log(1/w(B))\ll M$. By
    \eqref{eq:bohrsize}, $\log(p/|B|)\ll M^7$, as required. Combining the estimate for the
    almost periods with \eqref{eq:eventholder}, we obtain \eqref{eq:event}. The last assertion
    follows by averaging over $t\in B$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:common}]
    Put $u=\zeta e^{-R/2}/100$. For each of the given Bohr sets $A$, take $P_A=A_v$, where
    $v=u/(2C_0(1+\rank A))$. By \eqref{eq:regularshift},
    $\norm{\mu_A-\mu_A*\mu_{P_A}}_{\ell^1}\le u$. Taking Fourier coefficients of the difference,
    we get $|\widehat\mu_A(\chi)|\le2u$ whenever $|\widehat\mu_{P_A}(\chi)|<1/2$. Here
    $\log(1/u)\ll H$, so the logarithm of the reciprocal width is $O(H)$, and by
    \eqref{eq:bohrsize}, $\log(p/|P_A|)\le CH^2$. Set $P_i=P_{B_i}$, $Q_j=P_{C_j}$ and
    \[
        S_i=\{\chi:|\widehat\mu_{P_i}(\chi)|\ge1/2\},\qquad
        V_j=\{\chi:|\widehat\mu_{Q_j}(\chi)|\ge1/2\}.
    \]
    Apply \cite[Lemma~3.5]{Lee} at the threshold $1/2$ by the limiting argument above. For $P_i$
    the density $p\mu_{P_i}$ has entropy $\log(p/|P_i|)$, so a dissociated subset of $S_i$ has
    at most $16\log(p/|P_i|)$ elements. The corresponding bound holds for $V_j$ with $Q_j$ in
    place of $P_i$. We may therefore take $D=\lceil CH^2\rceil$ as a common upper bound.

    We choose a single list of indices $j_a$ and keep a separate dissociated set for each $i$.
    Start with $D_i(0)=\varnothing$ for every $i$. After choosing $j_1,\ldots,j_l$ we have a
    dissociated set $D_i(l)\subseteq S_i\cap\bigcup_{a=1}^l V_{j_a}$ for each $i$. If
    $\Pr_{i,j}(S_i\cap V_j\nsubseteq\langle D_i(l)\rangle_\pm)\le\gamma$, stop. Otherwise,
    independence and averaging give an index $j_{l+1}$ for which
    $\Pr_i(S_i\cap V_{j_{l+1}}\nsubseteq\langle D_i(l)\rangle_\pm)>\gamma$. For each such $i$,
    adjoin to $D_i(l)$ a character of $S_i\cap V_{j_{l+1}}$ outside $\langle D_i(l)\rangle_\pm$.
    Any relation involving it with coefficients in $\{0,\pm1\}$ would put it in this span, so
    the new set remains dissociated. Call the enlarged set $D_i(l+1)$ and put $D_i(l+1)=D_i(l)$
    for all other $i$. Thus $\E_i|D_i(l+1)|>\E_i|D_i(l)|+\gamma$. Since every $D_i(l)$ has at
    most $D$ elements, we stop after at most $\lceil D/\gamma\rceil$ choices, independently of
    the sizes of the two index sets. At the stopping time call a pair good if
    $S_i\cap V_j\subseteq\langle D_i(l)\rangle_\pm$. If $l=0$, the intersection for a good pair
    contains only the trivial character.

    For each selected $V_{j_a}$ choose a maximal dissociated subset $\Gamma_a$ and put
    $\Gamma=\bigcup_a\Gamma_a$. Then $|\Gamma|\le lD\le2D^2/\gamma$. For a good pair, write each
    $\chi\in S_i\cap V_j$ as a signed sum of at most $D$ elements of $D_i(l)$. Each summand
    belongs to some $V_{j_a}$ and hence to $\langle\Gamma_a\rangle_\pm$. Collecting repeated
    frequencies gives
    \[
        \chi=\sum_{\xi\in\Gamma}n_\xi\xi,\qquad n_\xi\in\Z,\qquad
        \sum_{\xi\in\Gamma}|n_\xi|\le D^2.
    \]
    Indeed, before collecting terms there are at most $D^2$ signed summands, counted with
    multiplicity.

    We now return to the original convolutions. Write $\mu_i=\mu_{B_i}$ and $\nu_j=\mu_{C_j}$.
    Choose $w_0=\zeta e^{-R/2}/(1000(D+1)^2)$ and a regular Bohr set $T$ with frequencies
    $\Gamma$ and width in $[w_0/2,w_0]$. For a good pair, $t\in T$ and $\chi\in S_i\cap V_j$, we
    have $|1-\chi(t)|\le2\pi D^2w_0$. Off $S_i$ we have $|\widehat\mu_i|\le2u$, and off $V_j$ we
    have $|\widehat\nu_j|\le2u$, by the Fourier bounds for $P_i,Q_j$. Thus, by Cauchy--Schwarz
    and Parseval, writing $F_t=\tau_t(\mu_i*\widetilde\nu_j)-\mu_i*\widetilde\nu_j$, we obtain
    \begin{align*}
        \norm{F_t}_{\ell^1}
        &\le \sqrt p\norm{F_t}_{\ell^2} \\
        &=\left(\sum_{\chi}|1-\chi(t)|^2|\widehat\mu_i(\chi)|^2|\widehat\nu_j(\chi)|^2\right)^{1/2} \\
        &\le 2\pi D^2w_0\norm{\widehat\mu_i}_{\ell^2}
            +4u\norm{\widehat\nu_j}_{\ell^2}+4u\norm{\widehat\mu_i}_{\ell^2} \\
        &\le (2\pi D^2w_0+8u)e^{R/2}\le\zeta.
    \end{align*}
    Here $\|\widehat\mu_i\|_{\ell^2}^2=p/|B_i|\le e^R$, and likewise for $\nu_j$. This proves
    \eqref{eq:common}. For \eqref{eq:commoncomplex}, the rank is at most $2D^2/\gamma$, while
    $\log(1/w(T))\le \log(2000/\zeta)+R/2+2\log(D+1)\ll H$. The width bound is independent of
    $\gamma$. The bound for $\log(p/|T|)$ follows from \eqref{eq:bohrsize}.
\end{proof}

\section{Integer offsets and Haar sampling}\label{app:haar}
We prove the two sampling lemmas of Section~\ref{sec:structured}, using the notation for
lattices introduced in Section~\ref{sec:prelim}.

\begin{proof}[Proof of Lemma~\ref{lem:offsetavg}]
    The map $(n,y)\mapsto(n+e(n-y),y+e(n-y))$ preserves the difference $n-y$. It is therefore a
    bijection of $\Z^2$, with inverse obtained by subtracting $e(n-y)$ from both coordinates.
    The image of $[1,N]\times[1,U]$ contains $[1+a,N-a]\times[1+a,U-a]$. When $2a<N$, the
    relative size of this inner rectangle is $(1-2a/N)(1-2a/U)$. Hence the uniform laws on the
    original rectangle and its image differ by at most $2(2a/N+2a/U)\le8a/N$. If $2a\ge N$, the
    bound two suffices. Projection onto the first coordinate proves \eqref{eq:offsetavg}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:haarsampling}]
    Put $r_m=\lambda^m$ for $0\le m\le D$. In this proof $A_N$ denotes a box, defined for
    $M_*\le N\le U$. We use $S_m$ only for $0\le m<D$. Put
    \[
        \begin{aligned}
            A_N &=(0,N]\times[-r_D,r_D]^{s-1}, \\
            S_m &=[-\lambda M_*,\lambda M_*]\times[-r_m,r_m]^{s-1}, \\
            A_* &=[-U/\lambda,U/\lambda]\times[-1/\lambda,1/\lambda]^{s-1}.
        \end{aligned}
    \]
    Using the pushforwards of normalized Lebesgue measure from Section~\ref{sec:prelim}, put
    \begin{equation}\label{eq:haarkernels}
        \vartheta=\mu_{A_*},\qquad \nu_m=\mu_{S_m},\qquad
        \mu_{N,D}=\mu_{A_N},\qquad \mu_{N,m}=\nu_m*\mu_{N,m+1}.
    \end{equation}
    The recursion is used only for $0\le m<D$. In particular if $D=0$ then
    $\mu_{N,0}=\mu_{A_N}$. The measures have finite support because $L$ is discrete and the
    boxes and rounding errors are bounded. By \eqref{eq:coverrad},
    \begin{equation}\label{eq:haarsupport}
        \begin{aligned}
            |t(u)| &\le N+D\lambda M_*+(D+1)\chi M_*\le2U, \\
            \|z(u)\|_\infty &\le\sum_{j=m}^D r_j+(D+1)\chi\le2r_m,
        \end{aligned}
        \qquad u\in\supp\mu_{N,m}.
    \end{equation}
    Here $M_*\le N\le U$ and $D\lambda+(D+1)\chi\le1$. The spatial estimate follows from the
    geometric sum and $\chi\le\lambda^{D+4}$. The boxes $S_m,A_*$ do not depend on $N$, hence
    neither do $\nu_m$ and $\vartheta$. This proves (i), including the support bound for
    $\vartheta$ by applying \eqref{eq:coverrad} directly to $A_*$.

    We next prove (ii). Let $0\le m<D$, $M_*\le N'\le\lambda N$ and $u\in\supp\mu_{N',m+1}$. By
    \eqref{eq:haarsupport} and $\chi\le\lambda$,
    \[
        |t(u)|\le N'+\big(D\lambda+(D+1)\chi\big)M_*\le C_D\lambda N,\qquad
        \|z(u)\|_\infty\le2r_{m+1}.
    \]
    To use the convolution identity, write $a=\pi_L(t(u),0)$ and $b=u-a$. Then
    \[
        \frac{|t(a)|}{N}\le C_D\lambda,\quad
        \frac{\|z(a)\|_\infty}{r_D}\le\frac\chi{r_D}\le\lambda^4,
        \qquad
        \frac{|t(b)|}{\lambda M_*}\le\frac\chi\lambda,\quad
        \frac{\|z(b)\|_\infty}{r_m}\le3\lambda.
    \]
    By \eqref{eq:haarshift}, translating $\mu_{N,D}$ by $a$ and $\nu_m$ by $b$ changes each
    measure by at most $C_Ds\lambda$ in $\ell^1$. Since $u=a+b$, these two translations together
    translate the convolution $\mu_{N,m}=\nu_m*\cdots*\nu_{D-1}*\mu_{N,D}$ by $u$. The first
    estimate in (ii) now follows from contraction under convolution. For the second we apply
    \eqref{eq:haarshift} directly to $A_*$.

    For (iii) we first handle a single offset $-y$. Sample $n$ uniformly from $[1,N]\cap\Z$,
    independently of $y$ and of the decomposition in (iii). Independently of
    $n,y,Y_1,\ldots,Y_d$, sample $\alpha\in[0,1)$ and $\zeta\in[-r_D,r_D]^{s-1}$ uniformly with
    respect to Lebesgue measure. Since $n-\alpha$ is uniform on $(0,N]$, the random variable
    $v=\pi_L(n-\alpha-y,\zeta)$ has, conditionally on $y$ and the decomposition, the law
    $(\pi_L)_*m_{A_N-(y,0)}$. For fixed $\alpha,\zeta$ take $e(l)=t(\pi_L(l-\alpha,\zeta))-l$.
    The offset is integer valued and $|e(l)|\le\chi M_*+1$. Since $t(L)\subseteq\Z$ and
    \eqref{eq:coverrad} holds at $(1/2,0)$, $\chi M_*\ge1/2$. Thus
    $a=\lceil\chi M_*+1\rceil\le5\chi M_*$ is admissible in Lemma~\ref{lem:offsetavg}. Since
    $y+t(v)=n+e(n-y)$, we may apply this lemma for each fixed $\alpha,\zeta$. Averaging over
    $\alpha$ and $\zeta$, we obtain
    \begin{equation}\label{eq:offsetsample}
        \|\operatorname{Law}(y+t(v))-\mu_{[1,N]\cap\Z}\|_{\ell^1}\le C\chi.
    \end{equation}

    For the given random decomposition $y=\sum_q Y_q$, set $p=\sum_q\pi_L(-Y_q,0)$. We have
    $|t(p)+y|\le d\chi M_*$ and $\|z(p)\|_\infty\le d\chi$.

    To compare $v$ with $p+v_D$, take $v_D\sim\mu_{N,D}$ independent of the decomposition. By
    \eqref{eq:haarkernels} and our convention for translations,
    \[
        \operatorname{Law}(p+v_D\mid y,Y_1,\ldots,Y_d)
        =\tau_{-p}\mu_{N,D}=(\pi_L)_*m_{p+A_N}.
    \]
    The continuous boxes differ by a time displacement at most $d\chi M_*$ and spatial
    displacements at most $d\chi$. Applying the bound for continuous boxes before pushforward,
    we obtain
    \begin{align*}
        &\| (\pi_L)_*m_{A_N-(y,0)}-\tau_{-p}\mu_{N,D}\|_{\ell^1} \\
        &\qquad\le 2\left(\frac{d\chi M_*}{N}
            +\frac{(s-1)d\chi}{2r_D}\right)
            \le Csd\,\chi/r_D.
    \end{align*}
    Integrate this bound against the law of $(y,Y_1,\ldots,Y_d)$. It then holds for the joint
    laws and hence for their images under $(y,v)\mapsto y+t(v)$. Combining this with
    \eqref{eq:offsetsample} and using $r_D\le1$, we obtain
    \[
        \|\operatorname{Law}(y+t(p+v_D))-\mu_{[1,N]\cap\Z}\|_{\ell^1}
        \le Cs(d+1)\chi/r_D.
    \]

    Finally let $\tau=v_D+\sum_{m<D}b_m$, where the $b_m$ have laws $\nu_m$ and are independent
    of one another, of $v_D$ and of the offset variables. Then $\tau$ has law $\mu_{N,0}$. The
    additional integer shift $\sum_{m<D}t(b_m)$ is independent of $y+t(p+v_D)$ and has absolute
    value at most $D(\lambda+\chi)M_*$. Since translating the uniform measure on $[1,N]\cap\Z$
    by an integer $b$ changes it by at most $2|b|/N$ in $\ell^1$, the total error is at most
    $Cs(d+1)\chi/r_D+2D(\lambda+\chi)\le C_{D,d}s\lambda$. This proves (iii) and completes the
    proof.
\end{proof}

\medskip
\noindent\textbf{Use of AI.} The proofs in this paper were generated entirely by artificial
intelligence.

\end{document}